\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\setlist[enumerate,1]{label=\textup{(\alph*)}}
\makeatletter
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@tempdima#4\relax
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \ifnum#1>1 \leaders\hbox to .8em{\hss.\hss}\hfill\else\hfil\fi
    \hbox to\@pnumwidth{\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\def\@tocpagenum#1{\hss #1}
\def\l@section{\@tocline{1}{5pt plus 1pt}{0pt}{2em}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2em}{2.6em}{}}
\renewcommand{\tocsection}[3]{\@ifnotempty{#2}{\makebox[\@tempdima][l]{#2.}}#3}

\renewcommand{\tocappendix}[3]{\makebox[\@tempdima][l]{#2.}#3}
\makeatother
\newcommand{\papercontents}{{\setcounter{tocdepth}{1}\hypersetup{linkcolor=black}\tableofcontents}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cO}{\mathcal{O}}
\DeclareMathOperator{\Pic}{Pic}

\usepackage{tikz}
\title[Kodaira dimension on homology six-spheres and $S^3\times S^3$]{Kodaira dimension of complex structures on homology six-spheres and on $S^3\times S^3$}
\author{Ryosuke Adachi}
\email{ryosuke.adc38@gmail.com}
\urladdr{https://orcid.org/0009-0004-2953-4345}
\date{December 27, 2026}
\begin{document}
\begin{abstract}
\leavevmode
Let $X$ be a compact connected complex threefold with algebraic dimension $a(X)>0$ and Kodaira dimension $\kappa(X)$.
We prove that if $H_*(X,\mathbb Z)\cong H_*(S^6,\mathbb Z)$, then $a(X)=1$ and $\kappa(X)\in\{-\infty,1\}$.
With rational coefficients, $\kappa(X)=0$ also occurs.
For each integer $k\ge1$, we construct a simply connected $X_k$ with $H_*(X_k,\mathbb Q)\cong H_*(S^6,\mathbb Q)$ and a complex structure $Y_k$ on $S^3\times S^3$, both with $a=1$ and plurigenera $P_m=\max(0,\,1+m-\lceil m/k\rceil-\lceil m/2\rceil-\lceil m/3\rceil)$ for $m\ge1$.
Thus $\kappa(X_k)=\kappa(Y_k)$ is $-\infty$ for $k<6$, $0$ for $k=6$ and $1$ for $k>6$.
The proofs use a canonical bundle formula for fibrations over curves that allows reducible fibers.
\end{abstract}
\maketitle
\papercontents
\section{Introduction}\label{sec:introduction}

Let $X$ be a compact connected complex threefold with algebraic dimension $a(X)>0$ and Kodaira dimension $\kappa(X)$.
For $X$ diffeomorphic to $S^6$, Katzarkov, Lee, Lupercio, Meersseman and Verjovsky \cite[Corollary~13]{KLLMV26} announce examples with $\kappa(X)=-\infty$ and with $\kappa(X)=1$.
We prove that $\kappa(X)=0$ is impossible, not only on $S^6$ but whenever $H_*(X,\Z)\cong H_*(S^6,\Z)$.
Integral coefficients are essential.
We construct simply connected $X$ with $\kappa(X)=0$ and $H_*(X,\Q)\cong H_*(S^6,\Q)$, and complex structures on $S^3\times S^3$ with $a=1$ and $\kappa=0$.

\subsection{Results}\label{subsec:results}
Throughout, threefolds and surfaces are compact connected complex manifolds.
Write $K_X$ for the canonical bundle and $P_m(X)=h^0(X,K_X^{\otimes m})$ for the plurigenera, $m\ge1$.
A \emph{fibration} is a proper surjective holomorphic map with connected fibers.
A \emph{smooth fiber} lies over a regular value, and the \emph{support} of a fiber is its reduced divisor.
An \emph{algebraic reduction} is a meromorphic map with connected general fibers onto a projective manifold inducing an isomorphism of meromorphic function fields.

\begin{theorem}\label{thm:integral}
Let $X$ be a threefold with the integral homology of $S^6$ and $a(X)>0$.
Then $a(X)=1$ and $\kappa(X)\in\{-\infty,1\}$.
The algebraic reduction is a fibration over $\PP^1$ whose smooth fibers are complex two-tori.
If a fiber has reducible support, then $\kappa(X)=-\infty$.
\end{theorem}

The fibration and the equality $a(X)=1$ follow from our companion paper \cite[Theorem~1.1]{B1}.

\begin{theorem}\label{thm:rational}
For every triple of positive integers $n,r,s$ with $\gcd(r,s)=1$, there are uncountably many bimeromorphism classes of simply connected threefolds $X$ with the rational homology of $S^6$, with $a(X)=1$ and with
\[
 H_2(X,\Z)\cong H_3(X,\Z)\cong\Z/n\oplus(\Z/(rs))^2 .
\]
For $m\ge1$, their plurigenera are
\begin{equation}\label{eq:intro-nrs}
 P_m(X)=\max\left(0,1+m-\left\lceil\frac mn\right\rceil
 -\left\lceil\frac mr\right\rceil-\left\lceil\frac ms\right\rceil\right).
\end{equation}
Thus $\kappa(X)$ is $-\infty$, $0$ or $1$ according as $1/n+1/r+1/s$ is greater than, equal to or less than one.
For $n=r=s=1$, the threefolds are diffeomorphic to the standard smooth $S^6$.
\end{theorem}

In particular, $(n,r,s)=(6,2,3)$ gives $\kappa(X)=0$ and $H_2(X,\Z)\cong(\Z/6)^3$.

\begin{theorem}\label{thm:intro-examples}
For each integer $k\ge1$, there is a complex structure $Y_k$ on $S^3\times S^3$ with $a(Y_k)=1$ whose plurigenera are given by \eqref{eq:intro-nrs} with $(n,r,s)=(k,2,3)$.
In particular, $\kappa(Y_k)=-\infty$ for $k\le5$, $\kappa(Y_6)=0$ and $\kappa(Y_k)=1$ for $k\ge7$.
The $Y_k$ with $k\ge7$ are pairwise nonbiholomorphic.
\end{theorem}

All these threefolds are fibered over $\PP^1$ by complex two-tori over the regular values, and the critical fibers determine $\kappa$.
For such a fibration $f\colon X\to\PP^1$, \cref{thm:formula,thm:kodaira-dimension} give
\[
 \omega_X\cong f^*M\otimes\cO_X(D),\qquad M=f_*\omega_X,\qquad
 \delta=\deg M+\sum_b\nu_b,
\]
where $D$ is an effective divisor in the critical fibers and $0\le\nu_b<1$ is the contribution of the fiber over $b$.
The Kodaira dimension is $-\infty$, $0$ or $1$ according as $\delta$ is negative, zero or positive.
In both families of examples, $\deg M=-2$ and three fibers contribute $1-1/j$.
\Cref{tab:comparison} shows that a fiber with reducible support can replace a multiple fiber.
For \cref{thm:integral}, suppose first that every fiber has irreducible support.
Then $\delta=0$ would make $K_X$ torsion, which is impossible on an integral homology six-sphere.
If some support is reducible, \cref{thm:product} bounds the multiplicities and gives $\delta<0$.

\begin{table}[ht]
\centering
\caption{The contributions to \eqref{eq:intro-nrs} for $(n,r,s)=(k,2,3)$. Each column indexed by $j$ gives the type of fiber contributing $1-1/j$.}\label{tab:comparison}
\begin{tabular}{@{}lcccc@{}}
\toprule
Threefold & $j=k$ & $j=2$ & $j=3$ & $H_2(-,\Z)$\\
\midrule
Rational homology sphere & reducible & multiple & multiple & $\Z/k\oplus(\Z/6)^2$\\
$S^3\times S^3$ & reducible & reducible & reducible & $0$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Relation to earlier work}\label{subsec:earlier}

\emph{Homology six-spheres.}
Claude and Alp\"oge \cite{AC26} and Viaclovsky \cite{Vi26a,Vi26c,Vi26d} announced complex structures on $S^6$ with $a(X)=1$, which we compare in \cref{sec:families}.
For fibrations obtained by logarithmic transformations with coprime multiplicities, Ximenes Lecca and Goulart Gomes Velasco \cite[Corollary~3.12]{LG26} and a preprint contributed by Alderliefste \cite[Proposition~15.10]{Hex851} state that $\kappa=0$ is impossible.
\Cref{thm:integral} assumes only the homology and $a(X)>0$.
The latter condition is needed in view of the examples with $a(X)=\kappa(X)=0$ on $S^6$ announced by Viaclovsky \cite[Theorem~1.1]{Vi26b}.
Rational homology six-spheres with $H_2=\Z/2$ and with cyclic $H_2$ of order four or eight are constructed by Wang \cite[Theorem~1.1]{Wang26} and in another preprint contributed by Alderliefste \cite[Theorem~23.6]{Hex163}, which also computes integral homology for specified families \cite[Theorems~17.2 and~17.4]{Hex163}.
Yang \cite[Theorems~1.2 and~1.4 and Corollary~1.3]{Yang26} constructs rational homology six-spheres with $a=1$, fibered by complex tori, with fundamental groups $\Z/2$ and $\Z/3$.

Campana, Demailly and Peternell \cite[Theorem~2.2(c)]{CDP20} state a bound that would give Euler number $e(X)\le0$ in \cref{thm:rational}, where $e(X)=2$.
They point out a problem in their earlier proof \cite{CDP98} themselves \cite[p.~1]{CDP20}, and Peternell \cite[p.~1]{Pe26} describes another.
We do not use this bound.

\emph{Complex structures on $S^3\times S^3$.}
The examples of Calabi and Eckmann \cite{CE53} have $a=2$, and Campana, Demailly and Peternell \cite[Example~2.3]{CDP98} give deformations with $a=1$ and $a=0$.
Thiella \cite[Section~5]{Th26} realizes $a=0,1,2$ by manifolds that have $\kappa=-\infty$ by a result of Battisti and Oeljeklaus \cite[Corollary~3.4]{BO15}.
A preprint contributed by Alderliefste \cite[Theorems~26.2 and~26.3]{Hex163} also gives examples with $a=1$ and $\kappa=-\infty$, and Viaclovsky \cite[Theorem~1.1]{Vi26b} announces examples with $a=\kappa=0$.
Our construction extends a degeneration in \cite[Propositions~6.13 and~6.15]{Hex159}.
The resulting threefolds differ from those of Tsuji \cite{Ts84} by \cref{rem:tsuji}.

\emph{The canonical bundle formula.}
For projective fibrations, Fujino and Mori \cite{FM00} give a formula for the plurigenera.
For torus fibrations, the decomposition of $\omega_X$ in \cref{thm:formula} already occurs in a preprint contributed by Alderliefste \cite[proof of Proposition~7.25]{Hex159} and, for one family, in work of Viaclovsky \cite[Proposition~9.3]{Vi26d}.
We deduce all plurigenera from it without a K\"ahler hypothesis, also for reducible fibers.
Technical comparisons are in \cref{subsec:earlier-formulas}, and \cref{subsec:ueno} corrects the critical fibers in an example of Ueno \cite[Example~6.3]{Ue87}.
The preprints \cite{Hex851,Hex159,Hex163} name AI systems as authors.
We cite them for comparison and credit and include the arguments needed here.

\subsection{Outline}\label{subsec:outline}
\Cref{sec:formula,sec:plurigenera} prove the canonical bundle formula and compute the plurigenera, and \cref{sec:torsion} treats irreducible supports.
\Cref{sec:families} compares known families.
\Cref{sec:reducible} proves the results on direct images and multiplicities used later.
\Cref{sec:examples} constructs $Y_k$.
\Cref{sec:rational,sec:homology} construct the varying family and compute its integral homology.
\Cref{sec:supports,sec:integers} bound the multiplicities and prove \cref{thm:integral}.

\subsection{Notation}\label{subsec:notation}
We follow the fiber and support conventions of the companion paper \cite{B1}.
The setting for a fibration is fixed in \cref{subsec:setting}.
Complex spaces are Hausdorff and have a countable basis of their topology.
A critical fiber lies over a critical value, and its multiplicity is the greatest common divisor of the multiplicities of its components.
\Cref{tab:intro-notation} lists the notation for fibrations and complex spaces.

\begin{table}[ht]
\centering
\caption{Notation for fibrations and for complex spaces.}\label{tab:intro-notation}
\begin{tabular}{@{}lp{0.7\textwidth}@{}}
\toprule
Symbol & Meaning \\
\midrule
$\kappa$, $P_m$ & Kodaira dimension, plurigenera \\
$a(\,\cdot\,)$, $e(\,\cdot\,)$, $b_i(\,\cdot\,)$ & algebraic dimension, topological Euler number, Betti numbers \\
$M$, $D$, $a_{b,i}$ & the line bundle $f_*\omega_Y$, the divisor of the formula, the canonical orders \\
$\nu_b$, $\delta$ & $\min_i(a_{b,i}/m_{b,i})$ and $\deg M+\sum_b\nu_b$ \\
$\ell$ & degree of $f_*\omega_{Y/B}$ \\
$h,\mathfrak m$ & order of $H_2(X,\Z)$ and product of multiplicities at irreducible supports in \cref{thm:product} \\
$\iota$ & for a complex space $Z$, each of the maps from $H^1(Z,\Z)$, $H^1(Z,\R)$ and $H^1(Z,\C)$ to $H^1(Z,\cO_Z)$ induced by the inclusion of the constants \\
\bottomrule
\end{tabular}
\end{table}

\subsection{AI disclosure}\label{subsec:ai}
The proofs of the main results were found with GPT-6.3 Astra and Claude Fable~5.2.
The text, the comparison with the literature and the review of the manuscript were produced with GPT-6.3 Astra, Claude Fable~5.2 and Claude Opus~5.6.
The author directed the research, chose the problem and the standards for publication, and edited the manuscript.
The author is responsible for the submission.
\section{The canonical bundle formula}\label{sec:formula}

This section writes the canonical bundle of a fibered threefold as the pullback of a line bundle $M$ on the base, twisted by an effective divisor $D$ in the fibers.
It then shows how $M$ and $D$ are computed.

\subsection{The setting}\label{subsec:setting}

The canonical bundle formula requires no K\"ahler hypothesis.
Let $Y$ be a threefold, let $B$ be a compact connected Riemann surface of genus $g$, and let $f\colon Y\to B$ be a fibration.
We assume that there is a finite set $\Sigma\subset B$ such that $f$ is smooth over $B^\circ=B\setminus\Sigma$ and $K_F$ is trivial for every fiber $F$ over $B^\circ$.
In the main applications, $F$ is a complex torus of dimension two and $\Sigma$ is the set of critical values.

For $b\in B$, we write
\[
f^*(b)=\sum_im_{b,i}S_{b,i},\qquad m_{b,i}\ge1,
\]
with distinct irreducible reduced divisors $S_{b,i}$.
The support $S_b=\bigcup_iS_{b,i}$ is connected.
We denote by $\Delta$ a small disk around $b$ with coordinate $t$ and with $\Delta\cap\Sigma\subset\{b\}$, and we put $\Delta^*=\Delta\setminus\{b\}$ and $U=f^{-1}(\Delta)$.
The disk is shrunk when necessary.
We have $f_*\cO_Y=\cO_B$.
Indeed, a holomorphic function on $U$ is constant on each compact connected fiber and descends over $\Delta^*$ by local sections.
The descended function extends over $b$ by properness and the removable singularity theorem.

A divisor on $Y$ is \emph{vertical} if its support lies in finitely many fibers.
An effective vertical divisor $D$ \emph{contains no full fiber} if $D-f^*(b)$ is not effective for any $b\in B$.
Equivalently, for every $b$, some component has a smaller coefficient in $D$ than in $f^*(b)$.
All components of a fiber may still occur in $D$.
We write $\omega_Y$ for the sheaf of sections of the canonical bundle $K_Y$, and we put $\omega_{Y/B}=\omega_Y\otimes f^*\omega_B^{-1}$.

The map $H^1(B,\Q)\to H^1(Y,\Q)$ is injective, since a loop avoiding $\Sigma$ lifts to a path that can be closed in a fiber.
Thus $b_1(Y)=0$ implies $B\cong\PP^1$.
If the fibers over $B^\circ$ are tori, then
\begin{equation}\label{eq:euler-sum}
e(Y)=\sum_{b\in\Sigma}e(S_b).
\end{equation}
Indeed, triangulate $B$ with $\Sigma$ among the vertices.
Over each open cell outside $\Sigma$, the trivial torus bundle has compactly supported Euler number zero.
The long exact sequence for a closed set and its complement gives additivity, leaving only the compact fibers over $\Sigma$.
For triangulations of analytic subsets in a manifold, we use \cite[Theorem~2, p.~464]{Loj64}.

\subsection{The formula}\label{subsec:formula}

The line bundle in the formula is the direct image of the canonical sheaf.
The divisor records the zeros of local generators of $M$ viewed as three-forms on $Y$.

\begin{theorem}\label{thm:formula}
Let $f\colon Y\to B$ and $\Sigma$ be as in \cref{subsec:setting}.
Then $M=f_*\omega_Y$ is a line bundle on $B$, and
\begin{equation}\label{eq:formula}
\omega_Y\cong f^*M\otimes\cO_Y(D),\qquad D=\sum_{b,i}a_{b,i}S_{b,i},\qquad a_{b,i}\ge0,
\end{equation}
where $D$ is supported in $f^{-1}(\Sigma)$ and contains no full fiber.
The condition that $D$ contains no full fiber is equivalent to $\min_i\lfloor a_{b,i}/m_{b,i}\rfloor=0$ for every $b$.
The number $a_{b,i}$ is the vanishing order along $S_{b,i}$ of a local generator of $M$ at $b$.
\end{theorem}

\begin{proof}
Properness gives coherence of $M$ \cite[Chapter~IX, Theorem~5.1]{De12}.
Multiplication by a base parameter is injective on $\omega_Y$, hence on $M$, so $M$ is locally free on the smooth curve.
Over $B^\circ$, the restriction of $\omega_Y$ to each fiber is trivial by adjunction.
Thus $M$ has rank one by \cite[Section~7, Satz~5, p.~64]{Gr60}.
On this open set, a local generator restricts to a nonzero section, since the kernel of restriction consists of multiples of the base parameter.
Hence the evaluation $f^*M\to\omega_Y$ is an isomorphism there.
Its zero divisor $D$ gives \eqref{eq:formula} with the stated orders.
If all $a_{b,i}\ge m_{b,i}$ at some $b$, division by the parameter would be holomorphic, contradicting generation at $b$.
For each $b$, some $a_{b,i}$ is therefore less than $m_{b,i}$.
This gives the floor condition.
\end{proof}

We call the numbers $a_{b,i}$ the \emph{canonical orders} of the fiber over $b$, and we put
\begin{equation}\label{eq:nu}
\nu_b=\min_i\frac{a_{b,i}}{m_{b,i}}.
\end{equation}
By \cref{thm:formula}, $\nu_b$ is a rational number with $0\le\nu_b<1$, and $\nu_b=0$ for $b\notin\Sigma$.
\Cref{fig:fibre} illustrates how to compute $\nu_b$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[line cap=round]
\draw[thick] (0,0.9) .. controls (0.5,1.6) and (0.5,2.4) .. (0.1,3.2);
\draw[thick] (-0.3,2.6) .. controls (1.2,3.1) and (2.4,3.0) .. (3.7,2.45);
\draw[thick] (3.4,3.2) .. controls (2.9,2.4) and (2.9,1.6) .. (3.5,0.9);
\node[left] at (0.25,1.7) {$S_{b,1}$};
\node[above] at (1.7,2.95) {$S_{b,2}$};
\node[right] at (3.2,1.7) {$S_{b,3}$};
\node at (1.7,0.45) {$f^*(b)=S_{b,1}+2S_{b,2}+4S_{b,3}$};
\node at (1.7,-0.1) {$D|_U=S_{b,1}+S_{b,2}+3S_{b,3}$};
\begin{scope}[xshift=6.8cm,yshift=0.2cm]
\draw[->] (0,0) -- (0,3.1) node[above] {$a_{b,i}/m_{b,i}$};
\draw (0,0) -- (3.6,0);
\foreach \y/\l in {0/0,1.3/{\frac12},1.95/{\frac34},2.6/1}
  \draw (0.06,\y) -- (-0.06,\y) node[left] {$\l$};
\draw[dashed] (0,1.3) -- (3.6,1.3) node[right] {$\nu_b$};
\foreach \x/\y/\k in {0.8/2.6/1,1.8/1.3/2,2.8/1.95/3} {
  \draw (\x,0) -- (\x,\y);
  \fill (\x,\y) circle (2pt);
  \node[below] at (\x,0) {$S_{b,\k}$};
}
\end{scope}
\end{tikzpicture}
\caption{The schematic drawing on the left assigns multiplicities $(1,2,4)$ and orders $(1,1,3)$ to three components. The minimum ratio on the right is $\nu_b=\frac12$.}\label{fig:fibre}
\end{figure}

By the projection formula, $f_*\omega_{Y/B}=M\otimes\omega_B^{-1}$.
We put
\begin{equation}\label{eq:ell}
\ell=\deg f_*\omega_{Y/B}=\deg M-(2g-2).
\end{equation}
For $B=\PP^1$, this gives $\deg M=\ell-2$.

\subsection{Local generators and uniqueness}\label{subsec:uniqueness}

We give a criterion for a local section to generate $M$ and prove the uniqueness of the decomposition in \eqref{eq:formula}.

\begin{lemma}\label{lem:local-generator}
Let $U$ be a connected complex manifold of dimension three, and let $f\colon U\to\Delta$ be a proper surjective holomorphic map with connected fibers to a disk around $b$.
Let $S_b$ and $S_{b,i}$ be as in \cref{subsec:setting}.
Suppose that $f$ is smooth over $\Delta\setminus\{b\}$ and that $K_F$ is trivial for every fiber $F$ over $\Delta\setminus\{b\}$.
Let $v\in H^0(U,\omega_U)$ be a section whose divisor is supported in $S_b$ and does not satisfy $\operatorname{div}(v)\ge f^*(b)$.
Then $v$ generates $f_*\omega_U$ over $\Delta$.
In particular, the orders of $v$ along the components $S_{b,i}$ are the canonical orders $a_{b,i}$.
\end{lemma}

\begin{proof}
The proof of \cref{thm:formula} uses only the properness of $f$ and the fibers over the regular values.
Hence $f_*\omega_U$ is a line bundle on $\Delta$, and the orders along the $S_{b,i}$ of a generator near $b$ are the canonical orders.
Let $c\in\Delta$, and let $\sigma$ be a generator of $f_*\omega_U$ on a disk $\Delta_c\subset\Delta$ around $c$.
Then $v=(h\circ f)\,\sigma$ on $f^{-1}(\Delta_c)$ for a holomorphic function $h$ on $\Delta_c$.
So the divisor of $v$ on $f^{-1}(\Delta_c)$ is the sum of the divisor of $\sigma$ and the pullback of the divisor of $h$.
If $h$ vanished at a point $c'\ne b$, the divisor of $v$ would contain the fiber over $c'$, which does not lie in $S_b$.
If $h$ vanished at $b$, we would have $\operatorname{div}(v)\ge f^*(b)$.
Hence $h$ has no zeros, and $v$ generates $f_*\omega_U$ near $c$.
For $c=b$, the orders of $v$ and of $\sigma$ along each $S_{b,i}$ agree.
\end{proof}

\begin{lemma}\label{lem:unique}
Let $f\colon Y\to B$ be as in \cref{subsec:setting}, and let $M$ and $D$ be as in \cref{thm:formula}.
Suppose that $\omega_Y\cong f^*L\otimes\cO_Y(D')$ with a line bundle $L$ on $B$ and an effective vertical divisor $D'$ that contains no full fiber.
Then $L\cong M$ and $D'=D$.
\end{lemma}

\begin{proof}
Every fiber over $B^\circ$ is smooth and connected, so it is a reduced irreducible divisor.
Since $D'$ contains no full fiber, it has no component over $B^\circ$, and $D'$ is supported in $f^{-1}(\Sigma)$.
Fix an isomorphism $\omega_Y\cong f^*L\otimes\cO_Y(D')$, and let $s'$ be the canonical section of $\cO_Y(D')$.
For a section $e$ of $L$ over an open set $V\subset B$, the product $f^*e\otimes s'$ is a section of $\omega_Y$ over $f^{-1}(V)$, that is, a section of $M$ over $V$.
This defines an $\cO_B$-linear map $L\to M$.
Let $b\in B$, and let $e$ be a frame of $L$ on a disk $\Delta$ around $b$ with $\Delta\cap\Sigma\subset\{b\}$.
The divisor of $f^*e\otimes s'$ on $U=f^{-1}(\Delta)$ is the restriction of $D'$.
It is supported in $S_b$, and it is not $\ge f^*(b)$ because $D'$ contains no full fiber.
By \cref{lem:local-generator}, $f^*e\otimes s'$ generates $M$ over $\Delta$, and its orders along the components $S_{b,i}$ are the canonical orders $a_{b,i}$.
Hence $L\to M$ is an isomorphism, and $D'=D$.
\end{proof}

\subsection{Dependence on the smooth fibers}\label{subsec:smooth-part}

An $L^2$ condition characterizes holomorphic three-forms near fibers over $\Sigma$.
Hence the family over $B^\circ$ determines $M$.
Let $p\colon Z\to\Delta$ be a proper surjective holomorphic map from a complex manifold of positive dimension to a disk around $b$, smooth over $\Delta^*$.
For a holomorphic form $\varphi$ of top degree on $p^{-1}(\Delta^*)$, define its \emph{norm density} $\lVert\varphi\rVert^2$ on $\Delta^*$ by integrating $\varphi\wedge\bar\varphi$ over the fibers and multiplying by the constant that makes the density nonnegative.

Ueno \cite[Lemma~1.1 and Corollary~1.3]{Ue87} shows that a form of weight one that extends to one relative compactification extends to every other one.

\begin{lemma}\label{lem:l2}
Let $p\colon Z\to\Delta$ be a proper surjective holomorphic map from a connected complex manifold of positive dimension to a disk around $b$, smooth over $\Delta^*=\Delta\setminus\{b\}$.
A holomorphic form $\varphi$ of top degree on $p^{-1}(\Delta^*)$ extends to a holomorphic form on $Z$ if and only if its norm density $\lVert\varphi\rVert^2$, defined in \cref{subsec:smooth-part}, is integrable near $b$.
\end{lemma}

\begin{proof}
By Fubini's theorem, the integral of $\lVert\varphi\rVert^2$ over a punctured disk is, up to the constant, the integral of $\varphi\wedge\bar\varphi$ over its inverse image.
If $\varphi$ extends to $Z$, this integral converges for a smaller disk, since the inverse image of a closed disk is compact.
Conversely, if the integral converges, then $\varphi$ is locally $L^2$ near the analytic subset $p^{-1}(b)$ and extends across it \cite[Chapter~VIII, Lemma~7.3, p.~382]{De12}.
\end{proof}

\begin{lemma}\label{lem:smooth-part}
Let $f\colon Y\to B$ and $f'\colon Y'\to B$ be as in \cref{subsec:setting}, with the same set $\Sigma$.
Suppose that there is an $\cO_{B^\circ}$-linear isomorphism $\theta\colon f_*\omega_Y|_{B^\circ}\to f'_*\omega_{Y'}|_{B^\circ}$ that preserves the norm density.
Then $\theta$ extends to an isomorphism $f_*\omega_Y\cong f'_*\omega_{Y'}$ on $B$.
\end{lemma}

\begin{proof}
Let $b\in\Sigma$, and let $\Delta$ be a disk around $b$ with $\Delta\cap\Sigma=\{b\}$.
A section of $f_*\omega_Y$ over $\Delta^*$ is a holomorphic three-form on $f^{-1}(\Delta^*)$.
By \cref{lem:l2}, it extends to a section over $\Delta$ if and only if its norm density is integrable near $b$.
The same holds for $f'$.
Since $\theta$ preserves the norm density, a section $\varphi$ over $\Delta^*$ extends across $b$ if and only if $\theta(\varphi)$ does.
Hence $\theta$ maps $f_*\omega_Y(\Delta)$ bijectively onto $f'_*\omega_{Y'}(\Delta)$, and it extends to an isomorphism on $B$.
\end{proof}

In particular, a logarithmic transformation, which changes the threefold only over a finite set, changes neither $M$ nor $\ell$.
Indeed, enlarge $\Sigma$ by this set, which does not affect $M$, and apply \cref{lem:smooth-part} to the identity over $B^\circ$.

\subsection{Earlier formulas}\label{subsec:earlier-formulas}

We compare \cref{thm:formula} and its consequences in \cref{sec:plurigenera} with earlier results.
For projective parabolic fibrations with effective boundary, Fujino and Mori give a decomposition up to $\Q$-linear equivalence on a birational model \cite[Theorem~4.5]{FM00}.
Floris and Lazi\'c \cite[Theorem~4.2]{FL19} give an account.
With zero boundary and trivial canonical bundle on the generic fiber, the first plurigenus of that fiber is one.
The formula of Fujino and Mori for sections with round-downs then applies in every positive degree \cite[4.1 and Theorem~4.5(iii), pp.~175--178]{FM00}.
For related results, see Hacon and P\u{a}un \cite[Theorem~0.3]{HP24} on projective morphisms of compact K\"ahler varieties and Jiang \cite[Theorem~5.4]{Ji26} on klt-trivial fibrations over projective varieties.
The examples in \cref{thm:rational,thm:intro-examples} have $b_2=0$, so they are outside the K\"ahler setting.

For relatively minimal elliptic surfaces, Kodaira's formula gives the contribution from multiple fibers \cite[(3.1)]{CS26}.
The proof in \cite[Chapter~V, Theorem~(12.1), pp.~212--213]{BHPV04} also uses the divisor of the evaluation map.
For threefolds, Ueno \cite[pp.~56--57]{Ue87} discusses the invertibility of the direct image of the relative canonical bundle for fibers of geometric genus one and computes its degree.
The calculation of plurigenera in Example~6.1 of \cite{Ue87} at degree zero, which we recover in \cref{subsec:ueno}, already appears in an earlier paper of Ueno \cite[p.~482]{Ue80}.
Starting from the decomposition of $\omega_Y$ in \cref{thm:formula}, whose earlier sources are named in \cref{subsec:earlier}, we derive the formula in every degree by computing the allowed pole orders component by component.
The general fiber can be any surface with trivial canonical bundle.
The cup product in \cref{prop:further-conditions} appears in work of Viaclovsky \cite[Theorem~2.3]{Vi26d} for $S^6$ and more generally in the preprint \cite[Proposition~5.7]{Hex159} contributed by Alderliefste.
\section{Plurigenera and Kodaira dimension}\label{sec:plurigenera}

We compute all plurigenera from $M$ and $\nu_b$ and deduce the Kodaira dimension.
Let $f\colon Y\to B$ be as in \cref{subsec:setting}, and let $M$, $D$, $a_{b,i}$ and $\nu_b$ be as in \cref{thm:formula} and \eqref{eq:nu}.
We put
\begin{equation}\label{eq:delta}
\delta=\deg M+\sum_b\nu_b.
\end{equation}

The direct image of a multiple of $D$ depends only on the numbers $\nu_b$.

\begin{lemma}\label{lem:floor}
Let $f\colon Y\to B$ be as in \cref{subsec:setting}, let $D'=\sum_{b,i}a'_{b,i}S_{b,i}$ be an effective vertical divisor on $Y$, and put $\nu'_b=\min_ia'_{b,i}/m_{b,i}$.
Then
\[
f_*\cO_Y(mD')=\cO_B\Bigl(\sum_b\lfloor m\nu'_b\rfloor\,b\Bigr)\qquad\text{for every }m\ge1.
\]
\end{lemma}

\begin{proof}
A local section over a disk at $b$ is a meromorphic function on $U$ with poles bounded by $mD'$.
It is a meromorphic pullback, since multiplication by a large power of $t$ makes it holomorphic and $f_*\cO_Y=\cO_B$.
A pole of order $r$ downstairs is allowed precisely when $r m_{b,i}\le m a'_{b,i}$ for every $i$, or $r\le\lfloor m\nu'_b\rfloor$.
\end{proof}

Let $N_0$ be the least common denominator of the numbers $\nu_b$, with $N_0=1$ if all of them vanish.
We put
\begin{equation}\label{eq:divisor-e}
L_0=M^{\otimes N_0}\otimes\cO_B\Bigl(\sum_bN_0\nu_b\,b\Bigr),\qquad
E=N_0\Bigl(D-\sum_b\nu_bf^*(b)\Bigr)=\sum_{b,i}N_0(a_{b,i}-\nu_bm_{b,i})S_{b,i}.
\end{equation}
The line bundle $L_0$ has degree $N_0\delta$.
The coefficients of $E$ are nonnegative integers and vanish on every component attaining the minimum in \eqref{eq:nu}.
Hence $E$ is effective and omits at least one component of each fiber.
By \eqref{eq:formula},
\begin{equation}\label{eq:power}
K_Y^{\otimes N_0}\cong f^*L_0\otimes\cO_Y(E).
\end{equation}

\begin{theorem}\label{thm:kodaira-dimension}
Let $f\colon Y\to B$ be as in \cref{subsec:setting}, with $M$ and $D$ as in \cref{thm:formula}.
Use the notation of \eqref{eq:nu}, \eqref{eq:delta} and \eqref{eq:divisor-e}.
For every $m\ge1$,
\begin{equation}\label{eq:plurigenera}
P_m(Y)=h^0\Bigl(B,\,M^{\otimes m}\otimes\cO_B\Bigl(\sum_b\lfloor m\nu_b\rfloor\,b\Bigr)\Bigr).
\end{equation}
The sign of $\delta$ determines $\kappa(Y)$ except when $\delta=0$.
\begin{enumerate}
\item\label{it:delta-negative} If $\delta<0$, then all $P_m(Y)$ vanish and $\kappa(Y)=-\infty$.
\item\label{it:delta-positive} If $\delta>0$, then $\kappa(Y)=1$.
\item\label{it:delta-zero} If $\delta=0$, then $\kappa(Y)=0$ if $L_0$ is torsion in $\Pic(B)$, and $\kappa(Y)=-\infty$ otherwise.
\end{enumerate}
Suppose that $B=\PP^1$ and $\delta=0$.
Then $\kappa(Y)=0$, and $P_m(Y)=1$ if $N_0$ divides $m$ and $P_m(Y)=0$ otherwise.
Moreover, $K_Y^{\otimes N_0}\cong\cO_Y(E)$, and the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:torsion} The canonical bundle $K_Y$ is torsion.
\item\label{it:e-zero} The divisor $E$ is zero.
\item\label{it:proportional} For every $b$, the vector $(a_{b,i})_i$ is proportional to $(m_{b,i})_i$, that is, $a_{b,i}=\nu_bm_{b,i}$ for all $i$.
\end{enumerate}
If these conditions hold, then $K_Y$ has order exactly $N_0$.
\end{theorem}

\begin{proof}
Let $M_m$ denote the line bundle on the right of \eqref{eq:plurigenera}.
By \eqref{eq:formula}, \cref{lem:floor} and the projection formula, $f_*(\omega_Y^{\otimes m})$ is $M_m$.
Each section upstairs is a pullback times the fixed section with divisor $mD-\sum_b\lfloor m\nu_b\rfloor f^*(b)$.
Thus every pluricanonical map factors through $f$.

Since $\lfloor m\nu_b\rfloor\le m\nu_b$, we have $\deg M_m=m\deg M+\sum_b\lfloor m\nu_b\rfloor\le m\delta$.
Equality holds if and only if $m\nu_b$ is an integer for every $b$, that is, if and only if $N_0$ divides $m$.
For $m=kN_0$, the definition \eqref{eq:divisor-e} gives $M_m=L_0^{\otimes k}$.

For $\delta<0$, all $P_m$ with $m>0$ vanish.

For $\delta>0$, the line bundle $L_0^{\otimes k}=M_{kN_0}$ has degree $kN_0\delta$, so it is very ample on $B$ for large $k$.
By the first paragraph of the proof, the pluricanonical map of $Y$ in degree $kN_0$ is then the composition of $f$ with an embedding of $B$.
Its image is a curve, so $\kappa(Y)\ge1$.
Every pluricanonical map factors through $f$, so no image has dimension greater than one.
Thus $\kappa(Y)=1$ \cite[Definition~1.4, p.~284]{Ue73}.

For $\delta=0$, a nonzero section of $M_m$ forces $\deg M_m=0$.
A line bundle of degree zero with a nonzero section is trivial.
Thus $P_m=1$ when $m=kN_0$ and $L_0^{\otimes k}$ is trivial, and $P_m=0$ otherwise.
Hence $\kappa(Y)=0$ if $L_0$ is torsion and $\kappa(Y)=-\infty$ otherwise.
On $\PP^1$, every line bundle of degree zero is trivial.

Over $\PP^1$ with $\delta=0$, \eqref{eq:power} gives $K_Y^{\otimes N_0}\cong\cO_Y(E)$.
If $K_Y$ is torsion, a positive multiple of $E$ is effective and principal, hence zero by compactness.
Conversely, if $E=0$, then $K_Y$ has order $N_0$, since no smaller positive degree admits a section.
By \eqref{eq:divisor-e}, $E=0$ is equivalent to the proportionality in \ref{it:proportional}.
\end{proof}

A line bundle of degree $d\ge0$ on $B$ has at most $d+1$ independent sections.
Hence, by \eqref{eq:plurigenera},
\begin{equation}\label{eq:plurigenera-bound}
P_m(Y)\le m\delta+1\qquad\text{for all }m\ge1,\text{ if }\delta\ge0,
\end{equation}
and for $B=\PP^1$ equality holds if $N_0$ divides $m$.
\section{Torsion canonical bundles and irreducible supports}\label{sec:torsion}

This section shows that the canonical bundle of a threefold $Y$ with $H_1(Y,\Z)=0$ and $b_3(Y)=0$ is not torsion.

\subsection{Torsion canonical bundles}\label{subsec:no-torsion}

We show that conditions on the homology of a threefold, with no assumption of a fibration, exclude a torsion canonical bundle.

\begin{theorem}\label{thm:no-torsion}
Let $Y$ be a threefold.
\begin{enumerate}
\item\label{it:no-three-forms} If $H^3(Y,\C)=0$, then $h^0(Y,K_Y)=0$. In particular, $K_Y$ is not trivial.
\item\label{it:no-torsion-bundles} If $H_1(Y,\Z)=0$, then every torsion line bundle on $Y$ is trivial.
\item\label{it:not-torsion} If $H_1(Y,\Z)=0$ and $b_3(Y)=0$, then $K_Y$ is not a torsion line bundle.
\end{enumerate}
\end{theorem}

For complex structures on $S^6$, the vanishing of $h^0(K_Y)$ and the fact that $K_Y$ is not torsion are in \cite[Proposition~10.1 and the remark after Corollary~10.2]{HKP}.
\Cref{thm:no-torsion} extends this to threefolds with $H_1(Y,\Z)=0$ and $b_3(Y)=0$.

\begin{proof}
\ref{it:no-three-forms} A holomorphic three-form $\Omega$ is closed by type and exact since $H^3(Y,\C)=0$.
Thus $\int_Y i\Omega\wedge\bar\Omega=0$ by Stokes' theorem.
The integrand is nonnegative and positive wherever $\Omega\ne0$, so $\Omega=0$.

\ref{it:no-torsion-bundles} Let $L$ be a line bundle on $Y$ with $L^{\otimes k}\cong\cO_Y$, and let $\mu_k$ be the group of $k$-th roots of unity.
The sequence $1\to\mu_k\to\cO_Y^*\to\cO_Y^*\to1$, in which the map $\cO_Y^*\to\cO_Y^*$ is the $k$-th power, is exact, because a holomorphic function without zeros has local $k$-th roots.
The isomorphism classes of line bundles form the group $H^1(Y,\cO_Y^*)$ \cite[Chapter~V, Section~11, p.~267]{De12}.
So the class of $L$ comes from $H^1(Y,\mu_k)$, which is $\operatorname{Hom}(H_1(Y,\Z),\mu_k)$ by the universal coefficient theorem \cite[Theorem~3.2, p.~195]{Ha02}.
This group is zero.

\ref{it:not-torsion} By \ref{it:no-torsion-bundles}, a torsion canonical bundle would be trivial, contrary to \ref{it:no-three-forms}.
\end{proof}

\begin{corollary}\label{cor:degree}
Let $f\colon Y\to B$ be as in \cref{subsec:setting}, with $M=f_*\omega_Y$ and with $\ell$ as in \eqref{eq:ell}, and suppose that $b_3(Y)=0$.
Then $h^0(B,M)=0$, and hence $\deg M\le g-1$.
For $B=\PP^1$, this means that $\deg M\le-1$ and $\ell\le1$.
\end{corollary}

\begin{proof}
By the definition of $M$ and by \cref{thm:no-torsion}~\ref{it:no-three-forms}, $h^0(B,M)=h^0(Y,K_Y)=0$.
By the Riemann--Roch theorem on $B$, $h^0(B,M)\ge\deg M+1-g$.
\end{proof}

\subsection{Threefolds with vanishing second Betti number}\label{subsec:irreducible}

We apply \cref{thm:kodaira-dimension,thm:no-torsion} to the algebraic reduction of a threefold with vanishing second Betti number.
Let $X$ be a threefold with $b_2(X)=0$, $e(X)>0$ and $a(X)>0$.
By \cite[Theorem~1.1]{B1}, we have $b_1(X)=b_3(X)=0$, $e(X)=2$ and $a(X)=1$.
The theorem also shows that the algebraic reduction of $X$ is a fibration $f\colon X\to\PP^1$ whose smooth fibers are complex tori.
Thus $f$ satisfies the hypotheses of \cref{subsec:setting} with $\Sigma$ the set of critical values.
We use the notation of \cref{sec:formula,sec:plurigenera} for $f$.

\begin{corollary}\label{cor:irreducible}
Let $X$ be a threefold with $b_2(X)=0$, $e(X)>0$, $a(X)>0$ and $H_1(X,\Z)=0$, and let $f\colon X\to\PP^1$ be its algebraic reduction.
Use the notation of \cref{subsec:setting,thm:formula} and \eqref{eq:delta} for $f$.
\begin{enumerate}
\item\label{it:kappa-zero} The Kodaira dimension $\kappa(X)$ is zero if and only if $\delta=0$. In this case, there is a fiber whose canonical orders $(a_{b,i})_i$ are not proportional to its multiplicities $(m_{b,i})_i$. In particular, this fiber has reducible support.
\item\label{it:all-irreducible} If every fiber of $f$ has irreducible support, then $\delta\ne0$, and $\kappa(X)=-\infty$ for $\delta<0$ and $\kappa(X)=1$ for $\delta>0$.
\end{enumerate}
\end{corollary}

\begin{proof}
\ref{it:kappa-zero} The equivalence is \cref{thm:kodaira-dimension} for $B=\PP^1$.
Let $\delta=0$.
If the canonical orders were proportional to the multiplicities on every fiber, then $K_X$ would be torsion by \cref{thm:kodaira-dimension}.
This contradicts \cref{thm:no-torsion}~\ref{it:not-torsion}, since $b_3(X)=0$.
On a fiber with irreducible support, both vectors have one entry, so they are proportional.
Hence a fiber on which they are not proportional has reducible support.

\ref{it:all-irreducible} By \ref{it:kappa-zero}, $\delta\ne0$, and the values of $\kappa(X)$ are those of \cref{thm:kodaira-dimension}.
\end{proof}

\subsection{Local values at irreducible supports}\label{subsec:local-values}

At a fiber with irreducible support, $\nu_b$ is determined by the multiplicity and the canonical order, and the dualizing sheaf of the support restricts the values of $\nu_b$.
Let $S$ be a possibly singular compact reduced divisor in a complex manifold of dimension three.
Its dualizing sheaf $\omega_S$ is a line bundle.

\begin{proposition}\label{prop:local-value}
Let $f\colon Y\to B$ be as in \cref{subsec:setting}, let $f^*(b)=m_bS$ with $S$ irreducible, and let $a$ be the canonical order along $S$.
Let $\nu_b$ be as in \eqref{eq:nu}.
After shrinking $\Delta$, the following hold for $U=f^{-1}(\Delta)$.
\begin{enumerate}
\item\label{it:adjunction} We have $K_U\cong\cO_U(aS)$, $0\le a<m_b$, $\nu_b=a/m_b$ and $\omega_S\cong\cO_U((a+1)S)|_S$.
\item\label{it:normal-order} The line bundle $\cO_U(S)|_S$ has order exactly $m_b$ in $\Pic(S)$.
\item\label{it:values} The order $n$ of $\omega_S$ in $\Pic(S)$ is finite and divides $m_b$, and there is an integer $j$ with
\begin{equation}\label{eq:local-value}
\frac{a+1}{m_b}=\frac jn,\qquad \nu_b=\frac jn-\frac1{m_b},\qquad 1\le j\le n,\qquad\gcd(j,n)=1.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{it:adjunction} Since $f^*M$ is trivial on $U$, \cref{thm:formula} gives $K_U\cong\cO_U(aS)$, $0\le a<m_b$ and $\nu_b=a/m_b$.
By the local complete intersection calculation in \cite[pp.~89--91]{RR70}, $\omega_S=\mathcal{E}\!xt^1_U(\cO_S,K_U)$.
Dualizing $\cO_U(-S)\to\cO_U$ gives the cokernel $K_U(S)|_S\cong\cO_U((a+1)S)|_S$.
For the algebraic calculation see \cite[2.13~(a), p.~709]{Re94}.
In the torus case with $b_1(Y)=b_2(Y)=0$, the same adjunction argument gives $\omega_S^{\otimes m_b}\cong\cO_S$ in \cite[Proposition~13.4, Step~1]{Hex159}.

\ref{it:normal-order} We show that a smaller order would give a root of $t$ on $U$.
Since $t$ generates $\cO_U(-m_bS)$, the order $d$ of $\cO_U(S)|_S$ divides $m_b$.
Suppose $r=m_b/d>1$.
Locally, $t$ is a unit times the $m_b$-th power of an equation of $S$.
Thus the germs of generators $h$ of $\cO_U(-dS)$ with $h^r=t$ form a degree-$r$ covering $R\to U$, whose transition functions are $r$-th roots of unity.

Let $t_S$ be the frame of $\cO_U(-m_bS)|_S$ induced by the generator $t$.
Over $S$, the covering parametrizes frames of $\cO_U(-dS)|_S$ whose $r$-th powers equal $t_S$.
By the definition of $d$, this line bundle has a global frame.
Its $r$-th power differs from $t_S$ by a nonzero constant since $S$ is compact, connected and reduced.
Rescaling gives a section of $R$ over $S$, which extends to a neighborhood by compactness and local triviality.
By properness, we may shrink $\Delta$ so this neighborhood contains $U$.
The resulting holomorphic function $h$ with $h^r=t$ descends by $f_*\cO_U=\cO_\Delta$, contradicting the simple zero of $t$.

\ref{it:values} By \ref{it:adjunction} and \ref{it:normal-order}, the order of $\omega_S$ is $n=m_b/\gcd(m_b,a+1)$.
Put $j=(a+1)/\gcd(m_b,a+1)$.
Then $\gcd(j,n)=1$, and $1\le j\le n$ because $1\le a+1\le m_b$.
\end{proof}

If $\omega_S$ is trivial, for example for a smooth torus, then $\nu_b=1-1/m_b$ by \eqref{eq:local-value}.
By \eqref{eq:local-value}, a fiber with irreducible support contributes nothing to $\delta$ if and only if $a=0$, that is, $n=m_b$ and $j=1$.
\section{Known torus fibrations and examples of Ueno}\label{sec:families}

We compute the invariants of \cref{thm:formula,thm:kodaira-dimension} for the torus fibrations over $\PP^1$ that are described in recent preprints on the six-sphere, and for the threefolds of \cite[Section~6]{Ue87}.
In both cases, the canonical bundle is printed in the source or follows from the construction, so that the examples also test the formulas.

\subsection{Torus fibrations over the projective line}\label{subsec:known-families}

\Cref{tab:families} lists four families of threefolds with a fibration over $\PP^1$ whose smooth fibers are complex tori of dimension two.
We quote their construction and their printed canonical bundles from the preprints named in the table.
In each family, the critical fibers have irreducible support.
We write $S'$ for the support of the fiber whose multiplicity is $3$ or $3r$, and $S''$ for the support of the fiber whose multiplicity is $4$ or $4s$.

\begin{table}[ht]
\centering
\caption{Torus fibrations over $\PP^1$. The threefolds from combs with $q$ teeth in \cite[Theorem~1.1]{Vi26d} have multiple fibers of multiplicities $3$ and $4$. The column $\nu_b$ lists the values at the multiple fibers in the order of their supports $S'$, $S''$ when both occur. In the first three rows, $\delta<0$, so all plurigenera vanish and $\kappa=-\infty$. The bundle in the last row is printed in \cite[Lemma~3.3]{LG26}. In the last row, $\kappa$ is $-\infty$, $0$ or $1$ according to the sign of $rs-4s-3r$, and \eqref{eq:log-plurigenera} gives the plurigenera. For $r=1$, the fiber of multiplicity $3r$ has $\nu_b=0$.}
\label{tab:families}
\begin{tabular}{@{}lllll@{}}
\toprule
Family & $M$ & $D$ & $\nu_b$ & $\delta$ \\
\midrule
multiplicities $3,4$ \cite{AC26} & $\cO(-1)$ & $2S''$ & $0$, $\frac12$ & $-\frac12$ \\[2pt]
multiplicity $4$ \cite{Vi26c} & $\cO(-1)$ & $0$ & $0$ & $-1$ \\[2pt]
from combs, $q\ge12$ \cite{Vi26d} & $\cO(-2q-1)$ & $2S''$ & $0$, $\frac12$ & $-2q-\frac12$ \\[2pt]
multiplicities $3r,4s$ \cite{Vi26a} & $\cO(-1)$ & $(r-1)S'+(3s-1)S''$ & $\frac{r-1}{3r}$, $\frac{3s-1}{4s}$ & $\frac{rs-4s-3r}{12rs}$ \\
\bottomrule
\end{tabular}
\end{table}

By \cref{lem:unique}, the printed formulas give $M$ and $D$ in the first two rows.
For the first family, \cite[Proposition~9.11]{AC26} gives $K_Y\cong f^*\cO(-1)\otimes\cO_Y(2S'')$, and $D=2S''$ contains no full fiber because $2<4$.
By \cref{thm:kodaira-dimension}, $P_m=0$ for every $m\ge1$, because $-m+\lfloor m/2\rfloor<0$.
Here, $\ell=\deg M+2=1$, which is the largest value that \cref{cor:degree} allows.
The second family has a fiber of multiplicity $4$ and three reduced critical fibers, and $K_Y\cong f^*\cO(-1)$ is \cite[(6.1)]{Vi26c}.
So the canonical order is zero also at the fiber of multiplicity four.

The threefolds of \cite[Theorem~1.1]{Vi26d} are obtained from a fibration $f_{\mathrm o}\colon Y_{\mathrm o}\to\PP^1$ with multiple fibers of multiplicities $3$ and $4$ and one reduced irreducible critical fiber.
The construction smooths a \emph{comb}, which is a nodal curve in the sense of \cite[Definition~5.2]{Vi26d}, and depends on an integer $q\ge12$, the number of teeth of the comb.
We refer to these threefolds as the threefolds from combs.
By \cite[Proposition~9.3 and its proof]{Vi26d}, $M\cong\cO(-2q-1)$, and along the support of each critical fiber the coefficient of $D$ is less than the multiplicity.
At the reduced fiber, the coefficient is zero.
Let $S$ be the support of one of the multiple fibers.
By \cref{prop:local-value}, the order of $\cO(S)|_S$ in $\Pic(S)$ is the multiplicity of the fiber, and the canonical order $a$ along $S$ is the only nonnegative integer less than this multiplicity with $\omega_S\cong(\cO(S)|_S)^{\otimes(a+1)}$.
So $a$ depends only on the surface $S$ and the line bundle $\cO(S)|_S$.
By \cite[Proposition~6.2 and its proof]{Vi26d}, a neighborhood of the fiber is the quotient of a smooth family of tori over a disk by a free action of a finite cyclic group.
The central torus and the action on it are the same as for $Y_{\mathrm o}$.
The surface $S$ is the quotient of the central torus, and $\cO(-S)|_S$ is given by the character by which the group acts on the coordinate of the disk.
Hence $S$, $\cO(S)|_S$ and $a$ are the same as for $Y_{\mathrm o}$.
For both constructions of $Y_{\mathrm o}$ cited in \cite[Theorem~1.1]{Vi26d}, the canonical orders along $S'$ and $S''$ are $0$ and $2$, respectively.
For one construction, \cite[Proposition~9.11]{AC26} gives the divisor directly.
The same canonical bundle is written as $\cO_{Y_{\mathrm o}}(-2S'')$ in \cite[p.~21]{KLLMV26}, since $4S''$ is a full fiber.
For Engel's construction \cite[Theorem~4.1]{En26}, the determinant line $L$ on the orbifold base is the same as for the first construction \cite[pp.~21--22 and (5), p.~23]{KLLMV26}.
Thus the pullback formula in \cite[Lemma~2, p.~19]{KLLMV26} gives the same canonical orders.
So $D=2S''$ and $\delta=-2q-\frac12$.

By \cite[Theorem~1.1]{Vi26d}, the threefolds from combs have the same critical values, multiplicities, reduced critical fibers and integral monodromy as $Y_{\mathrm o}$.
But $\ell=1-2q$ for the threefolds from combs, and $\ell=1$ for $Y_{\mathrm o}$.
Hence these data do not determine $\ell$.

\subsection{Multiplicities \texorpdfstring{$3r$}{3r} and \texorpdfstring{$4s$}{4s}}\label{subsec:log-family}

In \cite[Section~2.1]{Vi26a}, logarithmic transformations are applied over the points $0$ and $1$ to a fibration over $\PP^1$ that depends on a parameter $u$.
The result is a threefold $Y$ with a fibration $f\colon Y\to\PP^1$ that is smooth over the complement of $0$, $1$ and $\infty$.
For integers $r,s\ge1$, the critical fibers are $f^*(0)=3rS'$, $f^*(1)=4sS''$ and a reduced irreducible fiber over $\infty$.
The \emph{logarithmic transformation data} of \cite[(2.11), (2.12)]{Vi26a} impose a coprimality condition on each multiplicity and a coefficient of the corresponding translation.
This allows $3r$ and $4s$ to have a common factor.

For data satisfying \cite[(3.9)]{Vi26a}, the determinant line $L$ on the orbifold base in \cite[p.~22 and (5), p.~23]{KLLMV26} pulls back to
\[
f^*\cO(-1)\otimes\cO_Y(rS'+3sS'').
\]
The orbifold canonical bundle in \cite[p.~20]{KLLMV26} pulls back to
\[
f^*\cO(-2)\otimes\cO_Y\bigl((3r-1)S'+(4s-1)S''\bigr).
\]
By \cite[Lemma~2, p.~19]{KLLMV26}, the tensor product of these pullbacks is $K_Y$.
Since $3rS'\sim4sS''\sim f^*(\mathrm{pt})$, we obtain
\[
K_Y\cong f^*\cO(-1)\otimes\cO_Y\bigl((r-1)S'+(3s-1)S''\bigr).
\]
For coprime multiplicities and admissible translations, \cite[Proposition~24.3]{Hex851} states the formula including the divisor.
The formula is stated for all $r$ and $s$ in \cite[Lemma~3.3]{LG26}.
We derive the formula from the case $r=s=1$.

\begin{lemma}\label{lem:log-family}
Let $u$ be a parameter as in \cite[Theorem~1.1]{Vi26a}.
Suppose that for some logarithmic transformation data with $r=s=1$, the threefold $f_{1,1}\colon Y_{1,1}\to\PP^1$ constructed from $u$ has the following property.
With $S_{1,1}''$ defined by $f_{1,1}^*(1)=4S_{1,1}''$, the canonical bundle of $Y_{1,1}$ is $f_{1,1}^*\cO(-1)\otimes\cO(2S_{1,1}'')$.
Let $f\colon Y\to\PP^1$ be the threefold constructed from $u$ and any logarithmic transformation data of multiplicities $3r$ and $4s$ with $r,s\ge1$, and let $f^*(0)=3rS'$ and $f^*(1)=4sS''$.
Then
\[
\omega_Y\cong f^*\cO(-1)\otimes\cO_Y\bigl((r-1)S'+(3s-1)S''\bigr),
\]
and the two factors are the bundles $f^*M$ and $\cO_Y(D)$ of \cref{thm:formula}.
\end{lemma}

\begin{proof}
We compare a generator of $M$ on cyclic covers of neighborhoods of the multiple fibers.
For fixed $u$, the threefolds $Y$ and $Y_{1,1}$ share the open set $V$ over $\PP^1\setminus\{0,1,\infty\}$ \cite[Section~2.1]{Vi26a}.
The identity on $V$ preserves the norm density.
Thus \cref{lem:smooth-part} identifies $f_*\omega_Y$ and $(f_{1,1})_*\omega_{Y_{1,1}}$ as the same extension $M$.
By \cref{lem:unique}, $M\cong\cO(-1)$ and the canonical orders for $Y_{1,1}$ at $0,1,\infty$ are $0,2,0$.
The reduced irreducible fiber of $Y$ over $\infty$ also has order zero.

Let $t$ be a coordinate of $\PP^1$ at the point $0$, let $\theta$ be a generator of $M$ near this point, and let $U_{1,1}$ be a small neighborhood of the fiber of $f_{1,1}$.
There is a finite \'etale cover $\hat U_{1,1}\to U_{1,1}$, where $\hat U_{1,1}$ is a smooth family of tori over a disk with coordinate $z$ and $z^3=t$.
Since the canonical order of $Y_{1,1}$ is zero, the pullback of $\theta$ to $\hat U_{1,1}$ has no zeros.
Thus the pullback is $\Omega\wedge dz$ for a nowhere vanishing holomorphic relative two-form $\Omega$.
We take the wedge product with $dz$ using any local lift of $\Omega$ to a holomorphic two-form.
The result is independent of the lift since two lifts differ by a form with a factor $dz$.
The corresponding cover $\hat U$ for $Y$ is the pullback of $\hat U_{1,1}$ by $z=w^r$.
Over $w\ne0$, the maps of the two covers to $V$ differ by translations of the fibers that depend, locally, holomorphically on $w$ \cite[Proposition~2.3]{Vi26a}.
These translations preserve the relative form $\Omega$ since holomorphic two-forms on tori are translation invariant.
Hence the translations preserve $\Omega\wedge dz$.
The pullback of $\theta$ to $\hat U$ is therefore
\[
\Omega\wedge d(w^r)=r\,w^{r-1}\,\Omega\wedge dw .
\]
It vanishes to order $r-1$ along the central fiber.
Since $\hat U$ is \'etale over a neighborhood of $S'$, the canonical order along $S'$ is $r-1$.

At $1$, use a local coordinate $t$ and the cover $z^4=t$.
The initial order $2$ gives $z^2\,\Omega\wedge dz$ for a nowhere vanishing relative two-form $\Omega$.
The wedge product is again independent of the lift and invariant under translations.
Under $z=w^s$, the factors $z^2$ and $dz$ contribute orders $2s$ and $s-1$, giving order $3s-1$ along $S''$.
\end{proof}

For $r=s=1$, the calculation with $L$ gives the hypothesis on $Y_{1,1}$ for data satisfying \cite[(3.9)]{Vi26a}.
Such data exist by \cite[Theorem~3.2]{Vi26a} since $3$ and $4$ are coprime.
By \cref{thm:kodaira-dimension},
\begin{equation}\label{eq:log-plurigenera}
P_m(Y)=\max\Bigl(0,\,1-m+\Bigl\lfloor\frac{m(r-1)}{3r}\Bigr\rfloor+\Bigl\lfloor\frac{m(3s-1)}{4s}\Bigr\rfloor\Bigr),
\qquad
\delta=\frac{rs-4s-3r}{12rs}.
\end{equation}
The expression for $P_m(Y)$ in \eqref{eq:log-plurigenera} agrees with \cite[Theorem~3.7]{LG26}.
The equation $rs=4s+3r$ is equivalent to $(r-4)(s-3)=12$, so exactly six pairs $(r,s)$ have $\delta=0$ and $\kappa(Y)=0$.
The equation $(r-4)(s-3)=12$, its six solutions and the corresponding orders $N_0$ appear in \cite[Section~3.2 and Table~3]{LG26}.
Since all supports are irreducible, $K_Y$ then has order $N_0$ by \cref{thm:kodaira-dimension}.
This is the least common denominator of the two positive numbers $\nu_b$.
\begin{center}
\begin{tabular}{@{}lcccccc@{}}
\toprule
$(r,s)$ & $(5,15)$ & $(6,9)$ & $(7,7)$ & $(8,6)$ & $(10,5)$ & $(16,4)$ \\
\midrule
multiplicities & $15,60$ & $18,36$ & $21,28$ & $24,24$ & $30,20$ & $48,16$ \\[2pt]
positive $\nu_b$ & $\frac4{15},\frac{11}{15}$ & $\frac5{18},\frac{13}{18}$ & $\frac27,\frac57$ & $\frac7{24},\frac{17}{24}$ & $\frac3{10},\frac7{10}$ & $\frac5{16},\frac{11}{16}$ \\[2pt]
$N_0$ & $15$ & $18$ & $7$ & $24$ & $10$ & $16$ \\
\bottomrule
\end{tabular}
\end{center}
In all six cases, the two multiplicities have a common factor, so $H_1(Y,\Z)\ne0$ by \cref{lem:gcd}, which we prove in \cref{subsec:necessary}.

\subsection{Examples of Ueno}\label{subsec:ueno}

The examples in \cite[Section~6]{Ue87} are fibrations over curves whose smooth fibers have $\kappa=0$, and most of the base curves are not $\PP^1$.
We compare them with \cref{thm:kodaira-dimension}, and we correct the critical fibers in Example~6.3.
\Cref{tab:ueno} compares the computed and printed Kodaira dimensions.
In each example, $Y$ denotes the threefold and $f$ the fibration.
Every $Y$ satisfies $b_1(Y)>0$ or $b_2(Y)>0$, because the base has positive genus except possibly in Example~6.3, where a component of a fiber has a normal bundle with nonzero Chern class.

\begin{table}[ht]
\centering
\caption{Examples of \cite[Section~6]{Ue87}. The column $\kappa$ gives the value by \cref{thm:kodaira-dimension}. In Examples~6.1--6.3, the branch divisor of $\hat C\to C$ has degree $4d$. Let $g_C$ be the genus of $C$ and $c$ the exponent of the pullback of $\cO(1)$ to $C$ in the vector bundle construction. Then $d_0=2c-g_C+1$. In Example~6.5, the smooth fibers are assumed to have trivial canonical bundle. The printed critical fibers, relative canonical bundle and odd plurigenera of Example~6.3 are corrected in \cref{prop:ueno-fibre}.}
\label{tab:ueno}
\begin{tabular}{@{}lp{0.4\textwidth}lll@{}}
\toprule
Example & Data & $\delta$ & $\kappa$ & Printed $\kappa$ \\
\midrule
6.1, 6.2 & smooth over $\hat C$, fibers tori (6.1) or Kummer surfaces (6.2) & $4(d-d_0)$ & see \eqref{eq:ueno-kappa} & the same \\[2pt]
6.3 & over $C$, with $4d$ fibers with reducible support & $2(d-d_0)$ & see \eqref{eq:ueno-kappa} & the same \\[2pt]
6.4 & torus bundle over an elliptic curve, $M$ not torsion & $0$ & $-\infty$ & $-\infty$ \\[2pt]
6.4, pullback & torus bundle over a curve of genus $g>1$ & $2g-2$ & $1$ & $1$ \\[2pt]
6.5 & one fiber with reducible support, over a curve of genus $g\ge1$ & $2g-2$ & $\min(g-1,1)$ & the same \\[2pt]
6.7 & 6.5 with a product of two elliptic curves as smooth fiber and $g=1$ & $0$ & $0$ & $0$ \\
\bottomrule
\end{tabular}
\end{table}

\subsubsection*{Examples 6.1 and 6.2}
Let $C\to\PP^1$ be a double cover by a curve of genus $g_C$, and let $A$ be the pullback of $\cO(1)$ to $C$.
The $2g_C+2$ branch points give the covering line bundle $\cO(g_C+1)$, so the ramification divisor has line bundle $A^{g_C+1}$ and $K_C\cong A^{g_C-1}$.
Let $c\ge g_C$ and $d\ge1$ be integers, and take $J\in\Pic^0(C)$ close to the trivial bundle.
In the total space of $A^d$, squaring the fiber coordinate and equating it to a general section of $A^{2d}$ defines a double cover $\hat C\to C$.
Ueno \cite[Examples~6.1 and~6.2]{Ue87} writes $n$ for $c$, $k$ for $d$ and $[t]$ for $J$.
Ueno constructs a smooth fibration by tori over $C$ as a quotient of the vector bundle $(A^c\otimes J)^{\oplus2}$ by a family of lattices.
We take all four generators on p.~66, where the printed sum starts at $2$.
The threefold $Y$ of Example~6.1 is its pullback to $\hat C$.
In Example~6.2, $Y$ is the minimal resolution of the quotient of that threefold by the involution $-1$ on the fibers, and its fibers are smooth Kummer surfaces.

In both examples, $f$ is smooth, so $D=0$.
The constant two-forms on the fibers of $(A^c\otimes J)^{\oplus2}$ are the sections of $A^{-2c}\otimes J^{-2}$.
They are invariant under $-1$ and give two-forms without zeros on the Kummer surfaces.
Since $K_{\hat C}$ is the pullback of $A^{g_C-1+d}$, in both examples $M$ is the pullback to $\hat C$ of $A^{g_C-1+d-2c}\otimes J^{-2}$, as printed in \cite[pp.~66--67]{Ue87}.
Put $d_0=2c-g_C+1$.
Then $\delta=\deg M=4(d-d_0)$.
If $d=d_0$, then $M$ is the pullback of $J^{-2}$.
The pullback $\Pic^0(C)\to\Pic^0(\hat C)$ is injective.
Indeed, the constant and linear terms in the fiber coordinate give the direct image $\cO_C\oplus A^{-d}$ of $\cO_{\hat C}$.
So if the pullback of $J'\in\Pic^0(C)$ is trivial, then $J'$ or $J'\otimes A^{-d}$ has a nonzero section.
The second bundle has negative degree.
So \cref{thm:kodaira-dimension} gives
\begin{equation}\label{eq:ueno-kappa}
\kappa(Y)=
\begin{cases}
-\infty,&d<d_0,\\
1,&d>d_0,
\end{cases}
\qquad\text{and, for }d=d_0,\qquad
\kappa(Y)=
\begin{cases}
0,&J\text{ torsion},\\
-\infty,&\text{otherwise}.
\end{cases}
\end{equation}
Moreover, for $d=d_0$, $P_m(Y)=1$ if $J^{2m}$ is trivial, and $P_m(Y)=0$ otherwise.
These plurigenera agree with the formula in \cite[Example~6.1]{Ue87}.

\subsubsection*{Example 6.3}
Let $\hat Y\to\hat C$ be the threefold of Example~6.1.
The involution of $\hat C$ over $C$, combined with $-1$ on the fibers, acts on $\hat Y$ with isolated fixed points, namely the $16$ points of order at most two on each of the $4d$ fibers over the ramification points.
At each singular point, the quotient is locally isomorphic to $\C^3/\{\pm1\}$.
Blowing up each such point once gives $Y$ with its induced map $f$ to $C$.
Over a branch point $b$, the fiber has a smooth Kummer component $S_{b,0}$ and $16$ components $S_{b,j}\cong\PP^2$ with $\cO_Y(S_{b,j})|_{S_{b,j}}\cong\cO(-2)$.
\Cref{fig:ueno-fibre} shows this fiber.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round]
  \draw[thick] (0,0) -- (7.6,0) node[right] {$S_{b,0}$: $(2,1)$};
  \foreach \x/\j in {0.8/1,2.2/2,3.6/3,6.6/16} {
    \draw[very thick,dashed] (\x,-0.5) -- (\x,1.3) node[above] {$S_{b,\j}$};
    \fill (\x,0) circle (2pt);
  }
  \node at (5.1,0.7) {$\cdots$};
  \node at (3.7,-1) {$S_{b,j}\cong\PP^2$: $(1,1)$ for $j=1,\dots,16$};
\end{tikzpicture}
\caption{Schematic picture of the fiber of \cite[Example~6.3]{Ue87} over a branch point $b$. Each pair gives the multiplicity and canonical order of the component (\cref{prop:ueno-fibre}). Ueno \cite[p.~67]{Ue87} gives multiplicity $1$ for $S_{b,0}$.}\label{fig:ueno-fibre}
\end{figure}

\begin{proposition}\label{prop:ueno-fibre}
Let $f\colon Y\to C$ be the fibration of \cite[Example~6.3]{Ue87}, with the notation of \cref{subsec:ueno}.
\begin{enumerate}
\item\label{it:ueno-fibre} The fiber over a branch point $b$ is $f^*(b)=2S_{b,0}+\sum_{j=1}^{16}S_{b,j}$.
\item\label{it:ueno-canonical} The canonical bundle is $\omega_Y\cong f^*M\otimes\cO_Y(D)$ with $M\cong K_C\otimes A^{-2c}\otimes J^{-2}$ and $D=\sum_b\sum_{j=0}^{16}S_{b,j}$.
So $\nu_b=\frac12$ at each branch point, and $\delta=2(d-d_0)$.
\item\label{it:ueno-plurigenera} The Kodaira dimension is given by \eqref{eq:ueno-kappa}.
For $d=d_0$, $P_m(Y)=1$ if $m$ is even and $J^{2m}$ is trivial, and $P_m(Y)=0$ otherwise.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{it:ueno-fibre}
Choose a coordinate $z$ on $\hat C$ at the ramification point so that $t=z^2$ is a coordinate on $C$ at $b$.
Choose linear fiber coordinates $x,y$ at a fixed point of the involution.
The involution is $(z,x,y)\mapsto(-z,-x,-y)$.
The involution acts freely near a general point of the fiber $z=0$.
Hence $z$ is a local equation of $S_{b,0}$ there and $t=z^2$ vanishes to order two.
On the blowup of the fixed point, put $z=z_1$, $x=z_1x_1$, $y=z_1y_1$.
The involution changes the sign of $z_1$ and fixes $x_1$ and $y_1$.
Thus $z_2=z_1^2$, $x_1$ and $y_1$ are coordinates on $Y$.
The equation $z_2=0$ defines the exceptional surface $S_{b,j}$.
Here, $t=z_2$ vanishes to order one.
The exceptional plane of the blowup is covered by this chart and by the two charts in which $x$ or $y$ replaces $z$.
On the chart $x=x_1$, $z=x_1z'$, $y=x_1y'$, the involution changes the sign of $x_1$ and fixes $z'$ and $y'$.
Thus $x_2=x_1^2$, $z'$ and $y'$ are coordinates on $Y$, with $S_{b,j}=\{x_2=0\}$ and $S_{b,0}=\{z'=0\}$, and $t=z^2=x_2z'^2$.
The chart for $y$ is obtained by exchanging $x$ and $y$.
Hence $t$ vanishes to order two along $S_{b,0}$ and to order one along $S_{b,j}$, and $S_{b,0}$ meets $S_{b,j}\cong\PP^2$ transversally in the line $z=0$.
The equations $z_2=z_1^2$ and $x_2=x_1^2$ show that the pullback of $S_{b,j}$ to the blowup of $\hat Y$ is twice the exceptional plane.
The normal bundle of this plane is $\cO(-1)$ \cite[Chapter~VII, Proposition~12.4]{De12}, and the plane maps isomorphically onto $S_{b,j}$.
Hence $\cO_Y(S_{b,j})|_{S_{b,j}}\cong\cO(-2)$.

\ref{it:ueno-canonical}
A section of $M$ near $b$ is an invariant form $h(z)\,dz\wedge dx\wedge dy$, so $h$ is odd.
Hence $\theta=2z\,dz\wedge dx\wedge dy=dt\wedge dx\wedge dy$ generates the invariant forms, and $M\cong K_C\otimes A^{-2c}\otimes J^{-2}$.
The order of $\theta$ along $S_{b,0}$ is one.
In the coordinates on the blowup, $\theta=2z_1^3\,dz_1\wedge dx_1\wedge dy_1=z_2\,dz_2\wedge dx_1\wedge dy_1$, so its order along $S_{b,j}$ is one as well.
In the chart with coordinates $x_2,z',y'$, we have $dz\wedge dx\wedge dy=x_1^2\,dz'\wedge dx_1\wedge dy'$ and hence $\theta=x_2z'\,dz'\wedge dx_2\wedge dy'$.
So $\theta$ has order one along both components also near their intersection.
In particular, $\theta$ is holomorphic on $Y$, and its divisor does not contain $f^*(b)$.
By \cref{lem:local-generator}, its orders are the canonical orders.
So $\nu_b=\min(\frac12,1)=\frac12$, and $\delta=2(g_C-1-2c)+4d\cdot\frac12=2(d-d_0)$.

\ref{it:ueno-plurigenera}
For $d\ne d_0$, the sign of $\delta$ gives \eqref{eq:ueno-kappa}.
Let $d=d_0$.
Then $\deg M=-2d$, and the least common denominator of the $\nu_b$ is $2$.
The branch divisor is the divisor of a section of $A^{2d}$, so the line bundle $L_0$ of \cref{thm:kodaira-dimension} is $M^2\otimes A^{2d}\cong A^{2(g_C-1-2c+d)}\otimes J^{-4}=J^{-4}$.
It is torsion if and only if $J$ is.
For even $m$, $P_m(Y)=1$ if and only if $L_0^{m/2}=J^{-2m}$ is trivial.
For odd $m$, the line bundle in \eqref{eq:plurigenera} has degree $-2dm+4d\cdot\frac{m-1}2=-2d<0$.
Hence $P_m(Y)=0$.
\end{proof}

The fiber printed in \cite[p.~67]{Ue87} is $S_{b,0}+\sum_jS_{b,j}$.
In our notation, omitting a redundant pullback by the double cover since the base is already $C$, the printed relative canonical bundle is
\begin{equation}\label{eq:ueno-printed}
\omega_{Y/C}=f^*(A^{d-2c}\otimes J^{-2})\otimes\cO_Y\Bigl(\sum_b\sum_{j=1}^{16}S_{b,j}\Bigr).
\end{equation}
Neither is consistent with the geometry of the exceptional surfaces.
We restrict to $S_{b,j}\cong\PP^2$ with $j\ge1$, where $\cO_Y(S_{b,j})$ has degree $-2$ and $\cO_Y(S_{b,0})$ has degree $1$, because $S_{b,0}$ meets $S_{b,j}$ transversally in the line $z=0$.
\begin{itemize}
\item A full fiber restricts to the trivial bundle. The fiber in \ref{it:ueno-fibre} has degree $2-2=0$, and the printed one has degree $1-2=-1$.
\item By adjunction, $K_{\PP^2}\cong(K_Y\otimes\cO_Y(S_{b,j}))|_{S_{b,j}}$, so $K_Y$ has degree $-3+2=-1$. The formula in \ref{it:ueno-canonical} gives $1-2=-1$, and \eqref{eq:ueno-printed} gives $-2$.
\end{itemize}
In $\Pic(Y)\otimes\Q$, the correct coefficient of the surfaces $S_{b,j}$ with $j\ge1$ in \eqref{eq:ueno-printed} is $\frac12$ in place of $1$, since $2S_{b,0}+\sum_jS_{b,j}$ is a fiber.
The plurigenera for $d=d_0$ are printed as in Example~6.1, without the condition that $m$ is even.
For trivial $J$, this gives $P_1(Y)=1$, whereas $P_1(Y)=0$ by \cref{prop:ueno-fibre}.
The printed statement on the Kodaira dimension is not affected.
It is \eqref{eq:ueno-kappa}, except that Ueno's $n$ is misprinted as $m$ in the conditions on $k$.
For $d=d_0$ and $J$ torsion, $\kappa(Y)=0$, but $K_Y$ is not a torsion line bundle, because it has degree $-1$ on $S_{b,j}$.

\subsubsection*{Examples 6.4, 6.5 and 6.7}
In Example~6.4, $Y$ is a smooth torus bundle over an elliptic curve, given by an automorphism of a torus \cite[pp.~67--68]{Ue87}.
The automorphism multiplies holomorphic two-forms by $\lambda=\alpha\bar\beta$, where $\alpha,\beta$ are the roots of $x^2-(1+i)x+1$, and $\lambda$ is not a root of unity, since $\lambda+\lambda^{-1}=1-\sqrt5$ has the conjugate $1+\sqrt5>2$.
Since the automorphism preserves the integral of $\varphi\wedge\bar\varphi$ for a holomorphic two-form $\varphi$, we have $|\lambda|=1$.
Here $D=0$, and $M$ is a flat line bundle with unitary multipliers, so $\delta=0$.
A nonzero section of $M^{\otimes m}$ has constant norm by the maximum principle, so it would give $\lambda^m=1$.
Hence $\kappa(Y)=-\infty$.
On the pullback to a curve of genus $g>1$, we have $\delta=2g-2$ and $\kappa=1$.

In Example~6.5, the smooth fiber is a surface $F$ with an elliptic fibration $F\to R$ over a curve.
The base is a curve $C$ of genus $g\ge1$.
We assume that $K_F$ is trivial, as \cref{thm:formula} requires.
The threefold $Y$ arises from $F\times C$ by blowups of $R\times C$ over one point $b\in C$ and a logarithmic transformation along an exceptional curve \cite[p.~68]{Ue87}.
So $Y$ and $F\times C$ agree over $C\setminus\{b\}$, and \cref{lem:smooth-part} gives $M\cong K_C$.
They also agree near a general point of $F\times\{b\}$.
There, the corresponding component of $f^*(b)$ has multiplicity one, and a generator of $M$ has no zeros.
Hence $\nu_b=0$ and $\delta=2g-2$.
For $g=1$, \cref{thm:kodaira-dimension} gives $\kappa(Y)=0$ because $M$ is trivial, and for $g>1$ it gives $\kappa(Y)=1$.
Example~6.7 is the case in which $F$ is a product of two elliptic curves and $g=1$.

We omit \cite[Example~6.6]{Ue87}, where a nontrivial bundle of elliptic curves over $C$ replaces $R\times C$.
Ueno does not describe how the transition maps act on the two-forms of the fibers.
\section{Direct images and common factors of multiplicities}\label{sec:reducible}

We relate the invariant cohomology of a smooth torus to the degree $\ell$, and then bound common factors of multiplicities.
These results are used in \cref{sec:supports,sec:integers}.

\subsection{Invariant classes on the smooth fibers}\label{subsec:invariant-classes}

The classes on a smooth fiber that are invariant under monodromy restrict the degree $\ell$ of $f_*\omega_{Y/\PP^1}$.
Let $f\colon Y\to\PP^1$ be a fibration of a threefold $Y$ with $b_1(Y)=b_2(Y)=0$ whose smooth fibers are complex tori, and let $\Sigma$ be a finite set that contains the critical values.
We put
\begin{equation}\label{eq:invariant-classes}
W=H^0(\PP^1\setminus\Sigma,R^1f_*\Q).
\end{equation}
For a smooth fiber $F$, restriction identifies $W$ with the space of monodromy invariants in $H^1(F,\Q)$.
\begin{proposition}\label{prop:further-conditions}
Let $f\colon Y\to\PP^1$ be a fibration of a threefold with $b_1(Y)=b_2(Y)=0$ whose smooth fibers are complex tori.
The cup product
\[
 \bigwedge^2 R^1f_*\cO_Y\longrightarrow R^2f_*\cO_Y
\]
is an isomorphism of line bundles of degree $-\ell$.
For every $b\in\PP^1$, the full fiber $f^*(b)$ satisfies $h^0(\omega_{f^*(b)})=1$.
\end{proposition}

\begin{proof}
We compare the degrees in the cup product by Riemann--Roch, compute the degree by Serre duality, and then use base change and duality on the full fiber.

\emph{The direct images.}
Write $\mathcal E=R^1f_*\cO_Y$, locally free of rank two by \cite[Lemma~3.4]{B1} and base change over the smooth locus.
The map $f$ is flat, because it is a surjective map from a connected manifold to a smooth curve.
Its fibers have dimension two.
By \cite[Section~2.3]{B1}, $R^jf_*\cO_Y=0$ for $j>2$, and for every $b\in\PP^1$ the quotient of the stalk of $R^2f_*\cO_Y$ at $b$ by the maximal ideal of $b$ is $H^2(f^*(b),\cO_{f^*(b)})$.
Over the regular values, the fibers are tori, so the coherent sheaf $R^2f_*\cO_Y$ has rank one.
Let $r$ be the length of its torsion subsheaf, and let $\mathcal G$ be the quotient by this subsheaf, which is a line bundle.

\emph{The cup product.}
Since $H^2(Y,\Q)=0$, the first Chern class of $Y$ is zero in rational cohomology.
Riemann--Roch \cite[Theorem~1.1]{BSW21} gives $\chi(\cO_Y)=\int_Y c_1(Y)c_2(Y)/24=0$.
The Leray spectral sequence of $f$ and $f_*\cO_Y=\cO_{\PP^1}$ give
\[
\chi(\cO_Y)=\chi(\cO_{\PP^1})-\chi(\mathcal E)+\chi(R^2f_*\cO_Y).
\]
By Riemann--Roch on $\PP^1$, the three terms are $1$, $2+\deg\mathcal E$ and $1+\deg\mathcal G+r$.
Hence
\[
 0=1-(2+\deg\mathcal E)+(1+\deg\mathcal G+r),
 \qquad \deg\mathcal E=\deg\mathcal G+r .
\]
The cup product followed by the quotient map is a homomorphism $c\colon\bigwedge^2\mathcal E\to\mathcal G$ of line bundles.
Over a regular value $b$ with fiber $F$, base change identifies the fibers of $\mathcal E$ and $\mathcal G$ at $b$ with $H^1(F,\cO_F)$ and $H^2(F,\cO_F)$.
There $c$ is the cup product $\bigwedge^2H^1(F,\cO_F)\to H^2(F,\cO_F)$, which is an isomorphism for a complex torus.
So $c$ is injective, and its cokernel has finite length $\deg\mathcal G-\deg\bigwedge^2\mathcal E=\deg\mathcal G-\deg\mathcal E=-r$.
Thus $r=0$, the sheaf $R^2f_*\cO_Y=\mathcal G$ is a line bundle, and $c$ is an isomorphism on $\PP^1$.

\emph{The degree.}
Let $j$ be an integer with $j\ge\deg\mathcal G+2$ and $j\ge-\deg M$.
By the projection formula, $R^qf_*f^*\cO(-j)=R^qf_*\cO_Y\otimes\cO(-j)$ for every $q$.
These sheaves vanish for $q>2$, and the cohomology of a coherent sheaf on $\PP^1$ vanishes in degrees above one.
So the Leray spectral sequence gives $H^3(Y,f^*\cO(-j))\cong H^1(\PP^1,\mathcal G(-j))$.
Serre duality on $Y$ and the definition of $M$ give
\[
h^3(Y,f^*\cO(-j))=h^0(Y,\omega_Y\otimes f^*\cO(j))=h^0(\PP^1,M(j)).
\]
The line bundle $\mathcal G(-j)$ has degree at most $-2$, and $M(j)$ has degree at least zero.
With $\deg M=\ell-2$ from \eqref{eq:ell}, we obtain
\[
 j-1-\deg\mathcal G
 = h^1(\PP^1,\mathcal G(-j))
 = h^0(\PP^1,M(j))=j-1+\ell .
\]
Hence $\deg\mathcal G=-\ell$.

\emph{The full fiber.}
Let $b\in\PP^1$.
Since $R^2f_*\cO_Y$ is a line bundle, the base change statement above gives $h^2(\cO_{f^*(b)})=1$.
The divisor $f^*(b)$ is defined by a coordinate $t$ at $b$, so $\cO_Y(f^*(b))$ is trivial near it.
By adjunction \cite[Section~2.3]{B1}, the dualizing sheaf of $f^*(b)$ is $\omega_Y(f^*(b))|_{f^*(b)}\cong\omega_Y|_{f^*(b)}$.
Serre duality \cite[Theorem~2 and p.~91]{RR70} gives $h^0(\omega_{f^*(b)})=h^2(\cO_{f^*(b)})=1$.
\end{proof}

\begin{proposition}\label{prop:wedge}
Let $f\colon Y\to\PP^1$ be a fibration of a threefold $Y$ with $b_1(Y)=b_2(Y)=0$ whose smooth fibers are complex tori, and let $W$ be as in \eqref{eq:invariant-classes}.
Then the following hold.
\begin{enumerate}
\item\label{it:wedge-sections} For every $\gamma\in W$, there is exactly one section $\beta_\gamma\in H^0(\PP^1,R^1f_*\cO_Y)$ whose value in $H^1(F,\cO_F)$ is $\iota(\gamma|_F)$ for every fiber $F$ over $\PP^1\setminus\Sigma$.
\item\label{it:wedge-degree} If $\beta_{\gamma_1}\wedge\beta_{\gamma_2}$ is not identically zero for some $\gamma_1,\gamma_2\in W$, then $\ell\le0$.
\end{enumerate}
\end{proposition}

\begin{proof}
We construct sections from the periods around the deleted components.
Put $\mathcal E=R^1 f_*\cO_Y$, locally free of rank two by \cite[Lemma~3.4]{B1} and base change over the smooth locus.

\ref{it:wedge-sections} \emph{Uniqueness.}
By base change over the regular values, the value of a section of $\mathcal E$ at a regular value $b$ is an element of $H^1(F,\cO_F)$ for the fiber $F$ over $b$.
Two sections of the locally free sheaf $\mathcal E$ with the same values at all regular values agree, because the regular values are dense.

\emph{Classes on the complement of the critical fibers.}
Let $\Sigma'\subset\PP^1$ be a finite nonempty set that contains $\Sigma$.
Put $B'=\PP^1\setminus\Sigma'$ and $Y'=f^{-1}(B')$, and let $S_1,\dots,S_N$ be the irreducible components of $f^{-1}(\Sigma')$.
A \emph{meridian} $\mu_k$ of $S_k$ is the boundary of a small disk in $Y$ that meets $f^{-1}(\Sigma')$ only in its center, a smooth point of $S_k$, and transversally.
By the proof of \cite[Lemma~3.5]{B1}, which uses $b_1(Y)=b_2(Y)=0$, the classes of $\mu_1,\dots,\mu_N$ form a basis of $H_1(Y',\Q)$.
The base $B'$ has the homotopy type of a graph, so $H^2(B',\Q)=0$.
The Leray spectral sequence of $Y'\to B'$ therefore shows that the restriction $H^1(Y',\Q)\to H^0(B',R^1f_*\Q)$ is surjective.
The sheaf $R^1f_*\Q$ is a local system on $\PP^1\setminus\Sigma$, so each of its sections over $B'$ extends uniquely over the finite set $\Sigma'\setminus\Sigma$, and $H^0(B',R^1f_*\Q)=W$.
Hence every $\gamma\in W$ is the image of a class $\tilde\gamma\in H^1(Y',\Q)$, and $\tilde\gamma|_F=\gamma|_F$ for every fiber $F\subset Y'$.

\emph{Classes from the components.}
Fix $k$.
Since $b_2(Y)=0$, the group $H^2(Y,\Z)$ is finite, so there is an integer $n>0$ with $c_1(\cO_Y(nS_k))=0$.
By the exponential sequence, there are an open cover $(Y_i)$ of $Y$, frames $e_i$ of $\cO_Y(nS_k)$ on $Y_i$ and holomorphic functions $u_{ij}$ on $Y_i\cap Y_j$ with $e_j=e^{2\pi\sqrt{-1}u_{ij}}e_i$.
The functions $u_{ij}$ form a cocycle, and we write $u_k\in H^1(Y,\cO_Y)$ for its class.
Let $s_k$ be the canonical section of $\cO_Y(nS_k)$, which has no zeros on $Y'$.
Choose an open cover $(Y'_a)$ of $Y'$ by simply connected sets, each contained in some $Y_{i(a)}$.
On $Y'_a$, write $s_k=e^{2\pi\sqrt{-1}h_a}e_{i(a)}$ with a holomorphic function $h_a$.
On $Y'_a\cap Y'_{a'}$, comparing the two expressions for $s_k$ shows that $n_{aa'}=u_{i(a)i(a')}-h_a+h_{a'}$ is an integer.
The integers $n_{aa'}$ form a cocycle with class $c_k\in H^1(Y',\Z)$, and $\iota(c_k)=u_k|_{Y'}$ in $H^1(Y',\cO_{Y'})$, because the functions $h_a$ are holomorphic.
We evaluate $c_k$ on a meridian $\mu_l$ whose disk lies in one set $Y_i$.
After refining the cover $(Y'_a)$, which does not change $c_k$, the circle $\mu_l$ is covered by consecutive arcs in sets $Y'_a$ with $i(a)=i$.
Then the terms $u_{ii}=0$ do not contribute, and the functions $h_a$ are branches of $(2\pi\sqrt{-1})^{-1}\log(s_k/e_i)$ along $\mu_l$.
The function $s_k/e_i$ vanishes to order $n$ along $S_k$ and has no zeros on the other components.
Hence $c_k(\mu_l)=\epsilon n$ for $l=k$ and $c_k(\mu_l)=0$ for $l\ne k$, with a sign $\epsilon=\pm1$ that depends only on the conventions.
Thus the classes $\epsilon c_k/n$, formed with the integer $n$ chosen for each $k$, are the basis of $H^1(Y',\Q)$ dual to the meridians.

\emph{The section.}
Let $\gamma\in W$, and write $\tilde\gamma=\sum_kq_kc_k$ with $q_k\in\Q$.
Put $\beta_\gamma=\sum_kq_ku_k\in H^1(Y,\cO_Y)$.
Then $\beta_\gamma|_{Y'}=\iota(\tilde\gamma)$, and hence $\beta_\gamma|_F=\iota(\gamma|_F)$ for every fiber $F\subset Y'$.
Since $f_*\cO_Y=\cO_{\PP^1}$ and $H^1(\PP^1,\cO)=H^2(\PP^1,\cO)=0$, the Leray spectral sequence gives $H^1(Y,\cO_Y)=H^0(\PP^1,\mathcal E)$.
Under this identification, the value of a section at a regular value is the restriction of the class to the fiber.
So $\beta_\gamma$ has the stated values over $B'$.
Over $\PP^1\setminus\Sigma$, the classes $\iota(\gamma|_F)$ are the values of the image of $\gamma$ under the sheaf homomorphism $R^1f_*\Q\to\mathcal E$, which is a holomorphic section of $\mathcal E$.
It agrees with $\beta_\gamma$ on the dense set $B'$, hence on $\PP^1\setminus\Sigma$.

\ref{it:wedge-degree} By \cref{prop:further-conditions}, $\bigwedge^2\mathcal E$ has degree $-\ell$.
If it has a nonzero section, then $-\ell\ge0$.
\end{proof}

\subsection{Common factors of multiplicities}\label{subsec:necessary}

Vanishing integral first homology forces the factors of $\mathfrak m$ in \cref{thm:product} to be pairwise coprime.

\begin{lemma}\label{lem:gcd}
Let $f\colon Y\to\PP^1$ be a fibration of a threefold $Y$ with $H_1(Y,\Z)=0$.
For $b\in\PP^1$, let $\mu_b$ be the greatest common divisor of the multiplicities $m_{b,i}$ of the components of $f^*(b)$.
Then the numbers $\mu_b$ are pairwise coprime.
\end{lemma}

\begin{proof}
Suppose that an integer $c>1$ divides all multiplicities of $f^*(p)$ and of $f^*(q)$ for distinct points $p,q$.
Then $E=(f^*(p)-f^*(q))/c$ is a divisor with integral coefficients.
Let $\varphi$ be a meromorphic function on $\PP^1$ with divisor $p-q$.
The divisor of $f^*\varphi$ is $cE$, so the $c$-th power of $\cO_Y(E)$ is trivial.
By \cref{thm:no-torsion}~\ref{it:no-torsion-bundles}, $\cO_Y(E)$ is trivial, so there is a meromorphic function $g$ on $Y$ with divisor $E$.
The function $g^c/f^*\varphi$ is holomorphic without zeros on the compact manifold $Y$, hence constant, and after rescaling $g$ we have $g^c=f^*\varphi$.
Let $\Delta$ be a disk around $p$ that does not contain $q$.
On $f^{-1}(\Delta)$, the divisor of $g$ is $f^*(p)/c\ge0$, so $g$ is holomorphic there.
Since $f_*\cO_Y=\cO_{\PP^1}$, we have $g=f^*g_0$ with a holomorphic function $g_0$ on $\Delta$, and $g_0^c=\varphi$.
This is impossible, because $\varphi$ has a simple zero at $p$ and the order of $g_0^c$ at $p$ is divisible by $c$.
\end{proof}
\section{Complex structures on \texorpdfstring{$S^3\times S^3$}{S3 x S3}}\label{sec:examples}

Our simply connected examples include complex structures on $S^3\times S^3$ of Kodaira dimensions $-\infty$, $0$ and $1$.
Even when $b_2=0$, canonical orders need not be proportional to multiplicities.
Ueno \cite[Examples~6.5--6.7]{Ue87} gives related fibers over bases of positive genus.

\subsection{Construction}\label{subsec:construction}

The threefolds arise from the product of a complex two-torus and $\PP^1$ when three fibers are replaced by fibers with two components.
We call the neighborhood $U(N)$ of a new fiber the \emph{filling}.

\emph{The torus and the gluing maps.}
Let $\mathbb{E}=\C/(\Z+i\Z)$ and $A=\mathbb{E}\times\mathbb{E}$, and let $\Lambda=H_1(A,\Z)=\Z[i]^2$ with the basis
\[
\lambda_1=(1,0),\qquad\lambda_2=(i,0),\qquad\lambda_3=(0,1),\qquad\lambda_4=(0,i).
\]
We use the three automorphisms of $A$ in \cite[(6.27), p.~60]{Hex159},
\[
\Psi_1(u,z)=(z,u),\qquad\Psi_2(u,z)=(iu,iu+z),\qquad\Psi_3(u,z)=(u,iu+z).
\]
Their determinants $-1$, $i$ and $1$ are units of $\Z[i]$.
Let $\alpha_j,\alpha_j',\beta_j,\beta_j'\in\Lambda$ be the images of $\lambda_1,\lambda_2,\lambda_3,\lambda_4$ under $\Psi_j$.
For each $j$, these vectors form a basis of $\Lambda$.
\begin{center}
\begin{tabular}{ccccc}
\toprule
$j$ & $\alpha_j$ & $\alpha_j'$ & $\beta_j$ & $\beta_j'$\\
\midrule
$1$ & $\lambda_3$ & $\lambda_4$ & $\lambda_1$ & $\lambda_2$\\
$2$ & $\lambda_2+\lambda_4$ & $-\lambda_1-\lambda_3$ & $\lambda_3$ & $\lambda_4$\\
$3$ & $\lambda_1+\lambda_4$ & $\lambda_2-\lambda_3$ & $\lambda_3$ & $\lambda_4$\\
\bottomrule
\end{tabular}
\end{center}
Let $n=(n_1,n_2,n_3)$ be a triple of positive integers, and let $v=v_1\lambda_1+v_2\lambda_2+v_3\lambda_3+v_4\lambda_4\in\Lambda$ be a vector with
\begin{equation}\label{eq:clutching}
v_1+v_2-v_4=\pm1.
\end{equation}
We call $v$ the \emph{clutching vector}.
Modulo $\alpha_1$, $\alpha_2$ and $\alpha_3$, we have $\lambda_1\equiv\lambda_2\equiv-\lambda_4$ and $\lambda_3\equiv0$.
Hence \eqref{eq:clutching} holds if and only if $\alpha_1,\alpha_2,\alpha_3,v$ is a basis of $\Lambda$.

\emph{The filling $U(N)$.}
Let $N$ be a positive integer.
Let $\Delta$ be a disk with coordinate $t$, let $z$ be the coordinate on $\mathbb{E}$, and let $V\to\mathbb{E}\times\Delta$ be the blowup of the point $(z,t)=(0,0)$.
Let $R\subset V$ be the exceptional curve, and let $T$ be the strict transform of $\mathbb{E}\times\{0\}$.
\Cref{fig:filling} shows these curves and the filling.
Let $x$ be an equation of $T$ on an open set $V'\subset V$, and let $\widetilde V'\to V'$ be the cyclic cover given by $x=\xi^N$.
Let $w$ be the coordinate on the first factor of $\mathbb{E}\times\widetilde V'$.
The group of $N$-th roots of unity acts on this product by the generator
\begin{equation}\label{eq:cyclic-action}
(w,\xi)\longmapsto\Bigl(w-\frac1N,\ \exp\Bigl(\frac{2\pi i}N\Bigr)\xi\Bigr).
\end{equation}
The action is free, because $\frac1N$ has order $N$ in $\mathbb{E}$.
Hence the quotient is smooth, and it is proper over $V'$.
Over $V'\setminus T$, the function
\begin{equation}\label{eq:invariant-coordinate}
u=w+\frac1{2\pi i}\log\xi\in\mathbb{E}
\end{equation}
is well defined and invariant, and it identifies the quotient with $\mathbb{E}\times(V'\setminus T)$.

We glue these quotients for varying $V'$.
Replacing $x$ by $x\varepsilon$ for a unit $\varepsilon$ multiplies $\xi$ by $\exp((\log\varepsilon)/N)$ and subtracts $(\log\varepsilon)/(2\pi iN)$ from $w$.
These maps preserve $u$ and are independent of the logarithm modulo \eqref{eq:cyclic-action}.
They satisfy the cocycle condition by agreement off $T$.
The quotients thus glue with $\mathbb{E}\times(V\setminus T)$ to give $h\colon U(N)\to V$.
Each quotient is a full inverse image, so $U(N)$ is Hausdorff and $h$ is proper.
Hence $U(N)$ is proper over $\Delta$, with product coordinates $(u,z,t)$ over $\Delta^*=\Delta\setminus\{0\}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round]
  \draw[line width=1.8pt] (0,0) -- (3,0);
  \node[below] at (0.6,-0.05) {$S_1$};
  \node[above] at (0.6,0.05) {$N$};
  \draw (2.2,-0.8) -- (2.2,1.2) node[above] {$S_0$};
  \node[right] at (2.2,0.8) {$1$};
  \node at (1.5,-1.4) {$U(N)$};
  \draw[->] (3.3,0) -- node[above] {$h$} (4.1,0);
  \draw[thick] (4.4,0) -- (7.4,0);
  \node[below] at (5,-0.05) {$T$};
  \node[above] at (5,0.05) {$1$};
  \draw[very thick,dashed] (6.6,-0.8) -- (6.6,1.2) node[above] {$R$};
  \node[right] at (6.6,0.8) {$1$};
  \node at (5.9,-1.4) {$V$};
  \draw[->] (7.7,0) -- (8.5,0);
  \draw[thick] (8.8,0) -- (11.8,0);
  \node[below] at (9.8,-0.05) {$\mathbb{E}\times\{0\}$};
  \node[above] at (9.4,0.05) {$1$};
  \fill (11,0) circle (2pt) node[above] {$(0,0)$};
  \node at (10.3,-1.4) {$\mathbb{E}\times\Delta$};
\end{tikzpicture}
\caption{The filling $U(N)$ (schematic), with $S_0=h^{-1}(R)$ and $S_1=h^{-1}(T)_{\mathrm{red}}$.
The map $V\to\mathbb{E}\times\Delta$ is the blowup of the point $(0,0)$.
The numbers are the multiplicities in the divisor of $t$.}\label{fig:filling}
\end{figure}

\emph{The threefold.}
Let $\Sigma=\{p_1,p_2,p_3\}\subset\PP^1$ be a set of three points, and let $t_j$ be a coordinate on a small disk around $p_j$ with $t_j(p_j)=0$.
We glue $U(n_1)$, $U(n_2)$ and $U(n_3)$ to $A\times(\PP^1\setminus\Sigma)$ over the punctured disks by the maps
\begin{equation}\label{eq:gluing}
(u,z,t_1)\longmapsto\Psi_1(u,z)+\frac{\log t_1}{2\pi i}\,v,
\qquad
(u,z,t_j)\longmapsto\Psi_j(u,z)\quad(j=2,3).
\end{equation}
The gluing map at $p_1$ in \eqref{eq:gluing} is single-valued because $v\in\Lambda$.
We write $Y(n;v)$ for the result and $f\colon Y(n;v)\to\PP^1$ for the projection.
Points over different points of $\PP^1$ are separated by $f$, and points over the same point lie in one Hausdorff chart.
Since $f$ is proper, $Y(n;v)$ is a compact complex manifold.
All fibers of $f$ are connected, and every smooth fiber is isomorphic to $A$.
Thus $Y(n;v)$ is a threefold and $f$ is a fibration.

\emph{The choices.}
The threefold $Y(n;v)$ depends a priori on the points $p_j$, on the coordinates $t_j$ and on the disks.
Another coordinate $t_1$ changes the gluing by a translation of $A$ that depends holomorphically on $t_1$, also at $t_1=0$.
More generally, one can compose the gluing at any $p_j$ with a translation of this kind.
This changes only the point blown up on $\mathbb{E}\times\{0\}$.
All statements below hold for every choice, because their proofs use only the local form of $U(n_j)$ and the action of the gluing maps on homology.

For $n=(1,1,1)$ the construction in \cite[Proposition~6.15]{Hex159} gives the total clutching vector
$\lambda_1-\sum_j\alpha_j=(0,-1,-1,-2)$ in our coordinates.
Indeed, for $N=1$, the local equation $x$ of $T$ gives $x/t$ as a frame of $\cO_V(R)$.
In the trivialization by its canonical section \cite[(6.23)]{Hex159}, the first elliptic coordinate is therefore
$w+\log(x/t)/(2\pi i)=u-\log t/(2\pi i)$.
Thus each gluing contributes $-\alpha_j$ in addition to the translation with winding $\lambda_1$ in \cite[(6.26)]{Hex159}.

\subsection{The family}\label{subsec:family}

The multiplicities $n_j$ determine the plurigenera of $Y(n;v)$.
For $j=1,2,3$, let $S_0^{(j)}$ and $S_1^{(j)}$ be the inverse images of $R$ and $T$ in $U(n_j)\subset Y(n;v)$, with their reduced structure.
\Cref{fig:family} shows the fibers.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round]
\draw (-0.6,0) -- (11.4,0) node[right] {$\PP^1$};
\foreach \c/\j in {1.2/1,4.6/2,8/3}{
  \fill (\c,0) circle (1.6pt) node[below=2pt] {$p_\j$};
  \draw[line width=1.8pt] (\c,0.7) .. controls (\c-0.25,1.6) and (\c+0.25,2.4) .. (\c,3.3);
  \node[above] at (\c,3.3) {$S_1^{(\j)}$};
  \node[left] at (\c-0.05,1.1) {$n_\j$};
  \draw (\c-0.75,2.5) .. controls (\c-0.2,1.9) and (\c+0.6,1.8) .. (\c+1.15,2.35);
  \node[right] at (\c+1.1,2.5) {$S_0^{(\j)}$};
  \node[below] at (\c+0.85,1.95) {$1$};
}
\fill (10.6,0) circle (1.6pt);
\draw[dashed] (10.6,0.7) .. controls (10.35,1.6) and (10.85,2.4) .. (10.6,3.3);
\node[above] at (10.6,3.3) {$A$};
\end{tikzpicture}
\caption{The fibration $f\colon Y(n;v)\to\PP^1$ (schematic).
Each curve stands for a divisor, and the crossing over $p_j$ stands for the elliptic curve $S_0^{(j)}\cap S_1^{(j)}$.
The numbers next to the curves are the multiplicities, and the dashed curve is a smooth fiber.}\label{fig:family}
\end{figure}

\begin{proposition}\label{prop:family}
Let $n=(n_1,n_2,n_3)$ be a triple of positive integers, let $v\in\Lambda$ satisfy \eqref{eq:clutching}, and let $f\colon Y\to\PP^1$ be the fibration of $Y=Y(n;v)$ constructed in \cref{subsec:construction}.
Then the following hold.
\begin{enumerate}
\item\label{it:family-fibres} The critical fibers are $f^*(p_j)=S_0^{(j)}+n_jS_1^{(j)}$ for $j=1,2,3$, and the canonical orders of $S_0^{(j)}$ and $S_1^{(j)}$ are $1$ and $n_j-1$.
They are not proportional to the multiplicities, and $\nu_{p_j}=1-\frac1{n_j}$.
\item\label{it:family-topology} The threefold $Y$ is simply connected, and $e(Y)=0$.
\item\label{it:family-canonical} We have $\ell=0$, $\delta=1-\sum_j\frac1{n_j}$, and
\begin{gather*}
K_Y\cong f^*\cO_{\PP^1}(-2)\otimes\cO_Y\Bigl(\sum_j\bigl(S_0^{(j)}+(n_j-1)S_1^{(j)}\bigr)\Bigr),\\
P_m(Y)=\max\Bigl(0,\ 1-2m+\sum_j\Bigl\lfloor m-\frac m{n_j}\Bigr\rfloor\Bigr)\qquad(m\ge1).
\end{gather*}
Hence $\kappa(Y)$ is $-\infty$, $0$ or $1$ if $\sum_j\frac1{n_j}$ is greater than, equal to or less than $1$, respectively.
The canonical bundle $K_Y$ is never torsion.
\item\label{it:family-homology} If $n=(1,1,1)$ and $v=(0,-1,-1,-2)$, or if $n=(2,3,k)$ with $k\ge1$ and $v=(2,-1,0,2)$, then $H_2(Y,\Z)=0$ and $b_3(Y)=2$.
\item\label{it:family-reduction} If $b_2(Y)=0$, then $a(Y)=1$, the fibration $f$ is the algebraic reduction of $Y$, and every irreducible divisor in $Y$ is a component of a fiber.
\end{enumerate}
If $n=(2,3,6)$, then $\kappa(Y)=0$ and
$P_m(Y)$ is one for $6\mid m$ and zero otherwise.
In this case,
\begin{equation}\label{eq:sixth-power}
K_Y^{\otimes6}\cong\cO_Y\bigl(3S_0^{(1)}+2S_0^{(2)}+S_0^{(3)}\bigr).
\end{equation}
\end{proposition}

\subsection{Fibers and canonical bundle}\label{subsec:family-proof}

The canonical bundle is computed with an explicit three-form near each critical fiber, and the fundamental group with small loops around the components of the critical fibers.

\begin{proof}[Proof of \cref{prop:family}, except part \ref{it:family-homology}]
\ref{it:family-fibres} We work on $U=U(N)$ for a positive integer $N$, with $S_0=h^{-1}(R)$ and $S_1=h^{-1}(T)_{\mathrm{red}}$.
Both are irreducible, and $h^*R=S_0$ and $h^*T=NS_1$.
On $V$, the divisor of $t$ is $R+T$, so its pullback to $U$ is $S_0+NS_1$.

On $U\setminus(S_0\cup S_1)$ take $\eta=dt\wedge dz\wedge du$.
On the blowup $V$, $dt\wedge dz$ has divisor $R$.
Off $S_1$, $u$ is a fiber coordinate.
Near $S_1$, the factor $dx=N\xi^{N-1}d\xi$ in the pullback adds order $N-1$ and kills the logarithmic term in $du=dw+d\xi/(2\pi i\xi)$.
At the crossing, $R$ and $T$ are coordinate axes, so the factor defining $R$ still has order one along $S_0$.
Thus $\eta$ extends with divisor $S_0+(N-1)S_1$.
This contains no full fiber, so \cref{lem:local-generator} gives the orders $1$ and $N-1$, with $\nu_{p_j}=\min(1,1-1/N)=1-1/N$ for $N=n_j$.

\ref{it:family-topology} \emph{Euler number.}
The sets $S_0\setminus S_1$, $S_1\setminus S_0$ and $S_0\cap S_1$ in $U(n_j)$ are locally trivial bundles with elliptic curves as fibers over $R\setminus T$, $T\setminus R$ and a point.
Triangulating the bases as in the proof of \eqref{eq:euler-sum} gives compactly supported Euler number zero on each stratum.
Thus every critical support has Euler number zero, and \eqref{eq:euler-sum} gives $e(Y)=0$.

\emph{Fundamental group.}
Put $Z=f^{-1}(\PP^1\setminus\Sigma)=A\times(\PP^1\setminus\Sigma)$.
Then $\pi_1(Z)=\Lambda\times\pi_1(\PP^1\setminus\Sigma)$, and the second factor is generated by loops $c_1,c_2,c_3$ around $p_1,p_2,p_3$ with $c_1c_2c_3=1$.
We write products of commuting elements additively.
Let $\sigma_j$ be the class of the loop on which $t_j$ turns once around $p_j$ while $u$ and $z\ne0$ are constant.
By \eqref{eq:gluing},
\begin{equation}\label{eq:sigma}
\sigma_1=c_1+v,\qquad\sigma_2=c_2,\qquad\sigma_3=c_3.
\end{equation}

A meridian of $S_0^{(j)}$ is $\sigma_j$.
Indeed, near a general point of $R$, the quotient $z/t_j$ is a coordinate on $R$.
On a small loop around $S_0^{(j)}$ along which $z/t_j$ and $u$ are constant, $t_j$ turns once and $z$ stays near $0$.

A meridian of $S_1^{(j)}$ is $n_j\sigma_j+\alpha_j$.
Indeed, fix $w$ and $z\ne0$, and let $\xi$ turn once around $0$.
Then $t_j$ turns $n_j$ times, and by \eqref{eq:invariant-coordinate} $u$ increases by $1$, which gives the class $\Psi_j(1,0)=\alpha_j$.

The curves $S_0^{(j)}\cap S_1^{(j)}$ have real codimension four.
Loops and homotopies can be made transverse to the curves and hence disjoint from them.
Removing the curves therefore preserves $\pi_1(Y)$.
By van Kampen's theorem \cite[Theorem~1.20, p.~43]{Ha02}, applied to tubular neighborhoods of the surfaces that remain, $\pi_1(Y)$ is the quotient of $\pi_1(Z)$ by the normal subgroup generated by the meridians.
The relations are $\sigma_j=1$ and $\alpha_j=0$ for $j=1,2,3$.
Hence $c_2=c_3=1$, so $c_1=1$ and $v=0$.
The group that remains is $\Lambda/\langle\alpha_1,\alpha_2,\alpha_3,v\rangle$, which is zero by \eqref{eq:clutching}.

\ref{it:family-canonical} Let $\Phi$ be a nonzero translation-invariant holomorphic two-form on $A$.
The automorphisms $\Psi_j$ multiply it by constants, and the terms that $\log t_1$ contributes vanish after the product with $dt_1$.
Hence $\Phi$ defines a section of $f_*\omega_{Y/\PP^1}$ over $\PP^1\setminus\Sigma$ without zeros.
Near $p_j$, its product with $dt_j$ is a constant multiple of the generator $\eta$ found in the proof of \ref{it:family-fibres}.
So $f_*\omega_{Y/\PP^1}\cong\cO_{\PP^1}$ and $\ell=0$.
Therefore $\deg f_*\omega_Y=-2$.
The formula for $K_Y$ is \cref{thm:formula}.
The formulas for $P_m(Y)$ and $\kappa(Y)$ follow from \cref{thm:kodaira-dimension} with
\[
\delta=-2+\sum_j\Bigl(1-\frac1{n_j}\Bigr)=1-\sum_j\frac1{n_j}.
\]
If $\delta\ne0$, then $\kappa(Y)\ne0$.
Hence $K_Y$ is not torsion.
If $\delta=0$, then $K_Y$ is not torsion by \cref{thm:kodaira-dimension}, because the canonical orders are not proportional to the multiplicities.

If $n=(2,3,6)$, then $\delta=0$, and the least common denominator of the numbers $\nu_{p_j}$ is $6$.
The coefficients of the divisor $E$ of \cref{thm:kodaira-dimension} are $6(1-\nu_{p_j})=\frac6{n_j}$ at $S_0^{(j)}$ and $0$ at $S_1^{(j)}$.
This gives \eqref{eq:sixth-power} and the values of $P_m(Y)$.

\ref{it:family-reduction} Suppose that $b_2(Y)=0$, and let $H\subset Y$ be an irreducible divisor that is not a component of a fiber.
Then $f(H)$ is an irreducible analytic subset of $\PP^1$ and not a point, so $f(H)=\PP^1$.
Let $F\cong A$ be a smooth fiber.
It is not contained in $H$, so $H$ restricts to a nonzero effective divisor $H|_F$ on $F$.
The class of $H|_F$ in $H^2(F,\Q)$ is the restriction of the class of $H$ in $H^2(Y,\Q)=0$.
For a K\"ahler form $\omega_A$ on $A$, the integral of $\omega_A$ over $H|_F$ is positive, and it equals the pairing of the class of $H|_F$ with the class of $\omega_A$.
This is a contradiction.
Thus every irreducible divisor in $Y$ is a component of a fiber.

Let $g$ be a nonconstant meromorphic function on $Y$, and let $D'$ be its polar divisor.
By the first part, $D'$ is an effective vertical divisor, and $g$ is a global section of $\cO_Y(D')$.
By the proof of \cref{lem:floor} with $m=1$, every local section of $f_*\cO_Y(D')$ is the pullback of a meromorphic function on the base.
Hence $g=f^*g_0$ for a meromorphic function $g_0$ on $\PP^1$.
So $f^*$ identifies the meromorphic function field of $\PP^1$ with that of $Y$.
Since $f$ has connected fibers, $f$ is the algebraic reduction, and $a(Y)=1$.
\end{proof}

\subsection{Second homology}\label{subsec:homology}

We present $H_2(Y(n;v),\Z)$ by generators and relations and solve the relations for the members in \cref{prop:family}\ref{it:family-homology}.
The relations come from tori in the boundaries of tubes around the components of the critical fibers.
For an abelian group $J$ and elements $r_1,s_1,r_2,s_2,r_3,s_3\in J$, let $\psi_1,\psi_2,\psi_3\colon\Lambda\to J$ be the homomorphisms with the following values.
\begin{center}
\begin{tabular}{ccccc}
\toprule
 & $\lambda_1$ & $\lambda_2$ & $\lambda_3$ & $\lambda_4$\\
\midrule
$\psi_1$ & $r_1$ & $s_1$ & $0$ & $0$\\
$\psi_2$ & $-r_2$ & $-s_2$ & $r_2$ & $s_2$\\
$\psi_3$ & $-s_3$ & $r_3$ & $r_3$ & $s_3$\\
\bottomrule
\end{tabular}
\end{center}
Thus $\psi_j$ is the homomorphism with $\psi_j(\alpha_j)=\psi_j(\alpha_j')=0$, $\psi_j(\beta_j)=r_j$ and $\psi_j(\beta_j')=s_j$.

\begin{lemma}\label{lem:second-homology}
Let $n$ be a triple of positive integers, let $v\in\Lambda$ satisfy \eqref{eq:clutching}, and let $J$ be an abelian group.
With the notation of \cref{subsec:homology}, the group $\operatorname{Hom}(H_2(Y(n;v),\Z),J)$ is isomorphic to the group of all $(r_1,s_1,r_2,s_2,r_3,s_3)\in J^6$ with
\begin{subequations}\label{eq:system}
\begin{align}
n_2r_2+n_1s_1&=0,\label{eq:system-a1-a2}\\
n_3r_3+n_1r_1&=0,\label{eq:system-a1-a3}\\
n_3(r_3+s_3)+n_2(s_2-r_2)&=0,\label{eq:system-a2-a3}\\
n_1\psi_1(v)&=r_2+r_3,\label{eq:system-v-a1}\\
n_2\psi_2(v)&=s_1+r_3+s_3,\label{eq:system-v-a2}\\
n_3\psi_3(v)&=r_1-r_2+s_2,\label{eq:system-v-a3}\\
\psi_1(v)+\psi_2(v)+\psi_3(v)&=0.\label{eq:system-v-v}
\end{align}
\end{subequations}
\end{lemma}

\begin{proof}
We first find the relations between classes of tori in $Z=A\times(\PP^1\setminus\Sigma)$ that generate $H_2(Y,\Z)$ for $Y=Y(n;v)$, and then describe the homomorphisms to $J$ that respect them.

\emph{Reduction to $Z$.}
The union of the critical fibers is locally contractible by the normal crossing coordinates.
By duality \cite[Theorem~3.44]{Ha02}, $H_2(Y,Z;\Z)\cong H^4(f^{-1}(\Sigma),\Z)\cong\Z^6$, with one generator for each component of a critical fiber.
The boundary map to $H_1(Z,\Z)\cong\Z^6$ sends the generators to the meridians.
The boundary map is surjective because $H_1(Y,\Z)=0$.
It is therefore an isomorphism.
Hence $H_2(Z,\Z)\to H_2(Y,\Z)$ is surjective, and its kernel is the image of $H_3(Y,Z;\Z)$.

For the union $C$ of the three crossing curves, duality gives $H_3(Y,Y\setminus C;\Z)\cong H^3(C,\Z)=0$.
Thus $H_3(Y\setminus C,Z;\Z)$ surjects onto $H_3(Y,Z;\Z)$.
Let $S$ range over the six components with their crossings removed.
By excision the source is the direct sum of $H_3(E,E';\Z)$ for their normal disk bundles $E$ with boundary $E'$.

The complex orientations give integral Thom classes \cite[Theorem~4D.10]{Ha02}.
Capping with a representing cocycle gives $H_3(E,E';\Z)\cong H_1(S,\Z)$.
Indeed, the dual chain map induces the cohomological Thom isomorphism \cite[Corollary~4D.9, p.~441]{Ha02}, so the mapping cone has zero cohomology.
Its homology is finitely generated since the elliptic bundles $S$ over punctured compact curves and the bundle pairs over $S$ have finite CW type.
It therefore vanishes by the universal coefficient theorem \cite[Corollary~3.3]{Ha02}.
A loop in $S$ corresponds up to sign to the normal disk bundle over it, whose boundary is a torus.

\emph{The relations.}
We have $H_2(Z,\Z)=\bigwedge^2\Lambda\oplus\bigl(\Lambda\otimes H_1(\PP^1\setminus\Sigma,\Z)\bigr)$.
For classes $\lambda$ and $\mu$ in $H_1(Z,\Z)$, at least one of them in $\Lambda$, we write $\lambda\wedge\mu$ for the class of the torus spanned by commuting loops that represent them.
We extend this notation bilinearly, with $\sigma_j\wedge\sigma_j=0$.

The surface $S_0^{(j)}\setminus S_1^{(j)}$ is a bundle over $R\setminus T\cong\C$ with fiber $\mathbb{E}$ and meridian $\sigma_j$.
Its first homology is generated by $\alpha_j$ and $\alpha_j'$, which give the classes $\alpha_j\wedge\sigma_j$ and $\alpha_j'\wedge\sigma_j$.

Near $T\setminus R$, the function $t_j$ is an equation of $T$, and we use it to define the cover $t_j=\xi^{n_j}$.
Hence $S_1^{(j)}\setminus S_0^{(j)}$ is the product of $\mathbb{E}/\langle\frac1{n_j}\rangle$ and $T\setminus R$, a torus without a point.
Its first homology has four generators.
Three generators are represented by loops with constant $\xi$ and classes $\alpha_j'$, $\beta_j$ and $\beta_j'$ in $H_1(Z,\Z)$.
Their tori are
\[
\alpha_j'\wedge(n_j\sigma_j+\alpha_j),\qquad\beta_j\wedge(n_j\sigma_j+\alpha_j),\qquad\beta_j'\wedge(n_j\sigma_j+\alpha_j).
\]
The fourth is the path from $w$ to $w-\frac1{n_j}$, on which the argument of $\xi$ increases by $\frac{2\pi}{n_j}$.
By \eqref{eq:invariant-coordinate}, $u$ is constant on it, and $t_j$ turns once.
So its class is $\sigma_j$, and its torus is $\sigma_j\wedge(n_j\sigma_j+\alpha_j)=\sigma_j\wedge\alpha_j$.
Indeed, for $s,\vartheta\in[0,1]$, take $w=w_0-s/n_j$ and $\xi=\rho\,e^{2\pi\sqrt{-1}(s/n_j+\vartheta)}$.
On this torus, $z$ is constant, $u=u_0+\vartheta$ and $t_j=\rho^{n_j}e^{2\pi\sqrt{-1}(s+n_j\vartheta)}$.
The change of parameters $(s,\vartheta)\mapsto(s+n_j\vartheta,\vartheta)$ exhibits the two circle factors.

Therefore $H_2(Y,\Z)$ is the quotient of $H_2(Z,\Z)$ by the relations, for $j=1,2,3$,
\begin{equation}\label{eq:relations}
\begin{gathered}
\alpha_j\wedge\sigma_j=\alpha_j'\wedge\sigma_j=\alpha_j'\wedge\alpha_j=0,\\
\beta_j\wedge(n_j\sigma_j+\alpha_j)=\beta_j'\wedge(n_j\sigma_j+\alpha_j)=0.
\end{gathered}
\end{equation}

\emph{Homomorphisms to $J$.}
A homomorphism $\varphi\colon H_2(Z,\Z)\to J$ determines the alternating form $\theta(\lambda,\mu)=\varphi(\lambda\wedge\mu)$ on $\Lambda$ and the homomorphisms $\psi_j(\lambda)=\varphi(\lambda\wedge\sigma_j)$ for $j=1,2,3$.
By \eqref{eq:sigma} and $c_1+c_2+c_3=0$, we have $\sigma_1+\sigma_2+\sigma_3=v$ in $H_1(Z,\Z)$, so
\begin{equation}\label{eq:psi-sum}
\psi_1(\lambda)+\psi_2(\lambda)+\psi_3(\lambda)=\theta(\lambda,v)\qquad(\lambda\in\Lambda).
\end{equation}
Conversely, an alternating form $\theta$ and homomorphisms $\psi_1,\psi_2,\psi_3$ with \eqref{eq:psi-sum} come from exactly one $\varphi$.
Indeed, $H_2(Z,\Z)$ is the direct sum of $\bigwedge^2\Lambda$, $\Lambda\otimes c_2$ and $\Lambda\otimes c_3$.
Since $c_2=\sigma_2$ and $c_3=\sigma_3$, the data $\theta,\psi_2,\psi_3$ determine $\varphi$ and can be prescribed, and \eqref{eq:psi-sum} then determines $\psi_1$.

We express the relations \eqref{eq:relations} in these data.
The relations $\alpha_j\wedge\sigma_j=\alpha_j'\wedge\sigma_j=0$ say that $\psi_j(\alpha_j)=\psi_j(\alpha_j')=0$.
The other three say that $\theta(\lambda,\alpha_j)=-n_j\psi_j(\lambda)$ for $\lambda=\alpha_j',\beta_j,\beta_j'$.
For $\lambda=\alpha_j$, both sides of this equation vanish.
The vectors $\alpha_j,\alpha_j',\beta_j,\beta_j'$ form a basis of $\Lambda$, so the equation then holds for all $\lambda$.
Hence $\varphi$ factors through $H_2(Y,\Z)$ if and only if, for all $j$ and all $\lambda\in\Lambda$,
\begin{equation}\label{eq:factor-conditions}
\psi_j(\alpha_j)=\psi_j(\alpha_j')=0,\qquad\theta(\lambda,\alpha_j)=-n_j\psi_j(\lambda).
\end{equation}
Since $\psi_j$ vanishes on $\alpha_j$ and $\alpha_j'$, it is the homomorphism of \cref{subsec:homology} with $r_j=\psi_j(\beta_j)$ and $s_j=\psi_j(\beta_j')$.

Conversely, let $r_j,s_j\in J$ be given, with the homomorphisms $\psi_j$ of \cref{subsec:homology}.
Since $\alpha_1,\alpha_2,\alpha_3,v$ is a basis of $\Lambda$, there is a unique bilinear form $\theta$ on $\Lambda$ with $\theta(\lambda,\alpha_j)=-n_j\psi_j(\lambda)$ and $\theta(\lambda,v)=\sum_j\psi_j(\lambda)$ for all $\lambda$.
The data $\theta,\psi_1,\psi_2,\psi_3$ satisfy \eqref{eq:psi-sum} and \eqref{eq:factor-conditions}.
So they define an element of $\operatorname{Hom}(H_2(Y,\Z),J)$ if and only if $\theta$ is alternating.
A bilinear form is alternating if and only if $\theta(x,x)=0$ and $\theta(x,y)+\theta(y,x)=0$ for all elements $x\ne y$ of a basis.
We evaluate these conditions on the basis $\alpha_1,\alpha_2,\alpha_3,v$.
The tables of \cref{subsec:construction,subsec:homology} give the values
\[
\begin{aligned}
\psi_1(\alpha_2)&=\psi_1(\lambda_2+\lambda_4)=s_1, & \psi_1(\alpha_3)&=\psi_1(\lambda_1+\lambda_4)=r_1,\\
\psi_2(\alpha_1)&=\psi_2(\lambda_3)=r_2, & \psi_2(\alpha_3)&=\psi_2(\lambda_1+\lambda_4)=s_2-r_2,\\
\psi_3(\alpha_1)&=\psi_3(\lambda_3)=r_3, & \psi_3(\alpha_2)&=\psi_3(\lambda_2+\lambda_4)=r_3+s_3 .
\end{aligned}
\]
First, $\theta(\alpha_j,\alpha_j)=-n_j\psi_j(\alpha_j)=0$.
For $i<j$, we have $\theta(\alpha_i,\alpha_j)+\theta(\alpha_j,\alpha_i)=-n_j\psi_j(\alpha_i)-n_i\psi_i(\alpha_j)$.
Its vanishing for $(i,j)=(1,2),(1,3),(2,3)$ is \eqref{eq:system-a1-a2}, \eqref{eq:system-a1-a3} and \eqref{eq:system-a2-a3}, respectively.
Next, $\theta(v,\alpha_j)+\theta(\alpha_j,v)=-n_j\psi_j(v)+\sum_{i\ne j}\psi_i(\alpha_j)$, because $\psi_j(\alpha_j)=0$.
Its vanishing for $j=1,2,3$ is \eqref{eq:system-v-a1}, \eqref{eq:system-v-a2} and \eqref{eq:system-v-a3}.
Finally, $\theta(v,v)=\sum_j\psi_j(v)$, and its vanishing is \eqref{eq:system-v-v}.
\end{proof}

\begin{proof}[Proof of \cref{prop:family}\ref{it:family-homology}]
Both vectors $v$ satisfy \eqref{eq:clutching}.

\emph{The case $n=(1,1,1)$ and $v=(0,-1,-1,-2)$.}
Here, $\psi_1(v)=-s_1$, $\psi_2(v)=-r_2-s_2$ and $\psi_3(v)=-2r_3-2s_3$.
Equations \eqref{eq:system-a1-a2} and \eqref{eq:system-a1-a3} give $s_1=-r_2$ and $r_1=-r_3$.
Equation \eqref{eq:system-v-a1} reads $-s_1=r_2+r_3$.
Hence $r_3=0$ and $r_1=0$.
Then \eqref{eq:system-a2-a3} becomes $s_3=r_2-s_2$, and \eqref{eq:system-v-a2} becomes $s_3=-s_2$.
So $r_2=0$ and $s_1=0$.
Equation \eqref{eq:system-v-a3}, which reads $-2s_3=s_2$, becomes $2s_2=s_2$.
So $s_2=s_3=0$, and all unknowns vanish.
Hence $\operatorname{Hom}(H_2(Y,\Z),J)=0$ for every $J$, and $H_2(Y,\Z)=0$.

\emph{The case $n=(2,3,k)$ with $k\ge1$ and $v=(2,-1,0,2)$.}
Here, $\psi_1(v)=2r_1-s_1$, $\psi_2(v)=-2r_2+3s_2$ and $\psi_3(v)=-r_3$.
Equation \eqref{eq:system-v-v} reads $2r_1-s_1=2r_2-3s_2+r_3$.
Together with \eqref{eq:system-v-a1}, which reads $2(2r_1-s_1)=r_2+r_3$, it gives $r_3=-3r_2+6s_2$.
Now, \eqref{eq:system-v-a3} reads $-kr_3=r_1-r_2+s_2$.
Solving \eqref{eq:system-v-a3}, \eqref{eq:system-v-v} and \eqref{eq:system-v-a2} in turn gives
\begin{align*}
r_1&=(3k+1)r_2-(6k+1)s_2,\\
s_1&=(6k+3)r_2-(12k+5)s_2,\\
s_3&=-(6k+6)r_2+(12k+8)s_2.
\end{align*}
Equations \eqref{eq:system-a1-a2}, \eqref{eq:system-a1-a3} and \eqref{eq:system-a2-a3} become
\begin{align*}
(12k+9)r_2-(24k+10)s_2&=0,\\
(3k+2)r_2-(6k+2)s_2&=0,\\
-(6k^2+9k+3)r_2+(12k^2+14k+3)s_2&=0.
\end{align*}
The determinant of the coefficients in the equations that come from \eqref{eq:system-a1-a2} and \eqref{eq:system-a1-a3} is
\[
-(72k^2+78k+18)+(72k^2+78k+20)=2,
\]
and that for the equations that come from \eqref{eq:system-a1-a2} and \eqref{eq:system-a2-a3} is
\[
(144k^3+276k^2+162k+27)-(144k^3+276k^2+162k+30)=-3.
\]
By Cramer's rule, $2$ and $3$ annihilate $r_2$ and $s_2$, so $r_2=s_2=0$.
Then all unknowns vanish, and $H_2(Y,\Z)=0$ as before.

In both cases, $b_2(Y)=0$.
Since $Y$ is simply connected and $e(Y)=0$, it follows that $b_3(Y)=2$.
\end{proof}

\subsection{Diffeomorphism type}\label{subsec:diffeomorphism}

\begin{proof}[Proof of \cref{thm:intro-examples}]
For $k\ge1$, let $Y_k=Y((2,3,k);(2,-1,0,2))$ be the threefold of \cref{subsec:construction}.
By \cref{prop:family}\ref{it:family-canonical}, its plurigenera are given by \eqref{eq:intro-nrs} with $(n,r,s)=(k,2,3)$, and $\delta=\frac16-\frac1k$.
The sign of $\delta$ gives $\kappa(Y_k)$.

By \cref{prop:family}, $Y_k$ is simply connected with $H_2(Y_k,\Z)=0$, $b_3(Y_k)=2$ and $a(Y_k)=1$.
By Poincar\'e duality and the universal coefficient theorem \cite[Theorems~3.30 and~3.2, Corollary~3.3]{Ha02}, $H_3(Y_k,\Z)\cong H^3(Y_k,\Z)$ has the same torsion as $H_2(Y_k,\Z)$, hence none.
Thus $H_3(Y_k,\Z)\cong\Z^2$.
The same theorems give $H_4(Y_k,\Z)=H_5(Y_k,\Z)=0$ and $H^2(Y_k,\Z/2)=0$, so $w_2(Y_k)=0$.
Thus $Y_k$ and $S^3\times S^3$ are closed smooth simply connected spin six-manifolds with torsion-free homology, $H^2=0$ and $H^3\cong\Z^2$ over $\Z$.
Their trilinear forms and first Pontryagin homomorphisms vanish since $H^2=0$.
Wall's classification \cite[hypothesis (H), p.~355, and Theorems~3 and~5, pp.~358 and~361]{Wa66} gives a diffeomorphism from $Y_k$ to $S^3\times S^3$.

Let $k\ge7$, so that $\delta>0$.
By \eqref{eq:plurigenera-bound}, $P_m(Y_k)\le1+m\delta$ for all $m\ge1$, with equality if $m$ is divisible by $6k$.
Hence $\delta=\limsup_{m\to\infty}P_m(Y_k)/m$.
The plurigenera are invariant under biholomorphic maps, and $\frac16-\frac1k$ determines $k$.
So the $Y_k$ with $k\ge7$ are pairwise nonbiholomorphic.
\end{proof}

\begin{remark}\label{rem:necessary-zero}
The hypothesis $e(X)>0$ in \cref{thm:product} is needed for the uniqueness of the reducible support.
Indeed, $Y_6$ has $H_1=H_2=0$ over $\Z$, Euler number zero and three fibers with reducible support.
Here, $\ell=0$ and $\sum_j\nu_{p_j}=\frac12+\frac23+\frac56=2$.
Hence $\kappa(Y_6)=0$.
The same three terms occur for the rational homology six-spheres of \cref{thm:rational} with $(n,r,s)=(6,2,3)$.
\end{remark}

\begin{remark}\label{rem:tsuji}
Tsuji constructed complex structures on $S^3\times S^3$ by a surgery on three-dimensional Hopf manifolds.
No member $Y(n;v)$ is biholomorphic to one of Tsuji's manifolds that is diffeomorphic to $S^3\times S^3$.
Indeed, by \cite[(1.12), p.~354]{Ts84}, each of these manifolds is obtained from a Hopf manifold with coordinates $z_1,z_2,z_3$ when the elliptic curve $z_1=z_2=0$ is replaced by a Hopf surface $S_\infty$.
It contains the four distinct irreducible surfaces $S_\infty$, $\{z_3=0\}$ and the closures of $\{z_1=0\}$ and $\{z_2=0\}$, and each of the last two meets each of the first two.
For one of the two families, this is part of \cite[Corollary~3.15, p.~371]{Ts84}.
If $Y(n;v)$ were biholomorphic to one of them, then $b_2(Y(n;v))=0$, and by \cref{prop:family}\ref{it:family-reduction} each of the four surfaces would be a component of a fiber.
Their union is connected, so all four would lie in the same fiber.
By \cref{prop:family}\ref{it:family-fibres}, every fiber has at most two components.
\end{remark}
\section{A varying family on rational homology spheres}\label{sec:rational}
We construct the fibrations in \cref{thm:rational} by completing a marked family of complex tori at six values.
The homology and the remaining assertions are proved in \cref{sec:homology}.

\begin{proposition}\label{prop:rational-fibers}
The threefolds $X$ in \cref{thm:rational} can be chosen with the following properties.
The algebraic reduction is a fibration over $\PP^1$ by complex two-tori over the regular values, and $K_X$ has infinite order.
In a coordinate $t$ on $\PP^1$, there is one fiber $S_{2,0}+nS_{2,1}$ with reducible support, over $t=2$.
Its two smooth components meet transversely along an elliptic curve.
Three other fibers are reduced and irreducible with normal crossings.
The fibers over $3$ and $4$ have smooth torus supports and multiplicities $r$ and $s$, respectively.
All remaining fibers are smooth.
\end{proposition}

We prove \cref{thm:rational,prop:rational-fibers} together.

\subsection{A family of marked periods}

We construct a family of marked tori in which the fiber over $2$ contains an elliptic curve and all but at most countably many fibers contain no curves.
Fix positive integers $n,r,s$ with $\gcd(r,s)=1$ and take a real parameter $1<\theta<2$.
On the base with $0,1,\infty$ removed, use the affine coordinate $t$ and the four columns $x_1,x_2,y_1,y_2$ of $(I,Z)$, where
\begin{equation}\label{eq:marked-periods}
Z=
\begin{pmatrix}
a(t)&b\\
c&d(t)
\end{pmatrix},\qquad
\begin{aligned}
a(t)&=1+i+\log(t/2)/(2\pi i), & b&=-1+i,\\
d(t)&=\theta+i\sqrt2+\log(t-1)/(2\pi i), & c&=\sqrt2-i \theta .
\end{aligned}
\end{equation}

The logarithms are real on $t>1$.
Changes of branches add integral multiples of $x_1,x_2$ to $y_1,y_2$, respectively.
These columns generate a lattice $\Lambda_t$.
Indeed,
\begin{equation*}
\det\mathrm{Im}\,Z=
\left(1-\frac{\log|t/2|}{2\pi}\right)
\left(\sqrt2-\frac{\log|t-1|}{2\pi}\right)+\theta>0.
\end{equation*}

Suppose the two factors have opposite signs.
The first cannot be positive and the second negative, since $|t|<2e^{2\pi}$ and $|t-1|>e^{2\pi\sqrt2}$ contradict the triangle inequality.
Hence $|t|\ge 2e^{2\pi}$ and $|t-1|\le e^{2\pi\sqrt2}$.
By the same inequality, both factors have absolute value less than one, so their product exceeds $-1>-\theta$.
The marked basis gives a local real trivialization.
Thus the family $\C^2/\Lambda_t$ is a proper holomorphic submersion over $\PP^1\setminus\{0,1,\infty\}$.
The monodromies at zero and one add $x_1$ to $y_1$ and $x_2$ to $y_2$, respectively.
At infinity, take the inverse product.

We modify the fibers at $2,3,4$.
At $t=2$, we have $y_2=i y_1$.
These two periods span an elliptic subtorus there.
A fixed integral alternating form in block notation
\begin{equation*}
\begin{pmatrix}A&B\\-B^{\mathsf t}&C\end{pmatrix}
\end{equation*}
is of type $(1,1)$ precisely when its restriction to the complex kernel of $(I,Z)$ vanishes, that is,
\begin{equation*}
Z^{\mathsf t} A Z-Z^{\mathsf t}B+B^{\mathsf t} Z+C=0 .
\end{equation*}

If this holds throughout the universal cover, continue independently around zero and one.
The coefficient of the product of the two winding numbers gives $A=0$.
The two linear coefficients give $B_{12}=B_{21}=0$.
The remaining equation is $-cB_{22}+bB_{11}+C_{12}=0$.
Its real part and the irrationality of $\sqrt2$ give $B_{22}=0$.
The imaginary part gives $B_{11}=0$, so also $C=0$.
Countability and the identity theorem show that all but at most countably many smooth tori have zero N\'eron--Severi group and contain no curves, since a curve has positive area for a K\"ahler form.

\subsection{Completion at the three points with nontrivial unipotent monodromy}

Here are explicit toric charts for the periodic construction.
Write $u$ for the local coordinate $t,t-1$ or $1/t$.
Let $u_j$ be the additive fiber coordinates.
On the quotient by $x_1,x_2$, use the multiplicative coordinates $z_j=\exp(2\pi i u_j)$.
At zero, the first coordinate degenerates.
At one, interchange the coordinates and the corresponding periods.
At infinity, both coordinates degenerate and we replace each $y_j$ by $-y_j$.
Let $d_{\mathrm{tor}}$ be the number of degenerating coordinates.
By \eqref{eq:marked-periods}, there are holomorphic units $q_j(k,u)$ on the disk that are characters in $k\in\Z^2$.
The remaining $\Z^2$ action multiplies $z_j$ by
\begin{equation*}
u^{k_j} q_j(k,u)\quad (j\le d_{\mathrm{tor}}),\qquad
q_j(k,u)\quad (j>d_{\mathrm{tor}}),\qquad k\in\Z^2 .
\end{equation*}
If $d_{\mathrm{tor}}=1$, then $|q_2((0,1),0)|\ne1$ by the positive imaginary part of the other diagonal entry.

Triangulate $\R^{d_{\mathrm{tor}}}$ by unit intervals or unit squares divided by the diagonal from lower left to upper right, as in \cref{fig:periodic-triangulation}.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.9]
\fill[black!12] (1,0) -- (2,0) -- (2,1) -- cycle;
\fill[black!26] (1,0) -- (1,1) -- (2,1) -- cycle;
\draw[step=1cm,gray] (0,0) grid (3,2);
\foreach \x in {0,1,2} \foreach \y in {0,1} {\draw (\x,\y) -- ++(1,1);}
\foreach \x in {0,1,2,3} \foreach \y in {0,1,2} {\fill (\x,\y) circle (1.4pt);}
\draw[thick] (1,0) rectangle (2,1);
\node[below] at (1,0) {$(0,0)$};
\node[above] at (2,1) {$(1,1)$};
\end{tikzpicture}
\caption{The triangulation at infinity.
The shaded square represents one vertex orbit, three edge orbits and two triangle orbits under translations by $\Z^2$.}\label{fig:periodic-triangulation}
\end{figure}

For every maximal simplex with vertices $v_0,\ldots,v_{d_{\mathrm{tor}}}$, use a chart with coordinates $w_0,\ldots,w_{d_{\mathrm{tor}}}$, retaining the remaining $\C^*$ coordinate if any.
On the open torus, set
\begin{equation}\label{eq:toric-charts}
u=\prod_i w_i,\qquad z_j=\prod_i w_i^{(v_i)_j}\quad (j\le d_{\mathrm{tor}}).
\end{equation}

\emph{Gluing.}
Let $\varsigma$ and $\varsigma'$ be maximal simplices with common face $\varrho$, possibly empty, and charts $W_\varsigma$ and $W_{\varsigma'}$.
Let $W_\varsigma^\varrho\subset W_\varsigma$ be the open set where $w_i\ne0$ for all vertices $v_i$ of $\varsigma$ outside $\varrho$.
The simplices have volume $1/d_{\mathrm{tor}}!$, so the vectors $(v_i,1)$ for the vertices of $\varsigma$ form a basis of $\Z^{d_{\mathrm{tor}}+1}$.
Hence \eqref{eq:toric-charts} identifies the set $u\ne0$ in $W_\varsigma$ with the set of all $(u,z)$ with nonzero entries.
Write $(v_i,1)=\sum_{i'}\alpha_{ii'}(v'_{i'},1)$ with integers $\alpha_{ii'}$, where the $v'_{i'}$ are the vertices of $\varsigma'$.
The transition is $w'_{i'}=\prod_iw_i^{\alpha_{ii'}}$.
For a vertex $v_i$ of $\varrho$, the vector $(v_i,1)$ is one of the $(v'_{i'},1)$, so $w_i$ occurs only in the coordinate of that vertex, with exponent one.
Thus negative exponents occur only for vertices outside $\varrho$, and the transition is an isomorphism from $W_\varsigma^\varrho$ onto $W_{\varsigma'}^\varrho$.
We glue all charts by these transitions.
They are compatible because they agree on the dense set $u\ne0$.

\emph{Separation.}
Suppose that $x\in W_\varsigma$ and $x'\in W_{\varsigma'}$ have no disjoint neighborhoods.
The set $u\ne0$ is dense, so there is a sequence $x_\nu$ with $u(x_\nu)\ne0$ that converges to $x$ in $W_\varsigma$ and to $x'$ in $W_{\varsigma'}$.
We show $x\in W_\varsigma^\varrho$ and $x'\in W_{\varsigma'}^\varrho$.
Then $x'$ is the image of $x$ under the transition by continuity, so the two points are identified.
The convex sets $\varsigma$ and $\varsigma'$ meet in the common face $\varrho$.
Hence there is a linear form $\Xi$ on $\R^{d_{\mathrm{tor}}+1}$ that vanishes on $(v,1)$ for $v\in\varrho$, is positive on $(v_i,1)$ for the other vertices of $\varsigma$, and is negative on $(v'_{i'},1)$ for the other vertices of $\varsigma'$.
By \eqref{eq:toric-charts}, the vector of the numbers $\log|z_j|$ and $\log|u|$ is $\sum_i\log|w_i|\,(v_i,1)$.
Apply $\Xi$ to this vector at $x_\nu$.
In the chart of $\varsigma$, the result is $\sum_i\log|w_i|\,\Xi(v_i,1)$ over the vertices outside $\varrho$, with positive coefficients $\Xi(v_i,1)$.
It is bounded above, and it tends to $-\infty$ if some $w_i(x)$ with $v_i$ outside $\varrho$ is zero.
In the chart of $\varsigma'$, the coefficients are negative, so the result is bounded below.
Hence $x\in W_\varsigma^\varrho$, and $x'\in W_{\varsigma'}^\varrho$ by symmetry.
The glued space is therefore a Hausdorff manifold $\mathcal W$ with a holomorphic function $u$.

\emph{The action.}
Let $k\in\Z^2$, and let $k'$ consist of its first $d_{\mathrm{tor}}$ entries.
Translation by $k'$ maps the triangulation to itself.
Since the vectors $(v_i+k',1)$ form a basis, there are unique units $\epsilon_i(k,u)$, monomials in the $q_j(k,u)$, with
\[
 \prod_i\epsilon_i=1,\qquad\prod_i\epsilon_i^{(v_i+k')_j}=q_j(k,u)\quad(j\le d_{\mathrm{tor}}).
\]
Map $W_\varsigma$ to $W_{\varsigma+k'}$ by $w_i\mapsto\epsilon_i(k,u)w_i$, and multiply the remaining coordinate, if any, by $q_j(k,u)$.
This map preserves $u$ and multiplies $z_j$ by $u^{k_j}q_j(k,u)$ for $j\le d_{\mathrm{tor}}$, so it extends the action of $k$.
The extensions are compatible with the gluing and form a group action, because this holds on the dense set $u\ne0$.

\emph{Freeness.}
For $u\ne0$, the action is the action of a lattice on $\C^2$ modulo $x_1,x_2$.
Let $x\in W_\varsigma$ with $u(x)=0$, and let $\varrho(x)$ be the nonempty face spanned by the vertices with $w_i(x)=0$.
It does not depend on the chart, and $\varrho(kx)=\varrho(x)+k'$.
If $kx=x$, then $k'=0$, because a nonzero translation does not map a bounded set to itself.
For $d_{\mathrm{tor}}=2$, this means $k=0$.
For $d_{\mathrm{tor}}=1$, the element $k=(0,k_2)$ multiplies the remaining coordinate by $q_2((0,1),0)^{k_2}$, whose modulus is not one unless $k_2=0$.

\emph{Proper discontinuity.}
Let $x_\nu\to x$ and $k_\nu x_\nu\to x'$ in $\mathcal W$, with $k_\nu\in\Z^2$.
We show that the $k_\nu$ are bounded.
If $u(x)\ne0$, this holds because the lattices $\Lambda_t$ depend continuously on $t$.
Let $u(x)=0$, with $x\in W_\varsigma$ and $x'\in W_{\varsigma'}$.
It suffices to treat a sequence with all $u(x_\nu)\ne0$ and a sequence with all $u(x_\nu)=0$.
For $u\ne0$, use the real coordinates
\begin{equation*}
\frac{\log|z_j|}{\log|u|}\quad(j\le d_{\mathrm{tor}}),\qquad
\log|z_j|\quad(j>d_{\mathrm{tor}}).
\end{equation*}
In the chart of $\varsigma$, put $t_i=\log|w_i|/\log|u|$, so that $\sum_it_i=1$ and the first $d_{\mathrm{tor}}$ real coordinates are $\sum_it_i(v_i)_j$.
Along $x_\nu$, the numbers $\log|w_i|$ are bounded above and $\log|u|\to-\infty$.
Hence each $t_i$ is bounded below by a sequence tending to zero, and bounded above because the sum is one.
Thus the real coordinates of $x_\nu$ are bounded, and so are those of $k_\nu x_\nu$.
The function $\log|q_j(k,u)|$ is linear in $k$, with coefficients that are continuous in $u$ on the disk.
Hence the action of $k$ adds $\mathsf M(u)k$ to the vector of real coordinates, for a real matrix $\mathsf M(u)$ of size two.
For $d_{\mathrm{tor}}=2$, the limit of $\mathsf M(u)$ at $u=0$ is the identity.
For $d_{\mathrm{tor}}=1$, the limit has first row $(1,0)$ and second row $(\log|q_2((1,0),0)|,\log|q_2((0,1),0)|)$, and its last entry is not zero.
In both cases, the limit is invertible, so the $k_\nu$ are bounded.
For a sequence with $u(x_\nu)=0$, the face $\varrho(x_\nu)$ lies in $\varsigma$ and $\varrho(x_\nu)+k_\nu'$ lies in $\varsigma'$ for large $\nu$.
Hence the $k_\nu'$ are bounded.
For $d_{\mathrm{tor}}=1$, the remaining coordinate converges in $\C^*$ along both sequences and is multiplied by $q_2((1,0),0)^{k_{\nu,1}}q_2((0,1),0)^{k_{\nu,2}}$.
Since $|q_2((0,1),0)|\ne1$, the $k_{\nu,2}$ are bounded.
Consequently, the quotient of $\mathcal W$ by $\Z^2$ is a Hausdorff manifold.

\emph{Properness.}
We show that the quotient is proper over a small closed disk $|u|\le\rho_0$.
Choose $\rho_0<1$ so small that $\mathsf M(u)$ is invertible with bounded inverse for $0<|u|\le\rho_0$.
Then there is a bounded set $\mathcal R\subset\R^2$ such that every orbit with $0<|u|\le\rho_0$ has a point with real coordinates in $\mathcal R$.
Let $x$ be such a point.
Its first $d_{\mathrm{tor}}$ real coordinates lie in some maximal simplex $\varsigma$, and the numbers $t_i$ are its barycentric coordinates there.
Since $0\le t_i\le1$, we get $|w_i|=|u|^{t_i}\le1$ in the chart of $\varsigma$.
Only finitely many simplices meet the bounded set of these coordinates.
For $d_{\mathrm{tor}}=1$, the remaining coordinate lies in a compact annulus.
Hence all these points lie in a compact subset $\mathcal C$ of $\mathcal W$, a finite union of closed polydisks times an annulus.
A point $x$ with $u(x)=0$ is a limit of points $x_\nu$ with $u(x_\nu)\ne0$.
Their orbits have points in $\mathcal C$, and a subsequence of these converges to a point of $\mathcal C$.
Its image in the Hausdorff quotient is the image of $x$.
Thus the inverse image of the disk $|u|\le\rho_0$ in the quotient is the image of the compact set $\mathcal C\cap\{|u|\le\rho_0\}$.
Over the punctured disk, the quotient is the original family.

The central fiber is reduced irreducible with normal crossings since every vertex is a translate of the origin.
Its smooth stratum is the torus orbit of the origin vertex modulo the residual action.
For $d_{\mathrm{tor}}=1$, the smooth stratum is $(\C^*)^2$ modulo the nondegenerating period, hence a $\C^*$-bundle over an elliptic curve.
The edge orbit gives one elliptic curve.
The entire support has Euler number zero.
For $d_{\mathrm{tor}}=2$, the smooth stratum is $(\C^*)^2$.
The edge and triangle orbits give three copies of $\C^*$ and two points.
The entire support has Euler number two.
The form $du\wedge du_1\wedge du_2$ is invariant and a unit volume form in these coordinates.
Indeed, the logarithmic determinant in \eqref{eq:toric-charts} is unimodular and the factor $u$ cancels all coordinate poles.

\subsection{Modifying the fiber containing the elliptic curve}

We replace the torus over $2$ by two surfaces meeting along an elliptic curve.
For the product case, compare \cite[Proposition~6.13]{Hex159} and \cref{sec:examples}.
Put $u=t-2$.
In \eqref{eq:marked-periods}, use the branches of the logarithms that are real at $t=2$.
Center linear fiber coordinates $w,z$ at zero, holomorphically in $u$, with $y_1=(1,0)$.
Then
\begin{equation*}
y_2=(\tau(u),u\,p(u)),\qquad \tau(0)=i,\qquad
m_1x_1+m_2x_2=(b_m(u),\zeta_m(u)),\quad m\in\Z^2.
\end{equation*}

The $\zeta_m(0)$ form a lattice in $\C$ with basis from the two $x_j$ since $y_1,y_2$ span a complex line at zero and all four periods are a real basis.
Shrink the disk so the $\zeta_m(u)$ are uniformly discrete, with $|\zeta_m(u)|\ge\epsilon_0|m|$ for some $\epsilon_0>0$.
The functions $b_m,\zeta_m$ are additive in $m$.

First, divide by $y_1$ and write $A=\exp(2\pi i w)$.
For each $m\in\Z^2$, take the chart
\begin{equation}\label{eq:hopf-chart}
(z-\zeta_m(u)) A^n=u B_m,\qquad (A,B_m)\ne(0,0).
\end{equation}

Delete from it the sets $u=0,z=\zeta_l(0)$ for $l\ne m$.
Where $u\ne0$, all charts are identified by $(A,z,u)$.
On $u=0$ away from the lattice points, use the transition
\begin{equation*}
B_l=B_m\,\frac{z-\zeta_l(u)}{z-\zeta_m(u)} .
\end{equation*}

The transition holds on a neighborhood of each such point of the central fiber.
The charts are smooth.
Where $A\ne0$, solve for $z$, and where $B_m\ne0$, use $A,z-\zeta_m(u),B_m$ as coordinates.
The glued space is Hausdorff since limits with the same $z,u$ on the central fiber lie either in the same single chart or in the common transition domain.

The action of $ky_2+m_1x_1+m_2x_2$, $k\in\Z$, now extends.
Set $Q=\exp(2\pi i(k\tau(u)+b_m(u)))$.
From chart $l$ to chart $l+m$, the action is
\begin{equation}\label{eq:hopf-action}
A'=Q A,\qquad z'=z+\zeta_m(u)+k u p(u),\qquad
B'_{l+m}=Q^n(B_l+k p(u) A^n).
\end{equation}

Indeed, for $u\ne0$ the element adds $k\tau(u)+b_m(u)$ to $w$ and $\zeta_m(u)+kup(u)$ to $z$, and \eqref{eq:hopf-chart} gives
\[
 uB'_{l+m}=(z'-\zeta_{l+m}(u))A'^n=(z-\zeta_l(u)+kup(u))\,Q^nA^n=u\,Q^n(B_l+kp(u)A^n).
\]
The formulas \eqref{eq:hopf-action} are holomorphic on chart $l$.
If $A=0$, then $B_l\ne0$ and $B'_{l+m}=Q^nB_l\ne0$.
At $u=0$, the equation $z'=\zeta_{l'}(0)$ means $z=\zeta_{l'-m}(0)$, so the deleted sets of chart $l$ are mapped to those of chart $l+m$.
Hence \eqref{eq:hopf-action} maps chart $l$ to chart $l+m$.
The maps are compatible with the transitions and form a group action, because this holds on the dense set $u\ne0$.

\emph{Freeness.}
For $u\ne0$, the action is that of a lattice.
At $u=0$, a stabilizer has $\zeta_m(0)=0$, so $m=0$.
Then $Q=\exp(2\pi ik\tau(0))=e^{-2\pi k}$.
If $A\ne0$, then $A'=QA=A$ gives $k=0$.
If $A=0$, then $B_l\ne0$ and $B'_l=Q^nB_l=B_l$ gives $k=0$.

\emph{Proper discontinuity.}
Let $x_\nu\to x$ and $x'_\nu\to x'$ in the glued space, where $x'_\nu$ is the image of $x_\nu$ under the element with parameters $(k_\nu,m_\nu)$.
We show that these parameters are bounded.
If $u(x)\ne0$, this holds for the lattices $\Lambda_t$, which depend continuously on $t$.
Let $u(x)=0$, with $x$ in chart $l$ and $x'$ in chart $l'$.
We omit the index $\nu$ and write $(A,z,u)$ and $(A',z',u)$ for the coordinates of $x_\nu$ and $x'_\nu$.

First, let $u\ne0$ along the sequence.
There are positive constants $\epsilon_1,\epsilon_2$ with
\begin{equation*}
\epsilon_1|u|^{1/n}\le |A|,|A'|\le\epsilon_2 .
\end{equation*}
The upper bound holds because $A$ and $A'$ converge.
If $A(x)\ne0$, then $|A|$ is bounded below.
If $A(x)=0$, then $B_l(x)\ne0$, so $|B_l|$ is bounded below near $x$, while $|z-\zeta_l(u)|$ is bounded.
Then \eqref{eq:hopf-chart} gives $|A|^n=|u||B_l|/|z-\zeta_l(u)|\ge\epsilon_1^n|u|$.
The same holds for $A'$ in chart $l'$.
Since $z'-z=\zeta_m(u)+kup(u)$ is bounded and $|\zeta_m(u)|\ge\epsilon_0|m|$, we get
\begin{equation*}
|m|\le\epsilon_3(1+|ku|)
\end{equation*}
for a constant $\epsilon_3$.
Since $A'=QA$, the bounds on $A$ and $A'$ give $\bigl|\log|Q|\bigr|\le\epsilon_4(1+|\log|u||)$.
Here $\log|Q|=-2\pi(k\,\mathrm{Im}\,\tau(u)+\mathrm{Im}\,b_m(u))$, the function $\mathrm{Im}\,\tau$ is at least $1/2$ near zero, and $|b_m(u)|\le\epsilon_5|m|$ by additivity.
Hence
\begin{equation*}
|k|\le\epsilon_6(1+|\log |u||+|m|).
\end{equation*}
Inserting this bound into the bound for $m$ gives $|m|\le\epsilon_3(1+\epsilon_6|u|(1+|\log|u||))+\epsilon_3\epsilon_6|u||m|$.
For $\epsilon_3\epsilon_6|u|\le1/2$, this bounds $m$.
Then $|k|\le\epsilon_7(1+|\log|u||)$, so $ku\to0$.

Second, let $u=0$ along the sequence.
Then $z'-z=\zeta_m(0)$ is bounded, so $m$ is bounded.

In both cases, suppose that the $k_\nu$ are not bounded.
Pass to a subsequence with $m$ constant and $k\to+\infty$ or $k\to-\infty$.
Since $ku\to0$, the limits satisfy $z(x')=z(x)+\zeta_m(0)$.
If $z(x')=\zeta_{l'}(0)$, then $z(x)=\zeta_{l'-m}(0)$, and chart $l$ contains $x$ only if $l=l'-m$.
Otherwise, $x'$ lies in every chart.
Hence $x'$ lies in chart $l+m$, and the coordinates $(A',B'_{l+m})$ of $x'_\nu$ converge to those of $x'$, which are not both zero.
Let $k\to+\infty$.
Then $|Q|=\exp(-2\pi(k\,\mathrm{Im}\,\tau(u)+\mathrm{Im}\,b_m(u)))$ tends to zero, and so does $k|Q|^n$.
Since $A$ and $B_l$ are bounded, \eqref{eq:hopf-action} gives $A'\to0$ and $B'_{l+m}\to0$, a contradiction.
For $k\to-\infty$, exchange the two sequences and use the inverse element, with parameters $(-k,-m)$.
Thus the action is properly discontinuous, and the quotient is a Hausdorff manifold.

To see properness, consider any sequence on nearby smooth tori with $u\to0$.
Choose representatives $(w,z)$ that are combinations of $y_1,y_2,x_1,x_2$ with real coefficients in $[0,1]$.
Then $w$ and $z$ are bounded, so $|A|=\exp(-2\pi\,\mathrm{Im}\,w)$ is bounded above and away from zero.
After passing to a subsequence, $A$ converges and $z\to z_0$.
Choose $l$ with $\zeta_l(0)=z_0$ if possible and any $l$ otherwise.
If $(z-\zeta_l(u))/u$ stays bounded, \eqref{eq:hopf-chart} gives a convergent subsequence.
Otherwise, pass to a subsequence with $|B_l|\to\infty$ and use $m=0$ and positive $k$ in \eqref{eq:hopf-action} to put $|Q|^n|B_l|$ in a fixed compact interval in $(0,\infty)$.
This takes $k=O(1+\log|B_l|)$, so $ku\to0$ since $|B_l|=O(1/|u|)$.
The correction $k p(u) A^n/B_l$ tends to zero.
Thus $A'\to0$, $z'\to z_0$ and $|B'_l|$ stays bounded and bounded away from zero.
Again, a subsequence converges.

The central fiber is $S_{2,0}+n S_{2,1}$.
The first component has $z=\zeta_l(0)$ in \eqref{eq:hopf-chart}.
The translations in $m$ identify all these copies and the stabilizer on the chart with $l=0$ acts on $\C^2\setminus\{0\}$ by the contraction
\begin{equation*}
(A,B)\longmapsto(q A,q^n(B+p(0)A^n)),\qquad q=e^{-2\pi}.
\end{equation*}

The quotient by this contraction is the primary Hopf surface $S_{2,0}$.
The second component $A=0$ maps to the elliptic curve with lattice $\zeta_m(0)$.
Over each base chart, its remaining nonzero coordinate $B_l$ is taken modulo multiplication by $q^n$, giving an elliptic bundle.
Both components are thus compact.
Their intersection is one fiber of the latter bundle.
At the intersection, the smooth coordinates $A,z-\zeta_l(u),B_l$ satisfy $u=(z-\zeta_l(u))A^n/B_l$.
Together with the subsequence argument over the punctured disk, compactness of the central fiber proves properness.
The Euler number of the support is zero.
In these coordinates, $du\wedge dw\wedge dz$ has orders $1,n-1$ along $S_{2,0},S_{2,1}$.
Indeed, for $B_l\ne0$, use $dw=dA/(2\pi i A)$ and differentiate \eqref{eq:hopf-chart} with $m=l$ after solving for $u$.

\subsection{The two remaining marked points}

We use cyclic covers to obtain fibers of multiplicities $r$ and $s$ over $3$ and $4$, respectively.
Choose $R,S\in\Z$ with $sR+rS=1$.
Use the marked fibers at $t=3,4$, with the branches in \eqref{eq:marked-periods} along the positive real axis above $1$.
At $b=3,4$, take the data
\begin{equation*}
(b,j,d)=(3,r,R),\ (4,s,S).
\end{equation*}

Write $u$ for the local base coordinate and $\xi\in\C^2$ for the additive fiber coordinate.
Pull the original smooth family back by $u=v^j$ and take the quotient by
\begin{equation*}
(v,\xi)\longmapsto(e^{2\pi i/j}v,\ \xi-d y_2(u)/j).
\end{equation*}

This action is free since $\gcd(j,d)=1$.
Over the punctured disk, glue back by using the original torus coordinate $\xi'$,
\begin{equation}\label{eq:multiple-gluing}
\xi'=\xi+d y_2(u)\log v/(2\pi i).
\end{equation}

Thus the multiplicity is $j$, the support is a torus and the canonical order is $j-1$ by differentiation.
When $j=1$, the group is trivial and the central fiber is smooth.
The gluing can still translate the annulus.

\Cref{tab:marked-fibers} compares the monodromy ranks and canonical orders at the six marked values.

\begin{table}[ht]
\centering
\caption{The six marked values.
The multiplicities and canonical orders refer to the components.
For the local monodromy $T$ on first homology, the rank column gives the rank of $T-I$.}\label{tab:marked-fibers}
\small
\begin{tabular}{@{}llllll@{}}
\toprule
Value & Fiber support & Mult. & Rank & Orders & $\nu_b$ \\
\midrule
$0$ & irreducible normal crossings & $1$ & $1$ & $0$ & $0$ \\
$1$ & irreducible normal crossings & $1$ & $1$ & $0$ & $0$ \\
$\infty$ & irreducible normal crossings & $1$ & $2$ & $0$ & $0$ \\
$2$ & $S_{2,0}\cup S_{2,1}$ & $1,n$ & $0$ & $1,n-1$ & $1-1/n$ \\
$3$ & smooth torus & $r$ & $0$ & $r-1$ & $1-1/r$ \\
$4$ & smooth torus & $s$ & $0$ & $s-1$ & $1-1/s$ \\
\bottomrule
\end{tabular}
\end{table}

Gluing all the proper models on their punctured disks gives a proper map $f\colon X\to\PP^1$ from a smooth compact connected threefold.
Separation and properness are local on the base here.
By the strata computations and additivity of Euler numbers, $e(X)=2$.
On the unmodified open family, the canonical generator $dt\wedge du_1\wedge du_2$ is single-valued.
Let $S_3$ and $S_4$ denote the reduced supports of the fibers over $3$ and $4$, respectively.
The orders just computed, allowing for the double pole of $dt$ at infinity, give
\begin{equation}\label{eq:rational-canonical}
K_X\simeq f^*\cO(-2)\otimes
\cO_X\left(S_{2,0}+(n-1)S_{2,1}+(r-1)S_3+(s-1)S_4\right).
\end{equation}

Since the effective divisor contains no full fiber, \cref{lem:unique} identifies $M$ with $\cO(-2)$.
By \cref{thm:kodaira-dimension}, the three marked points $2,3,4$ contribute $\lfloor m(1-1/j)\rfloor=m-\lceil m/j\rceil$ for $j=n,r,s$, respectively.
This gives \eqref{eq:intro-nrs} and the Kodaira dimension in \cref{thm:rational}.
Every nonzero section of $K_X^{\otimes m}$ with $m\ge1$ vanishes to order at least $\lceil m/n\rceil$ on $S_{2,0}$.
Hence $K_X$ has infinite order.
\section{Integral homology of the varying family}\label{sec:homology}
We compute the fundamental group and integral homology of the fibrations constructed in \cref{sec:rational}, then complete the proof of \cref{thm:rational}.
The local monodromies are also unipotent in the examples with cyclic second homology in a preprint contributed by Alderliefste \cite[Definition~23.5, p.~753, with the data of Definition~15.1, pp.~356--357]{Hex163}.

\subsection{The fundamental group and the open bundle}

We compute $\pi_1(X)$ by killing the meridians in the fundamental group of the open bundle.
Homology in this section has integral coefficients.
Let $U$ be the original torus family over $B^\circ=\PP^1\setminus\{0,1,\infty,2,3,4\}$, and let $\Lambda$ be its marked lattice at a base point.
Write $c_0,c_1,c_\infty,c_2,c_3,c_4$ for peripheral loops lifted by the zero section.
Choose paths to $2,3,4$ from a common base point in $t>1$ so the periods there are those in \cref{sec:rational}.
Small detours past the regular values have no monodromy.
Take the paths in a peripheral system on the punctured sphere so the product in the order of this system is one.

The section splits the homotopy sequence, so $\pi_1(U)$ is the semidirect product of $\Lambda$ by the punctured-sphere group.
The meridians of the deleted components, up to conjugacy, are
\begin{equation}\label{eq:meridians}
c_0,\quad c_1,\quad c_\infty,\quad
c_2,\quad n c_2+y_1,\quad r c_3+R y_2,\quad s c_4+S y_2.
\end{equation}

Sums denote products of commuting elements.
For \eqref{eq:toric-charts}, use the origin vertex with $z_j=1$ on the punctured disk.
For $c_2$ in \eqref{eq:hopf-chart}, use the chart at $l=0$ with $A=1$ and $z=0$.
For $n c_2+y_1$, choose $z$ off the lattice and keep $A^n/u$ and $z$ fixed while $A$ turns once.
At $3$ and $4$, fix $\xi$ in \eqref{eq:multiple-gluing} and turn $v$ once.

Killing $c_0,c_1,c_\infty$ kills $x_1,x_2$ by monodromy.
Killing $c_2$ and $n c_2+y_1$ kills $y_1$.
Now, $c_3 c_4=1$ and these elements commute with $y_2$.
The two remaining relations have determinant of absolute value $sR+rS=1$.
By transversality and van Kampen, this gives $\pi_1(X)=1$.
The meridians form a basis of the abelianization of $\pi_1(U)$.
Indeed, the coinvariants and the section show that this abelianization is free of rank $2+5=7$.

Let $S'\subset X$ be the union of the six marked fibers, so that $U=X\setminus S'$, and let $Z'$ be its singular locus.
The set $Z'$ consists of the crossing loci, including self-intersections and triple points, and has real dimension at most two.
The pair $(X,U)$ gives the exact sequence
\[
 H_3(X,U)\longrightarrow H_2(U)\longrightarrow H_2(X)\longrightarrow H_2(X,U)\longrightarrow H_1(U).
\]
By duality \cite[Theorem~3.44]{Ha02}, $H_i(X,X\setminus Z')\cong H^{6-i}(Z')=0$ for $i\le3$.
Hence $H_i(X\setminus Z',U)\to H_i(X,U)$ is an isomorphism for $i=2$ and onto for $i=3$.
The set $S'\setminus Z'$ is a closed submanifold of $X\setminus Z'$, whose components are the smooth strata of the seven components.
By excision and the Thom isomorphism, as in the proof of \cref{lem:second-homology}, $H_2(X\setminus Z',U)$ is free on the seven normal disks.
In the same way, $H_3(X\setminus Z',U)$ is generated by the normal disk bundles over loops in the smooth strata.
The boundaries of the normal disks are the meridians, a basis of $H_1(U)$, so the last map of the sequence is injective.
Therefore $H_2(X)$ is the quotient of $H_2(U)$ by the classes of the \emph{boundary tori}, the normal circle bundles over loops in the smooth strata.

\subsection{The second homology}

We first present the quotient of $H_2(U)$ by the boundary tori at $0,1,\infty$.
We need two general tools.

\emph{Torus classes.}
Let $\mathcal M$ be a connected aspherical complex, and let $g,\sigma\in\pi_1(\mathcal M)$ commute.
The homomorphism $\Z^2\to\pi_1(\mathcal M)$ with $(1,0)\mapsto g$ and $(0,1)\mapsto\sigma$ is induced by a map of the two-torus to $\mathcal M$, unique up to homotopy \cite[Proposition~1B.9]{Ha02}.
We write $\vartheta(g,\sigma)\in H_2(\mathcal M,\Z)$ for the image of the fundamental class of the torus.
A change of the base point or of the path to it conjugates $g$ and $\sigma$ by one element and does not change $\vartheta(g,\sigma)$.
Write $C(g)$ for the centralizer of $g$.

\begin{lemma}\label{lem:torus-classes}
Let $\mathcal M$ be a connected aspherical complex and let $g\in\pi_1(\mathcal M)$.
The map $C(g)\to H_2(\mathcal M,\Z)$, $\sigma\mapsto\vartheta(g,\sigma)$, is a homomorphism that vanishes on $g$, and $\vartheta(\sigma,g)=-\vartheta(g,\sigma)$.
\end{lemma}

\begin{proof}
The map $\Z\times C(g)\to\pi_1(\mathcal M)$, $(k,\sigma)\mapsto g^k\sigma$, is a homomorphism.
Let $\mathbf 1$ be the generator of $H_1(\Z,\Z)$.
The map $\Z^2\to\Z\times C(g)$ with $(1,0)\mapsto(1,1)$ and $(0,1)\mapsto(0,\sigma)$ sends the fundamental class to the cross product $\mathbf 1\times[\sigma]$, where $[\sigma]\in H_1(C(g),\Z)$.
Hence $\vartheta(g,\sigma)$ is the image of $\mathbf 1\times[\sigma]$.
The cross product is bilinear \cite[Theorem~3B.6]{Ha02} and $[\sigma\sigma']=[\sigma]+[\sigma']$, which proves additivity.
For $\sigma=g$, the homomorphism $\Z^2\to\pi_1(\mathcal M)$ factors through $\Z$, and $H_2(\Z,\Z)=0$.
Exchanging the two factors of the torus reverses its orientation, which gives the last formula.
\end{proof}

\emph{A punctured sphere with coefficients.}
Let $\Sigma'=\{b_1,\dots,b_\varrho\}\subset\PP^1$ be a finite nonempty set, with peripheral loops $c_i$ about $b_i$ in $\PP^1\setminus\Sigma'$ such that $c_1c_2\cdots c_\varrho=1$.
Let $\Lambda'$ be a free abelian group of finite rank with an action of $\pi_1(\PP^1\setminus\Sigma')$, and let $T_i$ be the action of $c_i$.
Put $K_i=\ker(T_i-I)$ and $K'=\bigcap_iK_i$.
The closed disks about the points of $\Sigma'$ and arcs from the base point to them cut the sphere into one disk.
Hence $\PP^1\setminus\Sigma'$ retracts onto a complex with one vertex, one edge for each loop $c_i$, and one two-cell attached along $c_1c_2\cdots c_\varrho$.
Its chain complex with coefficients in $\Lambda'$ is
\begin{equation}\label{eq:sphere-complex}
 \Lambda'\xrightarrow{\;\partial_2\;}\Lambda'^{\varrho}\xrightarrow{\;\partial_1\;}\Lambda',\qquad
 \partial_1(a_1,\dots,a_\varrho)=\sum_i(T_i^{-1}-I)a_i,\qquad
 \partial_2\lambda=\bigl((T_1\cdots T_{i-1})^{-1}\lambda\bigr)_i .
\end{equation}
Indeed, the lift of the edge of $c_i$ to the universal cover runs from the base vertex to its translate by $c_i$.
The boundary of the lifted two-cell runs through the translates of the lifted edges of $c_1,\dots,c_\varrho$ by $1$, $c_1$, $c_1c_2$ and so on.
With the inverse convention for the action, every $T_i$ is replaced by $T_i^{-1}$, and the arguments below do not change.
The group $H_1(\PP^1\setminus\Sigma',\Lambda')$ is $\ker\partial_1/\operatorname{im}\partial_2$.
We write $ae_i$ for the tuple with entry $a$ at $b_i$ and zero elsewhere.

\begin{lemma}\label{lem:sphere-complex}
With this notation, the following hold.
\begin{enumerate}
\item\label{it:sphere-torsion-free} The map $\partial_2$ is injective, and $H_1(\PP^1\setminus\Sigma',\Lambda')$ is torsion-free.
\item\label{it:sphere-cycles} Every tuple in $\bigoplus_iK_i$ is a cycle, and the map $\bigoplus_iK_i\to H_1(\PP^1\setminus\Sigma',\Lambda')$ has kernel the diagonal image $\Delta K'$ of $K'$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:sphere-torsion-free} The first entry of $\partial_2\lambda$ is $\lambda$.
Hence $\partial_2$ is injective, and $\Lambda'^\varrho$ is the direct sum of $\operatorname{im}\partial_2$ and the subgroup $\Lambda''$ of tuples with first entry zero.
Since $\operatorname{im}\partial_2\subset\ker\partial_1$, the homology group is isomorphic to $\ker\partial_1\cap\Lambda''$, which is torsion-free.

\ref{it:sphere-cycles} If $T_ia_i=a_i$, then $T_i^{-1}a_i=a_i$, so the tuple is a cycle.
Suppose that $\partial_2\lambda$ lies in $\bigoplus_iK_i$.
The first entry gives $\lambda\in K_1$.
If $\lambda\in K_1\cap\dots\cap K_{i-1}$, then the entry at $b_i$ is $(T_1\cdots T_{i-1})^{-1}\lambda=\lambda$, so $\lambda\in K_i$.
By induction, $\lambda\in K'$ and $\partial_2\lambda$ is the diagonal tuple of $\lambda$.
Conversely, the diagonal tuple of $\lambda\in K'$ is $\partial_2\lambda$.
\end{proof}

\emph{The open bundle.}
We return to $U\to B^\circ$, with $\Sigma'=\{0,1,\infty,2,3,4\}$ and $\Lambda'=\Lambda$.
The space $U$ is a bundle with aspherical fiber over an aspherical base, so it is aspherical.
For commuting $a,a'\in\Lambda$, put $\langle a,a'\rangle=\vartheta(a,a')$.
This is the image of $a\wedge a'$ under $\bigwedge^2\Lambda=H_2(F)\to H_2(U)$, so the pairing is alternating and bilinear.
For a period $a$ fixed by the monodromy $T_b$ at $b$, the elements $a$ and $c_b$ commute, and we put $\psi_b(a)=\vartheta(a,c_b)$.
By \cref{lem:torus-classes}, $\psi_b$ is a homomorphism on $\Lambda^{T_b}=\ker(T_b-I)$.
The homology spectral sequence of $U\to B^\circ$ has second page $H_p(B^\circ,H_q(F))$, which vanishes for $p\ge2$ since the base retracts onto a graph.
Hence there are no differentials, and in total degree two it gives
\begin{equation}\label{eq:open-spectral}
0\longrightarrow(\textstyle\bigwedge^2\Lambda)_{\pi_1(B^\circ)}
\longrightarrow H_2(U)\xrightarrow{\;\varpi\;}H_1(B^\circ,\Lambda)\longrightarrow0.
\end{equation}
The first map is induced by the inclusion of a fiber.
The spectral sequence is natural for the restriction of $U$ to the loop $c_b$.
Over a circle, the torus of a fixed period $a$ and the loop meets a fiber in the loop $a$.
Hence
\begin{equation}\label{eq:psi-edge}
 \varpi(\psi_b(a))=\pm[ae_b]\qquad(a\in\Lambda^{T_b}),
\end{equation}
with a sign that does not depend on $a$ and $b$.

The coinvariants are freely generated by
\begin{equation*}
\langle x_i,y_i\rangle\quad (i=1,2),\qquad C=\langle y_1,y_2\rangle.
\end{equation*}
Indeed, the group $\pi_1(B^\circ)$ acts through $T_0$ and $T_1$.
The map $\bigwedge^2T_0-I$ sends $x_2\wedge y_1$ to $x_2\wedge x_1$ and $y_1\wedge y_2$ to $x_1\wedge y_2$, and vanishes on the other four products of basis vectors.
The map $\bigwedge^2T_1-I$ sends $x_1\wedge y_2$ to $x_1\wedge x_2$ and $y_1\wedge y_2$ to $y_1\wedge x_2$, and vanishes on the other four.
Hence the monodromy differences span the subgroup generated by $x_1\wedge x_2$, $x_1\wedge y_2$ and $x_2\wedge y_1$.

\begin{lemma}\label{lem:open-presentation}
The group $H_2(U)$ is generated by the three classes $\langle x_1,y_1\rangle$, $\langle x_2,y_2\rangle$, $C$ and by the classes $\psi_b(a)$ with $b\in\Sigma'$ and $a\in\Lambda^{T_b}$.
The relations among these generators are generated by the linearity of each $\psi_b$ and by
\begin{equation}\label{eq:sweep}
 \sum_{b\in\Sigma'}\psi_b(x_i)=0\qquad(i=1,2).
\end{equation}
\end{lemma}

\begin{proof}
We compute $H_1(B^\circ,\Lambda)$ with \eqref{eq:sphere-complex} and lift the result through \eqref{eq:open-spectral}.
The maps $T_0$ and $T_1$ commute, $T_2=T_3=T_4=I$, and $T_\infty=(T_0T_1)^{-1}$.
For $a\in\Lambda$, write $\mathsf y_1(a)$ and $\mathsf y_2(a)$ for its coefficients on $y_1$ and $y_2$.
Every product of the maps $T_b$ and their inverses changes only the coefficients on $x_1$ and $x_2$.
The fixed groups are $\Lambda^{T_0}=\ker\mathsf y_1$, $\Lambda^{T_1}=\ker\mathsf y_2$ and $\Lambda^{T_\infty}=\Z x_1+\Z x_2$, and $\Lambda^{T_b}=\Lambda$ for $b=2,3,4$.
Their intersection is $\Z x_1+\Z x_2$.

\emph{Reduction of the cycles.}
Let $(a_b)$ be a cycle.
Since $(T_0^{-1}-I)a=-\mathsf y_1(a)x_1$, $(T_1^{-1}-I)a=-\mathsf y_2(a)x_2$ and $(T_\infty^{-1}-I)a=\mathsf y_1(a)x_1+\mathsf y_2(a)x_2$, the cycle condition is
\[
 \mathsf y_1(a_0)=\mathsf y_1(a_\infty),\qquad\mathsf y_2(a_1)=\mathsf y_2(a_\infty).
\]
Put $\lambda=\mathsf y_1(a_\infty)y_1+\mathsf y_2(a_\infty)y_2$.
Every entry of $\partial_2\lambda$ has the same coefficients on $y_1$ and $y_2$ as $\lambda$.
Hence the cycle $(a_b)-\partial_2\lambda$ has entry at $\infty$ in $\Z x_1+\Z x_2$.
By the cycle condition, its entries at $0$ and $1$ lie in $\Lambda^{T_0}$ and $\Lambda^{T_1}$.
Thus every class in $H_1(B^\circ,\Lambda)$ is represented by a tuple in $\bigoplus_b\Lambda^{T_b}$.
By \cref{lem:sphere-complex}\ref{it:sphere-cycles}, such a tuple is a boundary if and only if it is the diagonal tuple of some $\lambda\in\Z x_1+\Z x_2$.

\emph{Generators.}
By \eqref{eq:psi-edge} and the reduction, the classes $\varpi(\psi_b(a))$ generate $H_1(B^\circ,\Lambda)$.
With the three generators of the coinvariants, the classes $\psi_b(a)$ generate $H_2(U)$ by \eqref{eq:open-spectral}.

\emph{The relation \eqref{eq:sweep}.}
The period $x_i$ is fixed by all monodromies and commutes with $\Lambda$, so it is central in $\pi_1(U)$.
By \cref{lem:torus-classes}, $\sigma\mapsto\vartheta(x_i,\sigma)$ is a homomorphism on $\pi_1(U)$.
The loops $c_b$ are lifted by the zero section, so their product in the order of the peripheral system is one.
Hence $\sum_b\vartheta(x_i,c_b)=0$, which is \eqref{eq:sweep}.

\emph{Completeness.}
Suppose that a sum of a class $\phi$ in the coinvariants and of classes $\psi_b(a_b)$, with $a_b\in\Lambda^{T_b}$, is zero in $H_2(U)$.
Applying $\varpi$ shows that the tuple $(a_b)$ is a boundary.
By the reduction, it is the diagonal tuple of some $\lambda=k_1x_1+k_2x_2$.
By \eqref{eq:sweep} and linearity, $\sum_b\psi_b(\lambda)=0$.
Hence $\phi=0$, because the first map of \eqref{eq:open-spectral} is injective.
Thus the relation is a combination of the relations \eqref{eq:sweep}.
\end{proof}

\emph{The boundary tori at the unipotent values.}
Let $b\in\{0,1,\infty\}$, and let $M_b\subset U$ be the boundary of a tube about the fiber over $b$.
Its fundamental group is generated by $\Lambda$ and $c_b$, and an element $a\,c_b^{\,l}$ with $a\in\Lambda$ commutes with $c_b$ if and only if $T_ba=a$.
The meridian of the fiber over $b$ is $c_b$, by the choice in \eqref{eq:meridians}.
The boundary torus over a loop in the smooth stratum is $\vartheta(c_b,a\,c_b^{\,l})$ for a lift $a\,c_b^{\,l}$ of the loop to the normal circle bundle.
By \cref{lem:torus-classes}, this class is $\vartheta(c_b,a)=-\psi_b(a)$.
We claim that the periods $a$ of these lifts generate $\Lambda^{T_b}$.
Then the boundary tori at $b$ generate exactly $\psi_b(\Lambda^{T_b})$.
The smooth stratum is the orbit of the origin vertex modulo the residual action.
In the chart of a simplex with vertex $v_0=0$, it is the set $w_0=0$ with the other $w_i$ nonzero.
There, $z_j=\prod_{i\ne0}w_i^{(v_i)_j}$ and $u=w_0\prod_{i\ne0}w_i$.
A circle in the stratum on which one $z_j$ with $j\le d_{\mathrm{tor}}$ turns once lifts to a nearby fiber with $u$ fixed, by adjusting $w_0$.
The lift is the coordinate circle of $z_j$, whose class is the period $x_j$ in the order of coordinates used at $b$.
At $\infty$, these two circles generate the first homology of the stratum $(\C^*)^2$, and they give $x_1,x_2$, a basis of $\Lambda^{T_\infty}$.
At $0$ and $1$, the stratum is $(\C^*)^2$ modulo the nondegenerating period.
There, the circle of the remaining coordinate lifts with $u$ and all $w_i$ fixed, and its class is the other one of $x_1,x_2$.
Its first homology is generated by the two coordinate circles and by a path from a point to its translate.
The translation extends holomorphically over the disk as the translation by that period, $y_2$ at $0$ and $y_1$ at $1$.
Hence the path lifts to a path in a nearby fiber from a point to its translate by the period, up to multiples of $x_1$ and $x_2$.
Together with $x_1,x_2$, the period generates $\Lambda^{T_b}$.
This proves the claim.

By \cref{lem:open-presentation}, the quotient of $H_2(U)$ by the boundary tori at $0,1,\infty$ has the following presentation.
The generators are the three fiber generators and the twelve values of the linear maps $\psi_b\colon\Lambda\to H_2(U)$ at $b=2,3,4$ on the basis of $\Lambda$.
The relations are generated by
\begin{equation}\label{eq:period-relations}
\psi_2(x_i)+\psi_3(x_i)+\psi_4(x_i)=0\qquad(i=1,2).
\end{equation}

At the remaining values $b=2,3,4$, there is no monodromy, so $\Lambda$ and $c_b$ generate an abelian subgroup $\Lambda\oplus\Z c_b$ of $\pi_1(U)$.
By \cref{lem:torus-classes}, $\vartheta$ is bilinear and alternating on this subgroup.
Thus, for $a,a'\in\Lambda$ and integers $k,l$,
\[
 \vartheta(a+kc_b,\,a'+lc_b)=\langle a,a'\rangle+l\psi_b(a)-k\psi_b(a') .
\]
As at the unipotent values, the boundary tori of a component with meridian $\mu$ are the classes $\vartheta(\mu,\sigma)$, where $\sigma$ runs over lifts of generators of the first homology of its smooth stratum.
At $2$, the relations are
\begin{equation}\label{eq:hopf-relations}
\psi_2(y_1)=\psi_2(y_2)=0,\qquad
n\psi_2(a)+\langle a,y_1\rangle=0\quad(a\in\Lambda).
\end{equation}

Indeed, the component $S_{2,0}$ has meridian $c_2$.
Its smooth stratum is the quotient of $\C^*\times\C$, with coordinates $(A,B)$, by the contraction defining the Hopf surface in \cref{sec:rational}.
The first homology of the stratum is generated by the circle in $A$ and by a path from a point to its image under the contraction.
By \eqref{eq:hopf-chart} and \eqref{eq:hopf-action}, these lift to a nearby fiber with $u$ fixed.
The circle in $A$ lifts to the loop on which $w$ increases by one, which is $y_1$.
The path lifts to a path from a point to its translate by $y_2$, the element with $k=1$ and $m=0$.
Hence the boundary tori of $S_{2,0}$ are $\vartheta(c_2,y_1)=-\psi_2(y_1)$ and $\vartheta(c_2,y_2)=-\psi_2(y_2)$.

The component $S_{2,1}$ has meridian $\mu=nc_2+y_1$.
On its smooth stratum, use the coordinates $z$ and $\rho=A^n/u=B_l/(z-\zeta_l(u))$.
The stratum is a bundle over the elliptic curve $\C/\{\zeta_m(0)\}$ with one point deleted, with fiber the quotient of $\C^*$ by $\rho\mapsto q^n\rho$.
The base retracts onto a graph, so the first homology of the stratum is generated by lifts of the two base loops and by two loops in the fiber.
The base loops lift to paths in $(\rho,z)$ whose endpoints differ by the action of the elements with $k=0$ and $m=(1,0),(0,1)$.
At fixed small $u$, they lift to paths in $(A,z)$ from a point to its translates by $x_1$ and $x_2$, after a small deformation of the endpoints.
The first fiber loop is a path from a point to its image under $\rho\mapsto q^n\rho$, which lifts to a path to the translate by $y_2$.
The second is the circle in $\rho$, which lifts with $A$ and $z$ fixed and $u$ turning once negatively, that is, to $-c_2$.
Hence the boundary tori of $S_{2,1}$ are generated by $\vartheta(\mu,a)$ for $a\in\{x_1,x_2,y_2\}$ and by $\vartheta(\mu,-c_2)$.
By the exterior product rule,
\[
 \vartheta(nc_2+y_1,a)=-n\psi_2(a)-\langle a,y_1\rangle,\qquad
 \vartheta(nc_2+y_1,-c_2)=-\psi_2(y_1).
\]
With $\psi_2(y_1)=0$, the first formula also gives zero for $a=y_1$.
This proves \eqref{eq:hopf-relations}.

For $(b,j,d)=(3,r,R),(4,s,S)$, the relations are
\begin{equation}\label{eq:multiple-relations}
j\psi_b(a)+d\langle a,y_2\rangle=0\quad(a\in\Lambda),\qquad \psi_b(y_2)=0.
\end{equation}
Indeed, the support is the quotient of the torus $\C^2/\Lambda$ by the translation by $-dy_2/j$, and its meridian is $\mu=jc_b+dy_2$.
Its first homology is generated by the periods $a\in\Lambda$ and by a path from a point to its translate by $-dy_2/j$.
A period lifts with $v$ fixed to the loop $a$ in a nearby fiber, by \eqref{eq:multiple-gluing}.
To lift the path, increase the argument of $v$ by $2\pi/j$ and move $\xi$ by $-d y_2/j$.
Then $u$ turns once and $\xi'$ in \eqref{eq:multiple-gluing} returns to its value, so the lift is $c_b$.
By the exterior product rule,
\[
 \vartheta(jc_b+dy_2,a)=-j\psi_b(a)-d\langle a,y_2\rangle,\qquad
 \vartheta(jc_b+dy_2,c_b)=d\,\psi_b(y_2).
\]
For $a=y_2$, the first class is $-j\psi_b(y_2)$.
Since $\gcd(j,d)=1$, the relations $j\psi_b(y_2)=0$ and $d\psi_b(y_2)=0$ together are equivalent to $\psi_b(y_2)=0$.
For $j=1$, the path is a period, and the relations are the same.

\emph{The quotient.}
In the coinvariants, $\langle x_1,y_2\rangle=\langle x_2,y_1\rangle=0$.
Thus $H_2(X)$ is generated by the three fiber generators and the twelve classes $\psi_b(a)$.
The relations are \eqref{eq:period-relations}, \eqref{eq:hopf-relations} and \eqref{eq:multiple-relations}, which we sort by the period $a$.
For $a=y_2$, they read $\psi_2(y_2)=\psi_3(y_2)=\psi_4(y_2)=0$ and $C=n\psi_2(y_2)=0$.
For $a=y_1$, they read $\psi_2(y_1)=0$, $r\psi_3(y_1)=-RC=0$ and $s\psi_4(y_1)=-SC=0$.
These generators contribute $\Z/r\oplus\Z/s$.
For $a=x_1$, they read
\[
 \langle x_1,y_1\rangle=-n\psi_2(x_1),\qquad r\psi_3(x_1)=0,\qquad s\psi_4(x_1)=0,\qquad\psi_2(x_1)=-\psi_3(x_1)-\psi_4(x_1).
\]
The first and the last eliminate $\langle x_1,y_1\rangle$ and $\psi_2(x_1)$, which leaves another copy of $\Z/r\oplus\Z/s$.
For $a=x_2$, they read
\begin{gather*}
 n\psi_2(x_2)=0,\qquad\psi_2(x_2)+\psi_3(x_2)+\psi_4(x_2)=0,\\
 r\psi_3(x_2)+R\langle x_2,y_2\rangle=0,\qquad s\psi_4(x_2)+S\langle x_2,y_2\rangle=0.
\end{gather*}
Put $\pi_3=\psi_3(x_2)$, $\pi_4=\psi_4(x_2)$ and $\pi_0=\langle x_2,y_2\rangle$.
After elimination of $\psi_2(x_2)$, the group is generated by $\pi_0,\pi_3,\pi_4$ with the relations $n(\pi_3+\pi_4)=0$, $r\pi_3+R\pi_0=0$ and $s\pi_4+S\pi_0=0$.
The matrix of these relations has determinant $-n(Rs+rS)=-n$.
Its minors $rS$ and $Rs$ of the last two relations are coprime, because $sR+rS=1$.
Hence the group is cyclic of order $n$.
No relation involves generators of two of the four groups.
Since $r$ and $s$ are coprime, this proves $H_2(X,\Z)\cong\Z/n\oplus(\Z/(rs))^2$.

\subsection{Consequences}

By Poincar\'e duality, the Euler number two gives $b_3=0$.
Integral duality and the universal coefficient theorem give $H_3(X,\Z)\cong\Z/n\oplus(\Z/(rs))^2$ and zero in degrees four and five.
If $n=r=s=1$, the integral homology is that of $S^6$, and $w_2=0$ by the universal coefficient theorem.
Wall's classification \cite[hypothesis (H), p.~355, and Theorems~3 and~5, pp.~358 and~361]{Wa66} identifies the oriented diffeomorphism type with $S^6$.
Indeed, both manifolds are simply connected and spin with torsion-free homology.
Their second and third cohomology groups vanish.
Hence the form and homomorphism on the second cohomology vanish.

Every divisor is vertical, since a horizontal one would give a curve on very general smooth tori.
By \cref{lem:floor} with $m=1$ applied to each polar divisor, every meromorphic function descends to $\PP^1$.
Thus $f$ is the algebraic reduction.

Finally, we show that each bimeromorphism class contains at most countably many of the threefolds $X_\theta$, for fixed $n,r,s$.
Write $f_\theta\colon X_\theta\to\PP^1$ for the fibration with parameter $\theta$ and $Z_\theta(t)$ for the period matrix \eqref{eq:marked-periods}.
Let $\Phi\colon X_\theta\dashrightarrow X_{\theta'}$ be a bimeromorphic map.

\emph{Step 1: the base.}
The map $\Phi$ induces an isomorphism of the fields of meromorphic functions.
Both fields are the pullbacks of the field of rational functions on $\PP^1$, since $f_\theta$ and $f_{\theta'}$ are algebraic reductions.
Hence there is a M\"obius transformation $\gamma$ with $f_{\theta'}\circ\Phi=\gamma\circ f_\theta$ where $\Phi$ is defined.

\emph{Step 2: the fibers.}
Let $I\subset X_\theta$ and $J'\subset X_{\theta'}$ be the indeterminacy sets of $\Phi$ and $\Phi^{-1}$.
They are analytic of codimension at least two.
A curve in $I$ lies in one fiber or meets every fiber in a finite set, so $I$ meets all but finitely many fibers in finite sets.
Let $\Gamma_\Phi\subset X_\theta\times X_{\theta'}$ be the graph of $\Phi$, an irreducible analytic set of dimension three.
Let $I''\subset X_\theta$ be the image of $\Gamma_\Phi\cap(X_\theta\times J')$ under the first projection.
It is analytic by the proper mapping theorem \cite[Chapter~II, Theorem~8.8]{De12}, and its dimension is at most two.
Hence $I''$ contains only finitely many fibers.
Off $I\cup I''$, the map $\Phi$ is holomorphic with values outside $J'$, and $\Phi^{-1}\circ\Phi$ is the identity.
Define $J''\subset X_{\theta'}$ in the same way for $\Phi^{-1}$, with $I$ in place of $J'$.
Let $\mathcal T\subset\PP^1$ be the finite set of all $t$ with one of the following properties.
The value $t$ or $\gamma(t)$ is one of the six marked values.
The fiber over $t$ meets $I$ in an infinite set or lies in $I''$.
The fiber over $\gamma(t)$ meets $J'$ in an infinite set or lies in $J''$.
For $t\notin\mathcal T$, let $F_t$ and $F'_{\gamma(t)}$ be the fibers, which are tori.
The map $\Phi$ is holomorphic on $F_t\setminus I$, with values in $F'_{\gamma(t)}$.
Near a point of the finite set $F_t\cap I$, it lifts to the universal cover $\C^2$ of the torus on a punctured ball, which is simply connected.
By Hartogs' theorem, the lift extends over the point.
Hence $\Phi$ extends to a holomorphic map $\Phi_t\colon F_t\to F'_{\gamma(t)}$, and $\Phi^{-1}$ extends to a holomorphic map in the other direction.
The two compositions are the identity on the dense open subsets $F_t\setminus(I\cup I'')$ and $F'_{\gamma(t)}\setminus(J'\cup J'')$, hence everywhere.
Thus $\Phi_t$ is an isomorphism.

\emph{Step 3: the monodromy.}
Let $t_0\notin\mathcal T$.
Represent a basis of $H_1(F_{t_0},\Z)$ by loops in $F_{t_0}\setminus I$.
Since $I$ is closed, these loops move to loops in $F_t\setminus I$ for $t$ near $t_0$, and $\Phi$ is continuous there.
Hence the isomorphisms $\Phi_{t*}$ on first homology commute with the transport along paths in $\PP^1\setminus\mathcal T$.
The local monodromy of $f_\theta$ about a point $t$ is therefore conjugate to that of $f_{\theta'}$ about $\gamma(t)$.
For both families, the local monodromy $T$ is nontrivial exactly at $0,1,\infty$, and $T-I$ has rank one at $0,1$ and rank two at $\infty$.
Hence $\gamma(\infty)=\infty$ and $\gamma$ maps $\{0,1\}$ to itself, so $\gamma$ is the identity or $t\mapsto1-t$.

\emph{Step 4: counting.}
Fix $\theta$, and fix a countable dense subset $\mathcal Q$ of $\C\setminus\{0,1\}$.
For each point of $\mathcal Q$ and of its image under $t\mapsto1-t$, fix branches of the logarithms in \eqref{eq:marked-periods}.
Given $\Phi$ as above, choose $t_0\in\mathcal Q\setminus\mathcal T$.
The fibers are $F_{t_0}=\C^2/\Lambda_{t_0}$ and $F'_{\gamma(t_0)}=\C^2/\Lambda'_{\gamma(t_0)}$, with period matrices $(I,Z_\theta(t_0))$ and $(I,Z_{\theta'}(\gamma(t_0)))$.
After a translation, the isomorphism $\Phi_{t_0}$ is induced by a complex linear map $\mathsf A$ that maps the first lattice onto the second.
In the marked bases, this means
\[
 \mathsf A\,(I,Z_\theta(t_0))=(I,Z_{\theta'}(\gamma(t_0)))\,\mathsf G
\]
for an invertible integral matrix $\mathsf G$ of size four.
Write $(I,Z_\theta(t_0))\mathsf G^{-1}=(\mathsf M_1,\mathsf M_2)$ with blocks of size two.
Then $\mathsf A\mathsf M_1=I$ and $Z_{\theta'}(\gamma(t_0))=\mathsf A\mathsf M_2=\mathsf M_1^{-1}\mathsf M_2$.
Thus $t_0$, $\gamma$ and $\mathsf G$ determine the matrix $Z_{\theta'}(\gamma(t_0))$.
Its lower left entry is $\sqrt2-i\theta'$ by \eqref{eq:marked-periods}, so they determine $\theta'$.
There are countably many triples $(t_0,\gamma,\mathsf G)$.
Each bimeromorphism class thus contains at most countably many parameters, and the interval $1<\theta<2$ is uncountable.
This proves \cref{thm:rational,prop:rational-fibers}.
\section{The Euler number and the reducible support}\label{sec:supports}

This section and the next prove the following bound, which gives \cref{thm:integral}.

\begin{theorem}\label{thm:product}
Let $f\colon X\to\PP^1$ be a fibration of a threefold by complex two-tori over the regular values.
Suppose that
\[
 H_1(X,\Z)=0,\qquad b_2(X)=0,\qquad e(X)>0 .
\]
Let $h=|H_2(X,\Z)|$ and let $\mathfrak m$ be the product of the multiplicities of all multiple fibers with irreducible support.
Write $\omega_{X/\PP^1}$ for the relative canonical bundle.
If some fiber has reducible support, then exactly one does, and
\[
 \ell=\deg f_*\omega_{X/\PP^1}\le0,\qquad
 \frac{\mathfrak m}{\gcd(\mathfrak m,h)}\in\{1,2,3\}.
\]
\end{theorem}

The empty product is one.
Here, we show that a support of positive Euler number forces a two-dimensional space of invariant classes.

We work under the hypotheses of \cref{thm:product} and assume that at least one support is reducible.
The Betti numbers satisfy $b_0=b_6=1$, $b_1=b_5=0$ and $b_2=b_4=0$ by Poincar\'e duality \cite[Theorem~3.30]{Ha02}.
Hence $e(X)=2-b_3(X)$.
The intersection pairing on $H_3(X,\Q)$ is skew-symmetric and nondegenerate, so $b_3(X)$ is even.
Since $e(X)>0$, we get $e(X)=2$ and $b_3(X)=0$.
The group $H_2(X,\Z)$ is finite and $H_1(X,\Z)=0$.
Hence $H^2(X,\Z)=0$ by the universal coefficient theorem \cite[Theorem~3.2]{Ha02}.
These are the standing hypotheses of every lemma and proposition in this section and in \cref{sec:integers}, together with the notation that follows.

Choose a finite set $\Sigma\subset\PP^1$ containing all critical values and at least one regular value.
Write $B^\circ=\PP^1\setminus\Sigma$ and $U=f^{-1}(B^\circ)$, and choose based peripheral loops with product one.
For a smooth fiber $F$, put $\Lambda=H_1(F,\Z)$ and let $T_b$ be the monodromy of the loop about $b\in\Sigma$.
Set
\[
 N_b=T_b-I,\qquad r_b=\operatorname{rank}N_b,\qquad
 \mathcal D=\sum_{b\in\Sigma}N_b\Lambda,\qquad V=\Lambda/\mathcal D.
\]
Let $d_b$ be the number of components of the reduced support $S_b$.
A \emph{meridian} of a component of $f^{-1}(\Sigma)$ is the boundary circle of a small disk that meets the component transversely at one smooth point of $f^{-1}(\Sigma)$.
Since $H_1(X,\Z)=0$ and $b_2(X)=0$, the meridians, one for each component, form a basis of $H_1(U,\Z)$ \cite[proof of Lemma~3.5]{B1}.
In particular, $H_1(U,\Z)$ is free of rank $\sum_bd_b$.

The base $B^\circ$ retracts onto a graph with first Betti number $|\Sigma|-1$.
The homology spectral sequence of the bundle $U\to B^\circ$ has second page $H_p(B^\circ,H_q(F,\Z))$, which vanishes for $p\ge2$.
In total degree one, it gives the exact sequence
\[
 0\longrightarrow H_0(B^\circ,\Lambda)\longrightarrow H_1(U,\Z)
 \longrightarrow H_1(B^\circ,\Z)\longrightarrow0 .
\]
The group $H_0(B^\circ,\Lambda)$ is the quotient of $\Lambda$ by the subgroup generated by all $(T_\gamma-I)\Lambda$, where $T_\gamma$ is the monodromy of a loop $\gamma$.
The peripheral loops generate $\pi_1(B^\circ)$, and
\[
 T_\gamma T_{\gamma'}-I=(T_\gamma-I)T_{\gamma'}+(T_{\gamma'}-I),\qquad
 T_\gamma^{-1}-I=-(T_\gamma-I)T_\gamma^{-1}.
\]
Hence this subgroup is $\mathcal D$, and $H_0(B^\circ,\Lambda)=V$.
As a subgroup of the free group $H_1(U,\Z)$, the group $V$ is free, and its rank is
\[
 \sum_bd_b-(|\Sigma|-1)=1+\sum_b(d_b-1).
\]
Since $V=\Lambda/\mathcal D$ is torsion-free, $\mathcal D$ is primitive in $\Lambda$.
Its rank is $3-\sum_b(d_b-1)$, which is at most two because some support is reducible.
Every $T_b$ maps $\mathcal D$ into itself, since $N_bN_{b'}\Lambda\subset N_b\Lambda$, and it is the identity on $V$, since $N_b\Lambda\subset\mathcal D$.
The fiber $F$ is oriented and $T_b$ preserves the orientation, so $\det T_b=1$ on $\Lambda$.
Hence $T_b$ has determinant one on $\mathcal D$.

\subsection{The boundary of a fiber}\label{subsec:boundary}

We use the boundary of a neighborhood of $S_b$ to compute $b_1(S_b)$ and $e(S_b)$.
Let $Y_b$ be the inverse image of a sufficiently small closed disk about $b$.
Its boundary $\partial Y_b$ is the mapping torus of a diffeomorphism $\varphi_b$ of $F$ inducing $T_b$ on $\Lambda$.
The inclusions $S_b\hookrightarrow Y_b$ and $\partial Y_b\hookrightarrow Y_b\setminus S_b$ are homotopy equivalences.
For the second inclusion, lift the radial retraction of the punctured disk onto its boundary circle.
For the first inclusion, a compatible triangulation \cite[Theorem~2, p.~464]{Loj64} gives a simplicial neighborhood retracting to $S_b$.
It contains a smaller tube by properness.
We can shrink $Y_b$ into this neighborhood by lifting a radial contraction fixed near $b$, as in \cite[Section~2.3]{B1}.
Boundary calculations for particular torus fibrations appear in \cite[Proposition~4.1]{Vi26a} and \cite[Section~6]{Wang26}.
We use rational homology until \cref{sec:integers}, unless integral coefficients are written.

We identify $F$ with $\R^4/\Lambda$ and $H_i(F,\Z)$ with $\bigwedge^i\Lambda$.
Put
\[
 u_b=\dim\ker\bigl(\textstyle\bigwedge^2T_b-I\bigr)\otimes\Q .
\]

\begin{lemma}\label{lem:wang}
Let $b\in\Sigma$.
With the notation of \cref{sec:supports}, there is an exact sequence
\begin{equation}\label{eq:wang}
 0\longrightarrow \operatorname{coker}\bigl(\textstyle\bigwedge^2 T_b-I\bigr)
 \longrightarrow H_2(\partial Y_b,\Z)\xrightarrow{\;\partial_F\;}
 \ker N_b\longrightarrow0 ,
\end{equation}
and $b_1(\partial Y_b)=5-r_b$, $b_2(\partial Y_b)=4-r_b+u_b$.
Consider a map from a closed oriented surface to $\partial Y_b$ that is transverse to a fiber $F$ of $\partial Y_b$ over the circle.
Then $\partial_F$ sends its class to the class of the inverse image of $F$, up to a sign that does not depend on the map.
\end{lemma}

\begin{proof}
The mapping torus is obtained from $F\times[0,1]$ by gluing $(x,1)$ to $(\varphi_b(x),0)$.
The exact sequence of a mapping torus \cite[Example~2.48]{Ha02} reads
\[
 H_i(F,\Z)\xrightarrow{\;I-\varphi_{b*}\;}H_i(F,\Z)\longrightarrow H_i(\partial Y_b,\Z)
 \longrightarrow H_{i-1}(F,\Z)\xrightarrow{\;I-\varphi_{b*}\;}H_{i-1}(F,\Z).
\]
Since $F$ is aspherical, $\varphi_b$ is homotopic to the linear automorphism $T_b$ of $\R^4/\Lambda$ \cite[Proposition~1B.9]{Ha02}.
Hence $\varphi_{b*}$ is $\bigwedge^iT_b$ on $\bigwedge^i\Lambda$.
For $i=2$, this is \eqref{eq:wang}, and $\partial_F$ is the third map.
For $i=1$, the cokernel of $N_b$ has rank $4-r_b$ and the kernel of $I-\varphi_{b*}$ on $H_0(F,\Z)=\Z$ is $\Z$, so $b_1(\partial Y_b)=5-r_b$.
A linear map and its transpose have kernels of the same dimension, so the cokernel of $\bigwedge^2T_b-I$ has rank $u_b$.
The kernel of $N_b$ has rank $4-r_b$.
This gives $b_2(\partial Y_b)$.
In \cite[Example~2.48]{Ha02}, the third map is the composition
\[
 H_2(\partial Y_b,\Z)\longrightarrow H_2(\partial Y_b,F;\Z)\cong
 H_2(F\times[0,1],F\times\{0,1\};\Z)\cong H_1(F,\Z).
\]
The last isomorphism sends a relative cycle transverse to $F\times\{\frac12\}$ to its intersection with this slice, up to one sign.
This proves the last assertion.
\end{proof}

We call $\partial_F$ the \emph{cut} by a smooth fiber.

\begin{lemma}\label{lem:support-betti}
Let $b\in\Sigma$.
With the notation of \cref{sec:supports},
\begin{equation}\label{eq:support-betti}
 b_1(S_b)=5-r_b-d_b,\qquad e(S_b)=2d_b+u_b-2b_3(S_b).
\end{equation}
\end{lemma}

\begin{proof}
We compute the Betti numbers of $S_b$ from those of $\partial Y_b$.
Since $Y_b$ retracts onto $S_b$ and $\partial Y_b\hookrightarrow Y_b\setminus S_b$ is a homotopy equivalence, the pair $(Y_b,Y_b\setminus S_b)$ gives the exact sequence
\[
 H_2(Y_b,Y_b\setminus S_b)\longrightarrow H_1(\partial Y_b)\longrightarrow H_1(S_b)
 \longrightarrow H_1(Y_b,Y_b\setminus S_b).
\]
By excision and duality \cite[Theorem~3.44]{Ha02}, $H_i(Y_b,Y_b\setminus S_b)\cong H_i(X,X\setminus S_b)\cong H^{6-i}(S_b)$.
For $i=1$, this group is zero, since $S_b$ has real dimension four.
For $i=2$, it has a basis of transverse disks, one for each component of $S_b$, by the argument for the disk basis in \cite[proof of Lemma~3.5]{B1}.
In particular, $b_4(S_b)=d_b$.
The boundaries of these disks are the $d_b$ meridians.
They are independent in $H_1(U)$, hence in $H_1(\partial Y_b)$.
Thus $b_1(S_b)=b_1(\partial Y_b)-d_b=5-r_b-d_b$ by \cref{lem:wang}.

Put $Y'=X\setminus\operatorname{int}Y_b$.
Since $H_3(X)=H_2(X)=0$, the pair $(X,Y')$ gives $H_3(X,Y')\cong H_2(Y')$.
Excision gives $H_3(X,Y')\cong H_3(Y_b,\partial Y_b)$.
The compact manifold $Y_b$ is oriented with boundary $\partial Y_b$, so $H_3(Y_b,\partial Y_b)\cong H^3(Y_b)\cong H^3(S_b)$ by Lefschetz duality \cite[Theorem~3.43]{Ha02}.
Hence $b_2(Y')=b_3(S_b)$.
The Mayer--Vietoris sequence of $X=Y_b\cup Y'$ with $Y_b\cap Y'=\partial Y_b$ contains
\[
 H_3(X)\longrightarrow H_2(\partial Y_b)\longrightarrow H_2(Y_b)\oplus H_2(Y')\longrightarrow H_2(X).
\]
Both outer groups vanish, so $b_2(\partial Y_b)=b_2(S_b)+b_3(S_b)$.
With \cref{lem:wang}, we get $b_2(S_b)=4-r_b+u_b-b_3(S_b)$.
Therefore
\[
 e(S_b)=1-(5-r_b-d_b)+(4-r_b+u_b-b_3(S_b))-b_3(S_b)+d_b=2d_b+u_b-2b_3(S_b).\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:square-zero}
Let $b\in\Sigma$.
There is an integer $a>0$ with $(T_b^a-I)^2=0$.
If $T_b$ is unipotent, then $N_b^2=0$.
\end{lemma}

\begin{proof}
We resolve the support and compare the cohomology of a smooth fiber with a spectral sequence on the resolved central fiber, on which a power of the monodromy acts as the identity.
Let $\Delta$ be an open disk about $b$ with $\Delta\cap\Sigma=\{b\}$ and coordinate $t$.
Apply embedded resolution to the reduced support $S_b$ in $f^{-1}(\Delta)$ \cite[Theorem~1.6, p.~5]{BM97}.
The blowup centers lie over $S_b$.
We obtain a proper map $\widehat f\colon\widehat Y\to\Delta$ from a manifold that agrees with $f$ over $\Delta^*=\Delta\setminus\{b\}$.
Its central fiber has normal crossing support $\widehat S$.
Let $e_1,\dots,e_\mu$ be the multiplicities of the components of $\widehat f^*(b)$, and let $a$ be their least common multiple.

Let $\mathfrak H\to\Delta^*$ be the universal cover, where $\mathfrak H$ is a half-plane with coordinate $\zeta$ and $t=\exp\zeta$.
Let $\widetilde Y$ be the pullback of $\widehat Y\setminus\widehat S$ to $\mathfrak H$, and let $j\colon\widetilde Y\to\widehat Y$ be the natural map.
The deck transformation $\zeta\mapsto\zeta+2\pi i$ lifts to a homeomorphism $\varsigma$ of $\widetilde Y$ with $j\varsigma=j$.
Hence $\varsigma$ acts on the sheaves $R^qj_*\Q$ and on the Leray spectral sequence of $j$ over every open subset of $\widehat Y$.
The space $\widetilde Y$ is a bundle with fiber $F$ over the contractible space $\mathfrak H$.
Hence $H^*(\widetilde Y,\Q)\cong H^*(F,\Q)$, and $\varsigma$ acts on $H^1(F,\Q)$ as the transpose of $T_b$ or of its inverse.
The same holds over a smaller disk, and the restriction maps between the corresponding spaces are isomorphisms.

\emph{Stalks.}
Let $x\in\widehat S$.
Choose coordinates $z_1,z_2,z_3$ at $x$ in which $t=z_1^{\epsilon_1}z_2^{\epsilon_2}z_3^{\epsilon_3}$ with integers $\epsilon_i\ge0$, not all zero.
Every positive $\epsilon_i$ is one of the multiplicities $e_1,\dots,e_\mu$.
Let $J$ be the set of $i$ with $\epsilon_i>0$ and let $\epsilon$ be the greatest common divisor of the $\epsilon_i$ with $i\in J$.
For a small polydisk $\mathcal P$ about $x$, the open set $j^{-1}(\mathcal P)$ consists of the points $(z,\zeta)$ with $z\in\mathcal P$ and $\prod_iz_i^{\epsilon_i}=\exp\zeta$.
Write $z_i=\exp\lambda_i$ for $i\in J$, with $\lambda_i$ in a half-plane.
Then $\zeta-\sum_{i\in J}\epsilon_i\lambda_i$ is locally constant on $j^{-1}(\mathcal P)$ with values in $2\pi i\Z$, well defined modulo $2\pi i\epsilon\Z$.
Thus $j^{-1}(\mathcal P)$ has $\epsilon$ components, and $\varsigma$ permutes them cyclically.
Choose integers $\alpha_i$ with $\sum_{i\in J}\alpha_i\epsilon_i=\epsilon$.
On each component, $\varsigma^\epsilon$ is the map induced by $\lambda_i\mapsto\lambda_i+2\pi i\alpha_i$, which fixes every $z_i$.
The maps $\lambda_i\mapsto\lambda_i+2\pi is\alpha_i$ with $0\le s\le1$, together with $\zeta\mapsto\zeta+2\pi is\epsilon$, form a homotopy from the identity to $\varsigma^\epsilon$.
Hence $\varsigma^\epsilon$ is the identity on $H^q(j^{-1}(\mathcal P),\Q)$.
The polydisks form a basis of neighborhoods of $x$, so $\varsigma^\epsilon$ is the identity on the stalk of $R^qj_*\Q$ at $x$.
Since $\epsilon$ divides $a$, the power $\varsigma^a$ is the identity on every stalk of $R^qj_*\Q$ along $\widehat S$.
An automorphism of a sheaf that is the identity on all stalks is the identity.
Thus $\varsigma^a$ is the identity on the restriction of $R^qj_*\Q$ to $\widehat S$.

\emph{Continuity.}
The resolved map $\widehat f$ to the disk is proper, so the open tubes are cofinal among the neighborhoods of the compact central support $\widehat S$.
Hence, for every sheaf on $\widehat Y$, the cohomology of its restriction to $\widehat S$ is the filtered colimit of its cohomology on the tubes \cite[Chapter~IV, Lemma~(4.6) and Theorem~(9.10), p.~223]{De12}.

\emph{The spectral sequence.}
For each open tube $\widehat Y_\rho=\widehat f^{-1}(\{|t|<\rho\})$, the Leray spectral sequence of $j$ has second page $H^p(\widehat Y_\rho,R^qj_*\Q)$ and converges to $H^{p+q}(j^{-1}(\widehat Y_\rho),\Q)\cong H^{p+q}(F,\Q)$.
Filtered colimits are exact, so the colimit over $\rho\to0$ is a spectral sequence with second page $H^p(\widehat S,R^qj_*\Q|_{\widehat S})$ that converges to $H^{p+q}(F,\Q)$.
All maps commute with $\varsigma$.
By the computation of the stalks, $\varsigma^a$ is the identity on the second page.
In total degree one, the limit has a filtration with two quotients.
One is a quotient of the term of bidegree $(1,0)$ and the other is a subspace of the term of bidegree $(0,1)$.
Hence $\varsigma^a$ is the identity on a subspace $G\subset H^1(F,\Q)$ and on $H^1(F,\Q)/G$.
Thus $\varsigma^a-I$ maps $H^1(F,\Q)$ into $G$ and vanishes on $G$, so its square is zero.
The same holds for the transpose and for the inverse, which gives $(T_b^a-I)^2=0$.

Finally, let $T_b$ be unipotent.
Then $T_b^a-I=N_b(I+T_b+\cdots+T_b^{a-1})$, and the second factor commutes with $N_b$.
Its only eigenvalue is $a$, so it is invertible over $\Q$.
Hence $N_b^2=0$.
\end{proof}

\begin{lemma}\label{lem:u-values}
Let $b\in\Sigma$.
\begin{enumerate}
\item\label{it:u-nonunipotent} Suppose that $T_b$ is not unipotent.
Then $\operatorname{rank}\mathcal D=2$ and the restriction of $T_b$ to $\mathcal D\otimes\Q$ has no fixed vector.
Moreover, $r_b=2$ and $u_b=2$, and $\Lambda\otimes\Q=(\mathcal D\otimes\Q)\oplus(\ker N_b\otimes\Q)$.
\item\label{it:u-unipotent} If $T_b$ is unipotent, then $u_b=6$ for $r_b=0$ and $u_b=4$ for $r_b=1,2$.
\end{enumerate}
In both cases, $r_b\le2$.
\end{lemma}

\begin{proof}
Since $N_b\Lambda\subset\mathcal D$, we have $r_b\le\operatorname{rank}\mathcal D\le2$.

\ref{it:u-nonunipotent} The characteristic polynomial of $T_b$ is the product of those on $\mathcal D$ and on $V$, and $T_b$ is the identity on $V$.
Hence $T_b$ is not unipotent on $\mathcal D$.
If $\mathcal D$ had rank at most one, the determinant one would make $T_b$ the identity on $\mathcal D$.
Thus $\mathcal D$ has rank two and the eigenvalues of $T_b$ on it are $\lambda$ and $\lambda^{-1}$.
If $\lambda=1$, then $T_b$ is unipotent on $\mathcal D$.
Hence $\lambda\ne1$, and $N_b$ is invertible on $\mathcal D\otimes\Q$.
Since $N_b\Lambda\subset\mathcal D$, we get $r_b=2$, and $\ker N_b\otimes\Q$ is a complement of $\mathcal D\otimes\Q$ of dimension two.
On this complement, $T_b$ is the identity.
The exterior square of $\Lambda\otimes\Q$ is the sum of $\bigwedge^2(\mathcal D\otimes\Q)$, of $\mathcal D\otimes\ker N_b\otimes\Q$ and of $\bigwedge^2(\ker N_b\otimes\Q)$.
On the first and the last summand, which are lines, $\bigwedge^2T_b$ is the identity because the determinants are one.
On the middle summand, it is $T_b\otimes I$, which has no fixed vector.
Hence $u_b=2$.

\ref{it:u-unipotent} By \cref{lem:square-zero}, $N_b^2=0$.
If $r_b=0$, then $T_b=I$ and $u_b=6$.
If $r_b=1$, choose a basis $\mathsf v_1,\dots,\mathsf v_4$ of $\Lambda\otimes\Q$ with $N_b\mathsf v_2=\mathsf v_1$ and $N_b\mathsf v_i=0$ for $i\ne2$.
Then $\bigwedge^2T_b-I$ sends $\mathsf v_2\wedge\mathsf v_3$ to $\mathsf v_1\wedge\mathsf v_3$ and $\mathsf v_2\wedge\mathsf v_4$ to $\mathsf v_1\wedge\mathsf v_4$.
It vanishes on the other four basis vectors $\mathsf v_i\wedge\mathsf v_k$.
Its rank is two, so $u_b=4$.
If $r_b=2$, choose a basis with $N_b\mathsf v_2=\mathsf v_1$, $N_b\mathsf v_4=\mathsf v_3$ and $N_b\mathsf v_1=N_b\mathsf v_3=0$.
Then $\bigwedge^2T_b-I$ vanishes on $\mathsf v_1\wedge\mathsf v_2$, $\mathsf v_1\wedge\mathsf v_3$ and $\mathsf v_3\wedge\mathsf v_4$.
It sends $\mathsf v_1\wedge\mathsf v_4$ to $\mathsf v_1\wedge\mathsf v_3$, $\mathsf v_2\wedge\mathsf v_3$ to $\mathsf v_1\wedge\mathsf v_3$ and $\mathsf v_2\wedge\mathsf v_4$ to $\mathsf v_2\wedge\mathsf v_3+\mathsf v_1\wedge\mathsf v_4+\mathsf v_1\wedge\mathsf v_3$.
Its rank is two, so $u_b=4$.
\end{proof}

\emph{Tori in the boundary.}
The boundary $\partial Y_b$ is a bundle over a circle with aspherical fiber $F$, so it is aspherical.
Its fundamental group is an extension of $\Z$ by $\Lambda$.
A lift of the positively oriented boundary circle acts on the abelian group $\Lambda$ by conjugation.
This action is the monodromy, and we fix the convention for $T_b$ so that it is $T_b$.
Thus
\[
 \pi_1(\partial Y_b)=\Lambda\rtimes_{T_b}\Z,\qquad
 (v,l)(w,m)=(v+T_b^lw,\;l+m).
\]
We call $l$ the \emph{winding} of $(v,l)$.
Two elements $(v,l)$ and $(w,m)$ commute if and only if
\begin{equation}\label{eq:commutation}
 (T_b^m-I)v=(T_b^l-I)w .
\end{equation}
For commuting elements $g,\sigma$, let $\vartheta(g,\sigma)\in H_2(\partial Y_b,\Z)$ be the torus class of \cref{sec:homology}, and let $C(g)$ be the centralizer of $g$.

\begin{lemma}\label{lem:tori}
Let $b\in\Sigma$ and let $g=(w,m)\in\pi_1(\partial Y_b)$.
\begin{enumerate}
\item\label{it:tori-additive} The map $C(g)\to H_2(\partial Y_b,\Z)$, $\sigma\mapsto\vartheta(g,\sigma)$, is a homomorphism that vanishes on $g$, and $\vartheta(\sigma,g)=-\vartheta(g,\sigma)$.
\item\label{it:tori-winding} Let $m\ge1$.
For $\sigma=(v,l)\in C(g)$, the element $\sigma^mg^{-l}$ has the form $(z,0)$ with $T_b^mz=z$, its image in $V$ is $m\bar v-l\bar w$, and $\vartheta(g,(z,0))=m\,\vartheta(g,\sigma)$.
\item\label{it:tori-cut} Let $m\ge1$.
If $z\in\Lambda$ and $T_b^mz=z$, then $(z,0)\in C(g)$ and, with the sign of \cref{lem:wang},
\[
 \partial_F\vartheta(g,(z,0))=\pm(I+T_b+\cdots+T_b^{m-1})z .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:tori-additive} This is \cref{lem:torus-classes} for the aspherical manifold $\partial Y_b$.

\ref{it:tori-winding} The winding of $\sigma^mg^{-l}$ is $ml-lm=0$.
The map $(v,l)\mapsto(\bar v,l)$ to $V\oplus\Z$ is a homomorphism, since $T_b$ is the identity on $V$.
It sends $\sigma^mg^{-l}$ to $(m\bar v-l\bar w,0)$.
The element $(z,0)=\sigma^mg^{-l}$ commutes with $g$, so $T_b^mz=z$ by \eqref{eq:commutation}.
By \ref{it:tori-additive}, $\vartheta(g,\sigma^mg^{-l})=m\,\vartheta(g,\sigma)-l\,\vartheta(g,g)=m\,\vartheta(g,\sigma)$.

\ref{it:tori-cut} The elements commute by \eqref{eq:commutation}.
Parametrize the torus by $(s_1,s_2)\in(\R/\Z)^2$, with $s_1$ along $g$ and $s_2$ along $(z,0)$.
The composition of the torus map with the projection to the circle induces $(k_1,k_2)\mapsto mk_1$ on fundamental groups.
By the homotopy lifting property of the bundle, we may assume that this composition is $(s_1,s_2)\mapsto ms_1$.
The inverse image of the base point consists of the $m$ circles $s_1=i/m$ with $0\le i<m$.
The circle $s_1=0$ maps to the loop $z$ in $F$.
Moving $s_1$ from $0$ to $i/m$ carries this loop $i$ times around the base circle.
Hence the circle $s_1=i/m$ maps to a loop in $F$ of class $T_b^iz$ or $T_b^{-i}z$, with the same exponent sign for all $i$.
Since $T_b^mz=z$, the classes $T_b^{-i}z$ with $0\le i<m$ are the classes $T_b^{i}z$ in another order.
The $m$ circles have the same orientation, so \cref{lem:wang} gives the formula.
\end{proof}

\begin{lemma}\label{lem:boundary-image}
Let $b\in\Sigma$, and let $S_{b,1},\dots,S_{b,d_b}$ be the components of $S_b$.
For each $i$, there are a meridian $g_i\in\pi_1(\partial Y_b)$ of $S_{b,i}$, of winding $m_{b,i}$, and a subgroup $G_i\subset C(g_i)$ containing $g_i$ such that the image of
\[
 \partial\colon H_3(Y_b,\partial Y_b;\Z)\longrightarrow H_2(\partial Y_b,\Z)
\]
is generated by the classes $\vartheta(g_i,\sigma)$ with $1\le i\le d_b$ and $\sigma\in G_i$.
The group $G_i$ is the image of the fundamental group of the normal circle bundle of the smooth part of $S_{b,i}$.
With rational coefficients, $\partial$ is injective and its image has dimension $b_3(S_b)$.
\end{lemma}

\begin{proof}
We replace the relative cycles by normal disk bundles over loops in the smooth part of the support.
Let $Z_b$ be the singular locus of $S_b$, a compact analytic set of real dimension at most two.
Then $S_b\setminus Z_b$ is a closed submanifold of $Y_b\setminus Z_b$, and its connected components $S_{b,i}^\circ$ are the smooth parts of the components.
By excision and duality \cite[Theorem~3.44]{Ha02}, $H_3(Y_b,Y_b\setminus Z_b;\Z)\cong H^3(Z_b,\Z)=0$.
The exact sequence of the triple $(Y_b,\,Y_b\setminus Z_b,\,Y_b\setminus S_b)$ shows that
\[
 H_3(Y_b\setminus Z_b,Y_b\setminus S_b;\Z)\longrightarrow H_3(Y_b,Y_b\setminus S_b;\Z)
\]
is onto.
Let $E_i$ be a closed tubular neighborhood of $S_{b,i}^\circ$ in $Y_b\setminus Z_b$, a disk bundle with boundary circle bundle $E_i'$.
By excision and the Thom isomorphism, as in the proof of \cref{lem:second-homology}, the source is the sum of the groups $H_3(E_i,E_i';\Z)\cong H_1(S_{b,i}^\circ,\Z)$.
A loop in $S_{b,i}^\circ$ corresponds to the restriction of $E_i$ to the loop, whose boundary is the restriction of $E_i'$, a torus.
Since $\partial Y_b\hookrightarrow Y_b\setminus S_b$ is a homotopy equivalence, $H_3(Y_b,Y_b\setminus S_b;\Z)\cong H_3(Y_b,\partial Y_b;\Z)$, and these tori generate the image of $\partial$.

Choose a base point in $E_i'$ and a path to the base point of $\partial Y_b$ in $Y_b\setminus S_b$.
Let $G_i$ be the image of $\pi_1(E_i')$ in $\pi_1(Y_b\setminus S_b)=\pi_1(\partial Y_b)$, and let $g_i$ be the image of the fiber circle.
The fiber circle bounds a normal disk, so $g_i$ is a meridian.
The function $t$ is a unit times the power $m_{b,i}$ of a local equation of $S_{b,i}$, so $g_i$ has winding $m_{b,i}$.
The circle bundle $E_i'$ is oriented, hence principal, so the class of the fiber is central in $\pi_1(E_i')$.
Thus $G_i\subset C(g_i)$.
The torus over a loop is the map of a two-torus given by the fiber class and a lift $\sigma\in G_i$ of the loop.
Its class is $\vartheta(g_i,\sigma)$.
This proves the first two assertions.

With rational coefficients, $H_3(Y_b,\partial Y_b)\cong H_3(X,Y')$ by excision, with $Y'$ as in the proof of \cref{lem:support-betti}.
The boundary map $H_3(X,Y')\to H_2(Y')$ is injective because $H_3(X)=0$.
It factors through $\partial$, so $\partial$ is injective.
The source has dimension $b_3(S_b)$ by Lefschetz duality.
\end{proof}

\subsection{Positive Euler number}\label{subsec:positive-support}

We compare cyclic covers of $S_b$ and $\partial Y_b$ to exclude reducible supports of positive Euler number.
Let $S$ be a compact reduced complex space of pure dimension two that is a closed subspace of a complex manifold.
Its \emph{resolution} $\widetilde S\to S$ is the disjoint union of the minimal resolutions of the normalizations of the components of $S$.
These exist by \cite[Chapter~III, (6.1) and (6.2)]{BHPV04}.
The components of $\widetilde S$ are surfaces, one for each component of $S$.
Write $Z$ for the singular locus of $S$ and $Z'$ for its inverse image in $\widetilde S$.
Both are compact analytic sets of complex dimension at most one, and $\widetilde S\setminus Z'\to S\setminus Z$ is an isomorphism.
For $S=S_b$, we write $\widetilde S_b$, $Z_b$ and $Z_b'$, and $\widetilde S_{b,i}$ for the component of $\widetilde S_b$ over $S_{b,i}$.
Related cyclic-cover and resolution arguments appear in \cite[Lemma~25.4 and Proposition~26.17]{Hex159}.

\begin{lemma}\label{lem:collapse}
Let $S$, $\widetilde S$, $Z$ and $Z'$ be as above.
With rational or integral coefficients, there is an exact sequence
\begin{equation}\label{eq:resolution-sequence}
 0\longrightarrow H_3(\widetilde S)\longrightarrow H_3(S)
 \longrightarrow H_2(Z')\longrightarrow H_2(\widetilde S)\oplus H_2(Z).
\end{equation}
\end{lemma}

\begin{proof}
The map $\widetilde S\to S$ is a continuous surjection of compact Hausdorff spaces that is bijective off $Z'$ and maps $Z'$ onto $Z$.
Hence it induces a homeomorphism $\widetilde S/Z'\to S/Z$.
The pairs $(\widetilde S,Z')$ and $(S,Z)$ are triangulable \cite[Theorem~2, p.~464]{Loj64}.
Thus $H_i(\widetilde S,Z')\to H_i(S,Z)$ is an isomorphism for all $i$ \cite[Proposition~2.22]{Ha02}.
The exact sequences of the two pairs and these isomorphisms give the exact sequence
\[
 H_3(Z')\longrightarrow H_3(\widetilde S)\oplus H_3(Z)\longrightarrow H_3(S)
 \longrightarrow H_2(Z')\longrightarrow H_2(\widetilde S)\oplus H_2(Z)
\]
by the diagram chase that gives the Mayer--Vietoris sequence.
The groups $H_3(Z')$ and $H_3(Z)$ vanish, since $Z'$ and $Z$ have real dimension at most two.
\end{proof}

\begin{lemma}\label{lem:iota-complex}
Let $S$ and $\widetilde S$ be as above, with $S$ connected.
If every component of $\widetilde S$ has first Betti number at most one, then $\iota\colon H^1(S,\C)\to H^1(S,\cO_S)$ is injective.
\end{lemma}

\begin{proof}
Let $\widetilde S_i$ be a component of $\widetilde S$.
The map $\iota\colon H^1(\widetilde S_i,\C)\to H^1(\widetilde S_i,\cO)$ is complex linear, and it is injective on $H^1(\widetilde S_i,\R)$ by \cite[Lemma~3.2]{B1}.
Its source has complex dimension at most one and is spanned by a real class.
Hence $\iota$ is injective on $\widetilde S_i$.

Let a class in $H^1(S,\C)$ lie in the kernel of $\iota$.
On a suitable open cover $(W_k)$ of $S$, it is represented by a locally constant cocycle $(a_{kk'})$ with $a_{kk'}=h_k-h_{k'}$ for holomorphic functions $h_k$ on $W_k$.
The pullback of the class to $\widetilde S_i$ lies in the kernel of $\iota$, so it is zero.
Thus, on a refinement $(W'_\kappa)$ of the pulled-back cover of $\widetilde S_i$, with $W'_\kappa$ over $W_{k(\kappa)}$, there are locally constant functions $c_\kappa$ with $a_{k(\kappa)k(\kappa')}=c_\kappa-c_{\kappa'}$.
The functions $h_{k(\kappa)}-c_\kappa$ agree on overlaps and define a holomorphic function on the compact connected surface $\widetilde S_i$.
It is constant.
Over $W_k\cap W_{k(\kappa)}$, the functions $h_k$ and $h_{k(\kappa)}$ differ by the locally constant function $a_{kk(\kappa)}$.
Hence the pullback of every $h_k$ to $\widetilde S$ is locally constant.
The map from the inverse image of $W_k$ to $W_k$ is proper and surjective, hence a quotient map.
Therefore $h_k$ is locally constant on $W_k$, and the class is zero in $H^1(S,\C)$.
\end{proof}

\begin{lemma}\label{lem:h1-bound}
Let $b\in\Sigma$.
Then $\chi(\cO_{S_b})=0$, $h^0(\omega_{S_b})\le1$ and $h^1(\cO_{S_b})=1+h^0(\omega_{S_b})\le2$.
Moreover, $\chi(X,\cO_X(D))=\chi(X,\cO_X)$ for every divisor $D$ on $X$.
\end{lemma}

\begin{proof}
Since $H^2(X,\Q)=0$, the Chern character of $\cO_X(D)$ is one in rational cohomology.
Riemann--Roch \cite[Theorem~1.1]{BSW21}, applied to the map from $X$ to a point, gives $\chi(X,\cO_X(D))=\chi(X,\cO_X)$.
The sequence $0\to\cO_X(-S_b)\to\cO_X\to\cO_{S_b}\to0$ now gives $\chi(\cO_{S_b})=0$.
The space $S_b$ is compact, connected and reduced, so $h^0(\cO_{S_b})=1$.
Serre duality \cite[Theorem~2 and p.~91]{RR70} gives $h^2(\cO_{S_b})=h^0(\omega_{S_b})$, where $\omega_{S_b}=K_X(S_b)|_{S_b}$.
Hence $h^1(\cO_{S_b})=1+h^0(\omega_{S_b})$.
The dualizing sheaves are the quotients $\omega_{S_b}=K_X(S_b)/K_X$ and $\omega_{f^*(b)}=K_X(f^*(b))/K_X$ \cite[Section~2.3]{B1}.
Since $f^*(b)-S_b$ is effective, $K_X(S_b)\subset K_X(f^*(b))$, and the induced map $\omega_{S_b}\to\omega_{f^*(b)}$ is injective.
By \cref{prop:further-conditions}, $h^0(\omega_{f^*(b)})=1$.
Thus $h^0(\omega_{S_b})\le1$.
\end{proof}

Call $S_b$ \emph{positive} in this section and the next if $e(S_b)>0$.
Such a support exists by \eqref{eq:euler-sum}, since $e(X)=2$.

\begin{lemma}\label{lem:cyclic-covers}
Let $S_b$ be a positive support and let $x\in H^1(S_b,\Z)$ be a primitive class.
For $N\ge1$, let $\widehat S_b\to S_b$ be the cyclic cover of degree $N$ defined by the reduction of $x$ modulo $N$.
\begin{enumerate}
\item\label{it:cover-euler} The space $\widehat S_b$ is connected, and
\begin{equation}\label{eq:cover-euler}
 N e(S_b)\le 1+2b_4(\widehat S_b)+10-b_3(\widehat S_b).
\end{equation}
\item\label{it:cover-components} The number $b_4(\widehat S_b)$ is the number of components of $\widehat S_b$.
If the restriction of $x$ to $\widetilde S_{b,i}$ has image $\delta_i\Z$ on $H_1(\widetilde S_{b,i},\Z)$ with $\delta_i\ge1$, then exactly $\gcd(N,\delta_i)$ components lie over $S_{b,i}$.
If this restriction is zero, then $N$ components lie over $S_{b,i}$, and the resolution of each is isomorphic to $\widetilde S_{b,i}$.
\item\label{it:cover-kernel} There is a component $S_{b,i}$ such that $x$ restricts to zero on $\widetilde S_{b,i}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:cover-euler} A primitive class is a surjective homomorphism $\pi_1(S_b)=\pi_1(Y_b)\to\Z$.
Its reduction modulo $N$ is onto $\Z/N$ and defines connected cyclic covers $\widehat Y\to Y_b$ and $\widehat S_b\to S_b$ of degree $N$.
The inclusion $\widehat S_b\hookrightarrow\widehat Y$ is a homotopy equivalence, as a pullback of one.
The complement of the analytic set $S_b$ in the manifold $Y_b$ has a fundamental group that maps onto $\pi_1(Y_b)$.
Hence $\pi_1(\partial Y_b)\to\pi_1(Y_b)$ is onto, and the boundary $\partial\widehat Y$, the cover of $\partial Y_b$, is connected.
The inverse image in $\partial\widehat Y$ of a fiber $F$ is a finite cover of a torus, hence a disjoint union of tori.
The monodromy permutes these tori transitively because $\partial\widehat Y$ is connected.
Thus $\partial\widehat Y$ is a bundle over a covering circle whose fiber is one torus $F'$.
The exact sequence of a mapping torus \cite[Example~2.48]{Ha02} gives
\[
 b_2(\partial\widehat Y)\le b_2(F')+b_1(F')=6+4=10.
\]
The pair $(\widehat Y,\partial\widehat Y)$ and Lefschetz duality \cite[Theorem~3.43]{Ha02} give the exact sequence
\[
 H_2(\partial\widehat Y)\longrightarrow H_2(\widehat Y)\longrightarrow
 H_2(\widehat Y,\partial\widehat Y)\cong H^4(\widehat Y)\cong H^4(\widehat S_b).
\]
Hence $b_2(\widehat S_b)\le b_4(\widehat S_b)+10$.
The Euler number is multiplicative for finite covers of finite complexes, so
\[
 Ne(S_b)=e(\widehat S_b)\le1+b_2(\widehat S_b)-b_3(\widehat S_b)+b_4(\widehat S_b),
\]
which gives \eqref{eq:cover-euler}.

\ref{it:cover-components} The space $\widehat S_b$ is a compact analytic subset of pure dimension two of the manifold $\widehat Y$.
The duality used in the proof of \cref{lem:support-betti} also holds for a compact analytic subset of the interior of a compact oriented manifold with boundary, by excision into the double of this manifold.
Hence, as for $S_b$ in that proof, $b_4(\widehat S_b)$ is the number of components of $\widehat S_b$.
The components over $S_{b,i}$ correspond to the connected components of the inverse image of $S_{b,i}\setminus Z_b$.
This set is isomorphic to $\widetilde S_{b,i}\setminus Z_b'$, the complement of an analytic subset of a connected manifold.
Its fundamental group maps onto $\pi_1(\widetilde S_{b,i})$.
Hence the number of these components is the index in $\Z/N$ of the image of $H_1(\widetilde S_{b,i},\Z)$.
This index is $\gcd(N,\delta_i)$ in the first case and $N$ in the second.
In the second case, the cover is trivial over $\widetilde S_{b,i}$.
Each of the $N$ lifts of $\widetilde S_{b,i}\to S_b$ is then the resolution of a component of $\widehat S_b$, because the cover is a local isomorphism.

\ref{it:cover-kernel} Suppose $x$ restricts to a nonzero class on every $\widetilde S_{b,i}$.
By \ref{it:cover-components}, $b_4(\widehat S_b)\le\sum_i\delta_i$ for every $N$.
Then \eqref{eq:cover-euler} gives $Ne(S_b)\le11+2\sum_i\delta_i$ for all $N$, which contradicts $e(S_b)>0$.
\end{proof}

\begin{proposition}\label{prop:positive-irreducible}
Under the hypotheses of \cref{thm:product}, suppose that some support is reducible.
Then every positive support is irreducible.
\end{proposition}

\begin{proof}
Suppose that $S_b$ is positive and $d_b\ge2$.
We bound the first Betti numbers of the components of $\widetilde S_b$ and of $S_b$, reduce to $d_b=r_b=2$, and then contradict the independence of the two meridians.

\emph{Step 1: each $b_1(\widetilde S_{b,i})$ is odd.}
Since $S_b$ is connected, $S_{b,i}$ meets another component $S_{b,k}$.
The line bundle $\cO_X(S_{b,k})$ has zero Chern class in $H^2(X,\Z)=0$.
Its pullback $\mathcal L$ to $\widetilde S_{b,i}$ has zero Chern class in $H^2(\widetilde S_{b,i},\Z)$.
The canonical section of $\cO_X(S_{b,k})$ pulls back to a section of $\mathcal L$ that is not identically zero and vanishes over $S_{b,i}\cap S_{b,k}$.
A unitary flat line bundle has no such section.
Indeed, the norm of a section is a plurisubharmonic function on the compact connected surface, hence constant.
Thus $\mathcal L$ is not unitary flat.
By the exponential sequence, $\mathcal L=\exp(2\pi i\eta)$ for some $\eta\in H^1(\widetilde S_{b,i},\cO)$.
If $\eta=\iota(\eta')$ with $\eta'\in H^1(\widetilde S_{b,i},\R)$, then $\mathcal L$ is the unitary flat bundle with character $\exp(2\pi i\eta')$.
Hence $\iota$ does not map $H^1(\widetilde S_{b,i},\R)$ onto $H^1(\widetilde S_{b,i},\cO)$.
Since $\iota$ is injective on real classes \cite[Lemma~3.2]{B1}, we get $b_1(\widetilde S_{b,i})<2h^1(\cO_{\widetilde S_{b,i}})$.
By \cite[Chapter~IV, Theorem~(2.7), pp.~139--140]{BHPV04}, $b_1$ is $2h^1(\cO)$ or $2h^1(\cO)-1$ on a surface.
Thus $b_1(\widetilde S_{b,i})=2h^1(\cO_{\widetilde S_{b,i}})-1$ is odd and positive.

\emph{Step 2: a lower bound for $b_3(S_b)$.}
For components $S_{b,i}$ and $S_{b,k}$ that meet, let $\Gamma_{ik}$ be the divisor on $\widetilde S_{b,i}$ of the pulled-back canonical section of $\cO_X(S_{b,k})$.
It is a nonzero effective divisor with support in $Z_b'$.
We regard it as a class in $H_2(Z_b')$, which is free on the curves in $Z_b'$.
Its image in $H_2(\widetilde S_{b,i})$ is dual to the Chern class of $\mathcal L$, hence zero.
Its image in $H_2(Z_b)$ is the push-forward of $\Gamma_{ik}$ as a cycle.
The curves of $\Gamma_{ik}$ that are exceptional for $\widetilde S_{b,i}\to S_{b,i}$ map to points.
By the projection formula for this proper bimeromorphic map, the push-forward is the intersection cycle of the divisors $S_{b,i}$ and $S_{b,k}$ on $X$.
This cycle is symmetric in $i$ and $k$.
Hence $\Gamma_{ik}-\Gamma_{ki}$ lies in the kernel of the last map of \eqref{eq:resolution-sequence}.
The graph with one vertex for each component and one edge for each pair that meets is connected.
Choose a spanning tree and consider the $d_b-1$ classes $\Gamma_{ik}-\Gamma_{ki}$ for its edges.
They are independent.
Indeed, in a linear relation, let $i$ be a leaf of the subtree of edges with nonzero coefficient.
Only one of the classes has a part on $\widetilde S_{b,i}$, namely $\pm\Gamma_{ik}\ne0$, which is a contradiction.
By \cref{lem:collapse} and Poincar\'e duality on the surfaces $\widetilde S_{b,i}$,
\[
 b_3(S_b)\ge\sum_ib_3(\widetilde S_{b,i})+d_b-1=\sum_ib_1(\widetilde S_{b,i})+d_b-1.
\]

\emph{Step 3: each $b_1(\widetilde S_{b,i})$ is one.}
Positivity and \eqref{eq:support-betti} give $2b_3(S_b)<2d_b+u_b$.
With Step~2, $2\sum_ib_1(\widetilde S_{b,i})<u_b+2$.
By \cref{lem:u-values}, $u_b$ is even and at most six, so $\sum_ib_1(\widetilde S_{b,i})\le u_b/2\le3$.
There are at least two summands and each is odd and positive by Step~1.
Hence every $b_1(\widetilde S_{b,i})$ is one, and $d_b\le u_b/2$.

\emph{Step 4: $d_b=r_b=2$ and $\ker N_b=\mathcal D$.}
By Step~3 and \cref{lem:iota-complex}, $\iota$ is injective on $H^1(S_b,\C)$.
By \cref{lem:h1-bound}, $b_1(S_b)\le2$.
Suppose $b_1(S_b)=2$.
Then $\iota\colon H^1(S_b,\C)\to H^1(S_b,\cO_{S_b})$ is an isomorphism.
For each $i$, choose $k$ with $S_{b,k}$ meeting $S_{b,i}$.
Since $H^2(X,\Z)=0$, the exponential sequence gives $\cO_X(S_{b,k})=\exp(2\pi i\eta)$ with $\eta\in H^1(X,\cO_X)$.
The restriction of $\eta$ to $S_b$ is $\iota(\eta')$ for some $\eta'\in H^1(S_b,\C)$.
If $\eta'$ restricted to zero on $\widetilde S_{b,i}$, the bundle $\mathcal L$ of Step~1 would be trivial.
This is impossible, since $\mathcal L$ has a section that is not identically zero and has zeros.
Hence the restriction map $H^1(S_b,\Q)\to H^1(\widetilde S_{b,i},\Q)$ is nonzero for every $i$.
A rational vector space is not a finite union of proper subspaces.
Thus some class in $H^1(S_b,\Q)$, which we may take integral and primitive, restricts to a nonzero class on every $\widetilde S_{b,i}$.
This contradicts \cref{lem:cyclic-covers}\ref{it:cover-kernel}.
Hence $b_1(S_b)\le1$, that is, $r_b+d_b\ge4$ by \eqref{eq:support-betti}.
By \cref{lem:u-values} and $d_b\le u_b/2$, a monodromy that is not unipotent gives $d_b\le1$.
Unipotent monodromy gives $d_b\le3$ for $r_b=0$ and $d_b\le2$ for $r_b=1,2$.
Since $d_b\ge2$ and $r_b+d_b\ge4$, the only possibility is $d_b=r_b=2$ with $T_b$ unipotent.
Then $N_b^2=0$ by \cref{lem:square-zero}.
The image of $N_b$ has rank two and lies in $\mathcal D$ and in $\ker N_b$, which both have rank two and are primitive.
Hence $\ker N_b=\mathcal D$.

\emph{Step 5: the contradiction.}
Let $g_1=(w,m)$ be a meridian of $S_{b,1}$, and let $\sigma=(v,l)$ commute with $g_1$.
Since $N_b^2=0$, we have $T_b^k=I+kN_b$ for all $k$, and \eqref{eq:commutation} reads $N_b(mv-lw)=0$.
Thus $mv-lw\in\mathcal D$ by Step~4, and $m\bar v=l\bar w$ in $V$.
Hence the image $(\bar v,l)$ of $\sigma$ in $(V\oplus\Z)\otimes\Q$ is $l/m$ times the image $(\bar w,m)$ of $g_1$.
The map $\pi_1(\partial Y_b)\to H_1(U,\Z)$ factors through $(v,l)\mapsto(\bar v,l)$, because $H_1(U,\Z)$ is abelian and $V$ is the image of $\Lambda$.
Hence the class of $\sigma$ in $H_1(U,\Q)$ is a multiple of the first meridian.

We now choose $\sigma$.
Take a point of $\widetilde S_{b,1}$ on a curve over $S_{b,1}\cap S_{b,2}$, outside the other curves of $Z_b'$, and a small disk in $\widetilde S_{b,1}$ transverse to the curve there.
Its image in $X$ is a disk $\Delta_1\subset S_{b,1}$ in a small ball, with boundary in the smooth part of $S_{b,1}$.
A local equation of $S_{b,2}$ vanishes on $\Delta_1$ exactly at the center, to some order $\beta>0$.
Hence this equation has winding number $\beta$ along the boundary of $\Delta_1$.
Push the boundary circle of $\Delta_1$ off $S_{b,1}$ into the circle bundle $E_1'$ of \cref{lem:boundary-image}, and let $\sigma$ be the class of the pushed circle.
Then $\sigma\in G_1$ commutes with $g_1$ for suitable base points.
For a small push, the equation of $S_{b,2}$ still has winding number $\beta$ along the pushed circle.
The pushed circle bounds a disk in the ball, which we choose transverse to $S_b$ at smooth points.
In $H_1(U,\Z)$, the pushed circle is therefore the sum of the meridians at these points, counted with signs.
The intersection number of this disk with $S_{b,2}$ is the winding number of the equation of $S_{b,2}$ along its boundary, which is $\beta$.
Hence the class of $\sigma$ in $H_1(U,\Z)$ is $\alpha$ times the first meridian plus $\beta$ times the second, for some integer $\alpha$.
Since $\beta\ne0$ and the two meridians are independent in $H_1(U,\Q)$, this class is not a multiple of the first meridian.
This contradiction shows that a positive support is irreducible.
\end{proof}

\begin{proposition}\label{prop:positive-consequences}
Under the hypotheses of \cref{thm:product}, suppose that some support is reducible, and let $S_b$ be a positive support.
Then
\[
 d_b=1,\qquad e(S_b)=2,\qquad b_1(\widetilde S_b)=0,\qquad r_b=2,\qquad b_1(S_b)=h^1(\cO_{S_b})=2 .
\]
Moreover, $\operatorname{rank}\mathcal D=\operatorname{rank}V=2$ and $\ell\le0$.
Exactly one support is reducible, and it has two components.
\end{proposition}

\begin{proof}
By \cref{prop:positive-irreducible}, $d_b=1$.
By \cref{lem:u-values}, $r_b\le2$, so $b_1(S_b)=4-r_b\ge2$ by \eqref{eq:support-betti}.
Choose a primitive class $x\in H^1(S_b,\Z)$.
By \cref{lem:cyclic-covers}\ref{it:cover-kernel}, it restricts to zero on $\widetilde S_b$.
By \cref{lem:cyclic-covers}\ref{it:cover-components}, the cover $\widehat S_b$ of degree $N$ has $N$ components, and its resolution is $N$ copies of $\widetilde S_b$.
Thus $b_4(\widehat S_b)=N$, and \cref{lem:collapse} for $\widehat S_b$ gives $b_3(\widehat S_b)\ge Nb_3(\widetilde S_b)=Nb_1(\widetilde S_b)$.
Now \eqref{eq:cover-euler} reads $Ne(S_b)\le11+2N-Nb_1(\widetilde S_b)$.
Dividing by $N$ and letting $N$ tend to infinity gives $e(S_b)\le2-b_1(\widetilde S_b)$.
By \eqref{eq:support-betti} and \cref{lem:u-values}, $e(S_b)$ is even.
Since it is positive, $e(S_b)=2$ and $b_1(\widetilde S_b)=0$.

By \cref{lem:iota-complex,lem:h1-bound}, $b_1(S_b)\le h^1(\cO_{S_b})\le2$.
Hence $b_1(S_b)=h^1(\cO_{S_b})=2$ and $r_b=2$.
Since $r_b\le\operatorname{rank}\mathcal D\le2$, the rank of $\mathcal D$ is two, and $V$ has rank two.
The rank of $V$ is $1+\sum_{b'}(d_{b'}-1)$.
Hence exactly one support is reducible, and it has two components.

It remains to prove $\ell\le0$.
The restriction $H^1(Y_b,\Q)\to H^1(F,\Q)$ is injective \cite[Lemma~3.3(a)]{B1}.
Its image lies in the space of invariants of $T_b$, of dimension $4-r_b=2$.
Since $b_1(Y_b)=b_1(S_b)=2$, it is onto this space.
The space $W$ of \eqref{eq:invariant-classes} is the space of homomorphisms $\Lambda\to\Q$ that vanish on $\mathcal D$.
It has dimension two and consists of invariants of $T_b$.
Hence every $\gamma\in W$ is the restriction of a unique class $\widehat\gamma\in H^1(Y_b,\Q)$.

Let $\gamma_1,\gamma_2$ be a basis of $W$, and let $\beta_{\gamma_1},\beta_{\gamma_2}$ be the sections of $\mathcal E=R^1f_*\cO_X$ of \cref{prop:wedge}\ref{it:wedge-sections}.
Let $\Delta$ be the open disk under the interior of $Y_b$.
The class $\iota(\widehat\gamma_k)\in H^1(f^{-1}(\Delta),\cO)=H^0(\Delta,\mathcal E)$ and the section $\beta_{\gamma_k}$ have the same value $\iota(\gamma_k|_F)$ on every smooth fiber over $\Delta$.
The sheaf $\mathcal E$ is locally free \cite[Lemma~3.4]{B1}, and over $\Delta\setminus\{b\}$ its fibers are the groups $H^1(F,\cO_F)$ by base change.
Hence the two sections agree over $\Delta\setminus\{b\}$, and then over $\Delta$.
The restriction $H^1(f^{-1}(\Delta),\cO)\to H^1(S_b,\cO_{S_b})$ sends $t\,\mathcal E$ to zero, so it factors through the fiber of $\mathcal E$ at $b$.
It sends $\beta_{\gamma_k}$ to $\iota(\widehat\gamma_k|_{S_b})$.
The classes $\widehat\gamma_1|_{S_b}$ and $\widehat\gamma_2|_{S_b}$ form a basis of $H^1(S_b,\Q)$, and $\iota$ is injective on $H^1(S_b,\C)$ by \cref{lem:iota-complex}.
Hence the values of $\beta_{\gamma_1}$ and $\beta_{\gamma_2}$ at $b$ are independent, and $\beta_{\gamma_1}\wedge\beta_{\gamma_2}$ is not zero at $b$.
By \cref{prop:wedge}\ref{it:wedge-degree}, $\ell\le0$.
\end{proof}

\subsection{Monodromy at a positive support}\label{subsec:positive-monodromy}

We show that the monodromy at a positive support is unipotent by intersecting boundary tori with a smooth fiber.
We keep the hypotheses of \cref{thm:product} and a reducible support.
Let $S_b$ be a positive support, of multiplicity $m$.
By \cref{prop:positive-consequences}, it is irreducible with $b_1(S_b)=2$, $b_1(\widetilde S_b)=0$ and $r_b=2$.

\begin{lemma}\label{lem:rational-resolution}
Let $S_b$ be a positive support.
Then $\omega_{S_b}$ is trivial, $S_b$ is not normal, and $\widetilde S_b$ is a rational surface.
\end{lemma}

\begin{proof}
\emph{The dualizing sheaf.}
By \cref{prop:local-value}\ref{it:adjunction}, $\omega_{S_b}\cong\cO((a+1)S_b)|_{S_b}$ on the tube, where $a$ is the canonical order.
Since $t$ generates $\cO(-mS_b)$ on the tube, $\omega_{S_b}^{\otimes m}$ is trivial.
By \cref{prop:positive-consequences,lem:h1-bound}, $h^0(\omega_{S_b})=h^1(\cO_{S_b})-1=1$.
Let $\eta$ be a nonzero section of $\omega_{S_b}$.
Then $\eta^m$ is a nonzero section of a trivial line bundle on the compact, reduced and irreducible space $S_b$, hence a nonzero constant.
Thus $\eta$ has no zeros and $\omega_{S_b}$ is trivial.

\emph{The support is not normal.}
If $S_b$ were normal, the fibers of $\widetilde S_b\to S_b$ would be connected.
Then $\pi_1(\widetilde S_b)\to\pi_1(S_b)$ would be onto and $H^1(S_b,\Q)\to H^1(\widetilde S_b,\Q)$ injective.
This contradicts $b_1(S_b)=2$ and $b_1(\widetilde S_b)=0$.
The set of points where $S_b$ is not normal is analytic, and it has no isolated point.
Indeed, near such a point $S_b$ would be normal elsewhere, so its singular points would be isolated there, and a hypersurface in a manifold that is regular in codimension one is normal.
Hence this set contains a curve.

\emph{The conductor.}
Let $\rho\colon S'\to S_b$ be the normalization.
Finite duality gives
\[
 \rho_*\omega_{S'}=\mathcal Hom_{\cO_{S_b}}(\rho_*\cO_{S'},\omega_{S_b}) .
\]
Indeed, take the structure sheaf upstairs and the dualizing complex downstairs in \cite[formula~(1), p.~261]{RRV71}.
In degree $-2$, finite duality identifies $\rho_*\omega_{S'}$ with the sheaf of homomorphisms because $\rho$ is finite and $S_b$ is a hypersurface.
Over the open set where $\rho$ is an isomorphism, this is the identity of $\omega_{S_b}$.
Since $\omega_{S_b}=\cO_{S_b}\eta$, a section of the right side is $\eta$ times an $\cO_{S_b}$-linear map $\phi\colon\rho_*\cO_{S'}\to\cO_{S_b}$.
A local section of $\rho_*\cO_{S'}$ is a quotient $\alpha/\beta$ of sections of $\cO_{S_b}$ with $\beta$ not a zero divisor.
Then $\beta\phi(\alpha/\beta)=\alpha\phi(1)$, so $\phi$ is multiplication by $\phi(1)$.
Thus the maps $\phi$ correspond to the sections $c$ of $\cO_{S_b}$ with $c\,\rho_*\cO_{S'}\subset\cO_{S_b}$.
These form the conductor ideal $\mathfrak c$, and $\rho_*\omega_{S'}=\mathfrak c\,\eta$.
The quotient $\cO_{S_b}/\mathfrak c$ is supported exactly where $S_b$ is not normal.
Hence every section of $\mathfrak c$ vanishes on this set, and its pullback to $S'$ vanishes on the inverse image.

Regard $\rho^*\eta$ as a meromorphic two-form on $S'$ and on $\widetilde S_b$.
Let $\Gamma\subset S'$ be a curve over a curve where $S_b$ is not normal.
At a general point of $\Gamma$, the normal surface $S'$ is smooth and $\omega_{S'}$ is generated by a holomorphic two-form $\eta'$ without zeros.
By the last paragraph, $\eta'=c\,\rho^*\eta$ with $c\in\mathfrak c$, and $c$ vanishes on $\Gamma$.
Hence $\rho^*\eta=\eta'/c$ has a pole along $\Gamma$.
At a smooth point of $S'$ outside the inverse image of the set where $S_b$ is not normal, $\rho^*\eta$ is a generator of $\omega_{S'}$.

\emph{Rationality.}
Write the divisor of $\rho^*\eta$ on $\widetilde S_b$ as $P_+-P_-$ with effective divisors without common component.
By the last paragraph, $P_-\ne0$, and every curve of $P_+$ is exceptional for $\widetilde S_b\to S'$.
Let $\Gamma_0$ be a curve of $P_+$.
Adjunction gives $K_{\widetilde S_b}\cdot\Gamma_0=2p_a(\Gamma_0)-2-\Gamma_0^2$, with $p_a$ the arithmetic genus, and $\Gamma_0^2<0$ by \cite[Chapter~III, (2.1)]{BHPV04}.
If $K_{\widetilde S_b}\cdot\Gamma_0<0$, then $p_a(\Gamma_0)=0$ and $\Gamma_0^2=-1$, so $\Gamma_0$ is a smooth rational curve of square $-1$.
This contradicts the minimality of the resolution.
Hence $K_{\widetilde S_b}\cdot\Gamma_0\ge0$.
Since $\Gamma_0$ is not a curve of $P_-$, we have $P_-\cdot\Gamma_0\ge0$, and so $P_+\cdot\Gamma_0=(K_{\widetilde S_b}+P_-)\cdot\Gamma_0\ge0$.
Summing over the curves of $P_+$ gives $P_+^2\ge0$.
The intersection matrix of the exceptional curves is negative definite \cite[Chapter~III, (2.1)]{BHPV04}, so $P_+=0$.
Thus $P_-$ is a nonzero effective divisor in the class of $-K_{\widetilde S_b}$.
If $K_{\widetilde S_b}^{\otimes k}$ had a nonzero section for some $k\ge1$, its product with the section of $K_{\widetilde S_b}^{\otimes(-k)}$ with divisor $kP_-$ would be a constant with zeros.
Hence $\kappa(\widetilde S_b)=-\infty$.
A surface with $\kappa=-\infty$ and $b_1=0$ is rational by the classification of surfaces \cite[Chapter~VI, Theorem~1.1]{BHPV04}.
\end{proof}

\begin{lemma}\label{lem:fixed-space}
Let $S_b$ be a positive support of multiplicity $m$.
Then $\ker(T_b^m-I)=\ker N_b$.
\end{lemma}

\begin{proof}
We pass to the base change of degree $m$, whose central fiber is reduced, and bound the first Betti number of its boundary.
Let $\Delta$ be the open disk under the interior of $Y_b$, with coordinate $t$.
Let $\check\Delta\to\Delta$ be the map $t=z^m$ of disks.
Let $\check Y$ be the normalization of the fiber product of $f^{-1}(\Delta)$ and $\check\Delta$ over $\Delta$, with projection $\check f\colon\check Y\to\check\Delta$.
Locally on $f^{-1}(\Delta)$, we have $t=\beta^m$ for an equation $\beta$ of $S_b$.
There, the fiber product is given by $z^m=\beta^m$, and its normalization is the disjoint union of the $m$ manifolds $z=\zeta\beta$ with $\zeta^m=1$.
Hence $\check Y\to f^{-1}(\Delta)$ is an unramified cover of degree $m$, the central fiber $\check S=\check f^*(0)$ is reduced, and $\check S\to S_b$ is an unramified cover of degree $m$.

\emph{The space $\check S$ is connected.}
The map $\check f$ is proper, and its fiber over $z\ne0$ is the fiber of $f$ over $z^m$, a torus.
Each connected component of $\check Y$ maps onto $\check\Delta$, since its image is open and closed.
Since the general fiber is connected, $\check Y$ is connected.
The sheaf $\check f_*\cO_{\check Y}$ is then the structure sheaf of a normal space finite of degree one over $\check\Delta$, so all fibers of $\check f$ are connected.

\emph{Its components.}
By \cref{lem:rational-resolution}, $\widetilde S_b$ is rational, hence simply connected.
The pullback of the cover $\check S\to S_b$ to $\widetilde S_b$ is therefore trivial.
As in \cref{lem:cyclic-covers}\ref{it:cover-components}, $\check S$ has $m$ components, and the resolution of each is isomorphic to $\widetilde S_b$.

\emph{The first Betti number.}
The cover $\check Y\to f^{-1}(\Delta)$ parametrizes the local roots $\zeta\beta$ of $t$, which are local generators of $\cO(-S_b)$.
The group of roots of unity of order $m$ acts on $\check Y$ by $z\mapsto\zeta z$.
The functions on $\check Y$ on which it acts by the character $\zeta\mapsto\zeta^k$ are locally the products of $(z/\beta)^k$ with functions on $f^{-1}(\Delta)$.
Hence the direct image of $\cO_{\check Y}$ is the sum of the line bundles $z^k\cO(kS_b)\cong\cO(kS_b)$ with $0\le k<m$.
Since $\check S$ is the inverse image of $S_b$ under an unramified cover, the direct image of $\cO_{\check S}$ is the sum of the bundles $\cO(kS_b)|_{S_b}$.
By \cref{lem:h1-bound}, each has Euler characteristic $\chi(\cO_X(kS_b))-\chi(\cO_X((k-1)S_b))=0$.
Hence $\chi(\cO_{\check S})=0$.
The dualizing sheaf of $\check S$ is the pullback of $\omega_{S_b}$, since the cover is unramified.
It is trivial by \cref{lem:rational-resolution}.
Since $\check S$ is compact, connected and reduced, Serre duality gives $h^2(\cO_{\check S})=h^0(\cO_{\check S})=1$, and so $h^1(\cO_{\check S})=2$.
The components of the resolution of $\check S$ have first Betti number zero.
By \cref{lem:iota-complex}, applied to $\check S$ in the manifold $\check Y$, we get $b_1(\check S)\le2$.

\emph{Divisor classes.}
Let $\check S_1,\dots,\check S_m$ be the components of $\check S$.
We claim that a rational relation $\sum_kq_kc_1(\cO(\check S_k))=0$ in $H^2(\check Y,\Q)$ has all $q_k$ equal.
The sum of all $\check S_k$ is the divisor of $z$, so we may subtract a multiple of the relation with all coefficients one.
Thus we may assume that all $q_k\ge0$ and that some $q_k$ is zero.
Suppose that not all $q_k$ are zero.
Since $\check S$ is connected, there are components $\check S_k$ and $\check S_{k'}$ that meet with $q_k=0$ and $q_{k'}>0$.
Pull the relation back to the resolution of $\check S_k$, a rational surface.
The pullback of $\cO(\check S_{k''})$ for $k''\ne k$ has a section whose divisor is effective, and nonzero for $k''=k'$.
Thus an effective nonzero divisor on a projective surface has zero rational Chern class.
This contradicts its positive degree with respect to an ample class.

\emph{The boundary.}
Let $\check Y_0\subset\check Y$ be the inverse image of a closed disk about $0$, with boundary $\partial\check Y_0$.
Both $\check Y$ and $\check Y_0$ retract onto $\check S$, so the claim also holds in $H^2(\check Y_0,\Q)$.
As in the proof of \cref{lem:support-betti}, with duality as in the proof of \cref{lem:cyclic-covers}\ref{it:cover-components}, there is an exact sequence
\[
 H_2(\check Y_0)\longrightarrow H_2(\check Y_0,\check Y_0\setminus\check S)\longrightarrow
 H_1(\partial\check Y_0)\longrightarrow H_1(\check S)\longrightarrow0,
\]
and the second group has a basis of transverse disks, one for each $\check S_k$.
In this basis, the first map sends a class to its intersection numbers with the $\check S_k$, that is, to its pairings with the classes $c_1(\cO(\check S_k))$.
By the claim, these classes span a space of dimension $m-1$ in $H^2(\check Y_0,\Q)$, so the first map has rank $m-1$.
Hence $b_1(\partial\check Y_0)=b_1(\check S)+1\le3$.
The boundary $\partial\check Y_0$ is the pullback of $\partial Y_b$ under the cover of degree $m$ of the circle, so it is the mapping torus of $\varphi_b^m$.
By the proof of \cref{lem:wang}, applied to $\varphi_b^m$, $b_1(\partial\check Y_0)=1+\dim\ker(T_b^m-I)\otimes\Q$.
Thus $\ker(T_b^m-I)$ has rank at most two.
It contains $\ker N_b$, of rank $4-r_b=2$, and both are primitive in $\Lambda$.
Hence they are equal.
\end{proof}

\begin{lemma}\label{lem:cut-injective}
Let $S_b$ be an irreducible support of multiplicity $m$ with $\ker(T_b^m-I)=\ker N_b$.
Then the cut $\partial_F$ is injective on the image of $\partial\colon H_3(Y_b,\partial Y_b;\Q)\to H_2(\partial Y_b,\Q)$.
In particular, $b_3(S_b)\le4-r_b$.
\end{lemma}

\begin{proof}
By \cref{lem:boundary-image}, the image is spanned by classes $\vartheta(g,\sigma_k)$ with one meridian $g=(w,m)$ and finitely many $\sigma_k\in C(g)$.
By \cref{lem:tori}\ref{it:tori-winding}, $m\,\vartheta(g,\sigma_k)=\vartheta(g,(z_k,0))$ with $z_k\in\ker(T_b^m-I)=\ker N_b$.
By \cref{lem:tori}\ref{it:tori-cut}, the cut of this class is $\pm mz_k$, with one sign for all $k$.
Suppose that $\sum_kq_k\vartheta(g,\sigma_k)$ has zero cut, with rational $q_k$.
After multiplication by a common denominator, the $q_k$ are integers.
Then $\sum_kq_kz_k=0$ in the torsion-free group $\Lambda$.
The elements $(z_k,0)$ lie in the abelian group $\Lambda\cap C(g)$, so \cref{lem:tori}\ref{it:tori-additive} gives
\[
 m\sum_kq_k\vartheta(g,\sigma_k)=\vartheta\Bigl(g,\bigl(\textstyle\sum_kq_kz_k,0\bigr)\Bigr)=0 .
\]
Hence the cut is injective on the image.
The image has dimension $b_3(S_b)$ by \cref{lem:boundary-image}, and the cut takes values in $\ker N_b\otimes\Q$, of dimension $4-r_b$.
\end{proof}

\begin{proposition}\label{prop:positive-unipotent}
Under the hypotheses of \cref{thm:product}, suppose that some support is reducible.
\begin{enumerate}
\item\label{it:positive-unipotent} If $S_b$ is positive, then $T_b$ is unipotent with $r_b=2$ and $N_b^2=0$, and $\ker N_b=\mathcal D$ and $b_3(S_b)=2$.
\item\label{it:rank-two-positive} If $S_b$ is irreducible and $T_b$ is unipotent with $r_b=2$, then $S_b$ is positive.
\item\label{it:rank-one} If $S_b$ is irreducible and $T_b$ is unipotent with $r_b=1$, then $e(S_b)=0$ and $b_3(S_b)=3$.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{it:positive-unipotent} Suppose that $T_b$ is not unipotent.
By \cref{lem:u-values} and \eqref{eq:support-betti}, $u_b=2$ and $2=e(S_b)=2+2-2b_3(S_b)$, so $b_3(S_b)=1$.
We show that every cut of a class in the image of $\partial$ is zero.
By \cref{lem:fixed-space,lem:cut-injective}, this image is then zero, which contradicts $b_3(S_b)=1$ and \cref{lem:boundary-image}.

Let $\tau\in H_3(Y_b,\partial Y_b;\Q)$, and let $\alpha\in H^3(Y_b,\Q)$ be its dual class under Lefschetz duality.
Duality is compatible with the boundary and with the cut.
Thus $\partial\tau$ is dual to $\alpha|_{\partial Y_b}$ in $\partial Y_b$, and $\partial_F\partial\tau$ is dual to $\pm\alpha|_F$ in $F$.
Let $\phi_0\in H^1(F,\Q)$ be invariant under $T_b$.
By the proof of \cref{prop:positive-consequences}, $\phi_0$ is the restriction of a class $\phi\in H^1(Y_b,\Q)$.
Hence
\[
 \phi_0(\partial_F\partial\tau)=\pm\langle\alpha\cup\phi,[F]\rangle ,
\]
where $[F]\in H_4(Y_b,\Q)$ is the class of the fiber.
The fibers of $f$ over the disk are homologous as cycles, so $[F]$ is the class of $f^*(b)=mS_b$.
The fundamental class of $S_b$ is the image of that of $\widetilde S_b$, since $\widetilde S_b\to S_b$ is an isomorphism off a set of real dimension two.
Hence
\[
 \langle\alpha\cup\phi,[F]\rangle=m\langle\alpha|_{\widetilde S_b}\cup\phi|_{\widetilde S_b},[\widetilde S_b]\rangle=0,
\]
because $H^1(\widetilde S_b,\Q)=0$.
Thus every invariant class vanishes on every cut.
By \cref{lem:u-values}\ref{it:u-nonunipotent}, the invariant classes are the homomorphisms that vanish on $\mathcal D$, and they separate the points of $\ker N_b\otimes\Q$.
The cuts lie in $\ker N_b\otimes\Q$, so they are zero.
This contradiction shows that $T_b$ is unipotent.
Now $r_b=2$ by \cref{prop:positive-consequences} and $N_b^2=0$ by \cref{lem:square-zero}.
As in Step~4 of the proof of \cref{prop:positive-irreducible}, $\ker N_b=\mathcal D$.
Finally, $u_b=4$, and $2=e(S_b)=2+4-2b_3(S_b)$ gives $b_3(S_b)=2$.

\ref{it:rank-two-positive} and \ref{it:rank-one} Let $m$ be the multiplicity.
By \cref{lem:square-zero}, $N_b^2=0$, so $T_b^m-I=mN_b$ and $\ker(T_b^m-I)=\ker N_b$.
By \cref{lem:cut-injective}, $b_3(S_b)\le4-r_b$.
By \cref{lem:u-values} and \eqref{eq:support-betti}, $e(S_b)=6-2b_3(S_b)\ge2r_b-2$.
For $r_b=2$, this gives $e(S_b)\ge2$.
For $r_b=1$, it gives $e(S_b)\ge0$.
A positive support has $r_b=2$ by \cref{prop:positive-consequences}, so $e(S_b)=0$ and $b_3(S_b)=3$ when $r_b=1$.
\end{proof}
\section{The product of the multiplicities}\label{sec:integers}

We bound the product of the multiplicities at irreducible supports by computing indices of boundary images.
We retain the hypotheses and notation of \cref{sec:supports} and use integral homology throughout this section.
Write $K_b=\ker N_b$, $K=\bigcap_b K_b$ and $k=\operatorname{rank}K$.
By \cref{prop:positive-consequences}, $V$ and $\mathcal D$ have rank two, and exactly one support is reducible.
At a positive support $S_j$, which exists by \eqref{eq:euler-sum}, \cref{prop:positive-unipotent}\ref{it:positive-unipotent} gives $K_j=\mathcal D$, so $K\subset\mathcal D$ and $k\le2$.
If some $T_b$ is not unipotent, then $K_b\cap\mathcal D=0$ by \cref{lem:u-values}\ref{it:u-nonunipotent}, so $k=0$.
We use repeatedly that the order of a quotient of a subgroup of a finite abelian group divides the order of the group.

\subsection{The index of the boundary images}\label{subsec:boundary-images}

We relate the index of the boundary images to the cuts of boundary tori by a smooth fiber.
Put $P=H_2(U,\Z)/\mathrm{tors}$.
For $b\in\Sigma$, let $A_b$ be the image in $P$ of the composition
\[
 H_3(Y_b,\partial Y_b;\Z)\xrightarrow{\;\partial\;}H_2(\partial Y_b,\Z)\longrightarrow H_2(U,\Z)\longrightarrow P ,
\]
and let $L_b\subset K_b$ be the image of $\partial_F\circ\partial$, with $\partial_F$ the cut of \cref{lem:wang}.

\begin{lemma}\label{lem:boundary-index}
The subgroups $A_b$ are independent in $P$, and their sum $A$ satisfies
\begin{equation}\label{eq:boundary-index}
 A=\bigoplus_b A_b\subset P,\qquad [P:A]\mid h,\qquad
 \operatorname{rank}A_b=b_3(S_b).
\end{equation}
In particular, $A_b\otimes\Q$ and $\bigoplus_{b'\ne b}A_{b'}\otimes\Q$ meet in zero.
\end{lemma}

\begin{proof}
The tubes $Y_b$ are disjoint, and $X$ is the union of $U$ and their interiors.
Excision gives $H_3(X,U;\Z)\cong\bigoplus_bH_3(Y_b,\partial Y_b;\Z)$, after replacing $U$ by the homotopy equivalent complement of the interiors of the tubes.
The pair $(X,U)$ gives the exact sequence
\[
 H_3(X,\Z)\longrightarrow H_3(X,U;\Z)\xrightarrow{\;\partial\;}H_2(U,\Z)\longrightarrow H_2(X,\Z).
\]
Hence the quotient of $H_2(U,\Z)$ by the image of $\partial$ embeds in $H_2(X,\Z)$, and its order divides $h$.
The group $P/A$ is a quotient of this quotient, so $[P:A]$ divides $h$.
With rational coefficients, $H_3(X)=H_2(X)=0$, so $\partial$ is an isomorphism onto $H_2(U,\Q)=P\otimes\Q$.
Thus the sum of the $A_b$ is direct and $\operatorname{rank}A_b=\dim H_3(Y_b,\partial Y_b;\Q)=b_3(S_b)$ by Lefschetz duality.
\end{proof}

We use the complex \eqref{eq:sphere-complex} for $\Sigma'=\Sigma$ and $\Lambda'=\Lambda$, with the points of $\Sigma$ numbered so that the peripheral loops have product one.
Then $K_i=K_{b_i}$ and $K'=K$, and we write $ae_b$ for the tuple with entry $a$ at $b$ and zero elsewhere.

\begin{lemma}\label{lem:base-homology}
With this notation, the following hold.
\begin{enumerate}
\item\label{it:base-torsion-free} The group $H_1(B^\circ,\Lambda)$ is torsion-free of rank $4|\Sigma|-6$.
\item\label{it:base-edge} There is a surjection $\varpi\colon P\to H_1(B^\circ,\Lambda)$ such that, for every $b$ and every $\tau\in H_2(\partial Y_b,\Z)$, the image of $\tau$ in $P$ is sent to the class of $\pm(\partial_F\tau)e_b$.
In particular, $\varpi(A_b)$ is the image of $L_be_b$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:base-torsion-free} The group is torsion-free and $\partial_2$ is injective by \cref{lem:sphere-complex}\ref{it:sphere-torsion-free}.
The image of $\partial_1$ is $\sum_i(T_i^{-1}-I)\Lambda=\sum_iN_{b_i}T_i^{-1}\Lambda=\mathcal D$, of rank two.
Hence $\ker\partial_1$ has rank $4|\Sigma|-2$, and the rank of the homology group is $4|\Sigma|-6$.

\ref{it:base-edge} The homology spectral sequence of $U\to B^\circ$ has second page $H_p(B^\circ,H_q(F,\Z))$, which vanishes for $p\ge2$.
In total degree two, it gives a surjection $H_2(U,\Z)\to H_1(B^\circ,\Lambda)$.
The target is torsion-free by \ref{it:base-torsion-free}, so the surjection factors through $P$.
This defines $\varpi$.
The bundle $\partial Y_b$ over the boundary circle of the disk at $b$ is the restriction of $U$.
With the arc to the base point, the circle is the loop $c_b$.
The spectral sequence is natural for this restriction.
For the bundle over the circle, it is the exact sequence \eqref{eq:wang}, and the group $H_1$ of the circle with coefficients in $\Lambda$ is $K_b$.
The inclusion of the circle sends $a\in K_b$ to the class of $ae_b$.
This gives the formula for $\varpi$, with the sign of \cref{lem:wang}.
\end{proof}

\begin{lemma}\label{lem:cut-subquotient}
For each $b\in\Sigma$, let $L_b'$ be a subgroup with $L_b\subset L_b'\subset K_b$, and let $A'\subset P$ be a subgroup containing $A$ with $\varpi(A')$ contained in the image of $\bigoplus_bL_b'e_b$.
Then
\begin{equation}\label{eq:cut-subquotient}
 \frac{\bigoplus_b K_b}{\bigoplus_b L_b'+\Delta K}
\end{equation}
is finite, and it is a quotient of a subgroup of $P/A'$.
In particular, for $A'=A$ and $L_b'=L_b$, the order of every quotient of $K_b/(L_b+K)$ divides $h$.
Moreover,
\begin{equation}\label{eq:monodromy-ranks}
 \sum_b r_b=6-k.
\end{equation}
\end{lemma}

\begin{proof}
Let $\mathcal K\subset H_1(B^\circ,\Lambda)$ be the image of $\bigoplus_bK_b$, and let $\mathcal L$ be the image of $\bigoplus_bL_b'e_b$.
By \cref{lem:sphere-complex}\ref{it:sphere-cycles}, $\mathcal K\cong\bigoplus_bK_b/\Delta K$, and the group \eqref{eq:cut-subquotient} is $\mathcal K/\mathcal L$.
Since $\varpi$ is onto, the subgroup $\varpi^{-1}(\mathcal K)/A'$ of $P/A'$ maps onto $\mathcal K/\varpi(A')$.
This group maps onto $\mathcal K/\mathcal L$, because $\varpi(A')\subset\mathcal L$.
The group $P/A'$ is finite by \cref{lem:boundary-index}, so $\mathcal K/\mathcal L$ is finite.
For $A'=A$ and $L_b'=L_b$, the hypothesis holds by \cref{lem:base-homology}\ref{it:base-edge}.
The projection to the summand at $b$ maps \eqref{eq:cut-subquotient} onto $K_b/(L_b+K)$.
By \cref{lem:boundary-index}, the order of each quotient of this group divides $[P:A]$, hence $h$.

Since $P/A$ is finite, $\varpi(A)$ has finite index in $H_1(B^\circ,\Lambda)$.
It lies in $\mathcal K$, so $\mathcal K$ has rank $4|\Sigma|-6$ by \cref{lem:base-homology}\ref{it:base-torsion-free}.
The rank of $\mathcal K$ is also $\sum_b(4-r_b)-k$.
This gives \eqref{eq:monodromy-ranks}.
\end{proof}

\subsection{Indices at irreducible supports}\label{subsec:local-indices}

We use \eqref{eq:cut-subquotient} to find a factor of each multiplicity that must divide $h$.
Fix an irreducible support $S_b$ of multiplicity $m>1$, and let a bar denote the image in $V$.
By \cref{lem:boundary-image}, there are a meridian $g=(w,m)$ and a subgroup $G\subset C(g)$ containing $g$ such that the classes $\vartheta(g,\sigma)$ with $\sigma\in G$ generate the image of $\partial$.
Define
\[
 \operatorname{cut}_g\colon C(g)\longrightarrow K_b,\qquad \operatorname{cut}_g(\sigma)=\partial_F\vartheta(g,\sigma).
\]
By \cref{lem:tori}\ref{it:tori-additive}, $\operatorname{cut}_g$ is a homomorphism with $\operatorname{cut}_g(g)=0$, and $L_b=\operatorname{cut}_g(G)\subset\operatorname{cut}_g(C(g))$.
Put $E_m=\ker(T_b^m-I)\subset\Lambda$.

\begin{lemma}\label{lem:meridian-cuts}
Let $S_b$ be an irreducible support of multiplicity $m>1$, with $g=(w,m)$ and $\operatorname{cut}_g$ as above.
\begin{enumerate}
\item\label{it:meridian-primitive} For every prime $p$ dividing $m$, we have $\bar w\notin pV$.
Hence, if $l\bar w\in mV$ for an integer $l$, then $m\mid l$.
\item\label{it:meridian-power} The element $g$ is not a proper power in $C(g)$, so $C(g)/\langle g\rangle$ is torsion-free.
\item\label{it:cut-image} For $\sigma=(v,l)\in C(g)$, the image of $\operatorname{cut}_g(\sigma)$ in $V$ is $\pm(m\bar v-l\bar w)$.
\item\label{it:cut-cyclic} There is $\sigma_0\in C(g)$ with
\[
 \operatorname{cut}_g(C(g))=(I+T_b+\cdots+T_b^{m-1})E_m+\Z\operatorname{cut}_g(\sigma_0).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:meridian-primitive} Let $\gamma_0\in H_1(U,\Z)$ be the class of $(0,1)\in\pi_1(\partial Y_b)$.
The map $\pi_1(\partial Y_b)\to H_1(U,\Z)$ sends $(v,l)$ to $\bar v+l\gamma_0$, where $V\subset H_1(U,\Z)$ as in \cref{sec:supports}.
If $\bar w=pv'$ with $v'\in V$ and $p\mid m$, the class of the meridian is $p(v'+(m/p)\gamma_0)$.
This is impossible, because the meridian belongs to a basis of $H_1(U,\Z)$.
Now let $l\bar w\in mV$, and let $p^s$ be a prime power dividing $m$.
If $p^s$ did not divide $l$, then dividing $l\bar w\in p^sV$ by the power of $p$ in $l$ would give $\bar w\in pV$, since $V$ is free.
Hence $m\mid l$.

\ref{it:meridian-power} Suppose $g=\sigma^p$ with $\sigma=(v,l)$ and a prime $p$.
Then $pl=m$ and, in $V\oplus\Z$, $p\bar v=\bar w$.
This contradicts \ref{it:meridian-primitive}.
A torsion element of $C(g)/\langle g\rangle$ is the class of some $\sigma$ with $\sigma^k=g^{k'}$ and $k\ge1$.
The subgroup generated by $\sigma$ and $g$ is abelian and torsion-free of rank one, hence cyclic, and $g$ generates it.
Thus $\sigma\in\langle g\rangle$.

\ref{it:cut-image} By \cref{lem:tori}\ref{it:tori-winding}, $\sigma^mg^{-l}=(z,0)$ with $z\in E_m$, $\bar z=m\bar v-l\bar w$ and $\operatorname{cut}_g((z,0))=m\operatorname{cut}_g(\sigma)$.
By \cref{lem:tori}\ref{it:tori-cut}, $\operatorname{cut}_g((z,0))=\pm\sum_{i<m}T_b^iz$, whose image in $V$ is $\pm m\bar z$.
Since $V$ is torsion-free, the image of $\operatorname{cut}_g(\sigma)$ is $\pm\bar z$.

\ref{it:cut-cyclic} By \eqref{eq:commutation}, the elements of $C(g)$ of winding zero are the $(z,0)$ with $z\in E_m$.
The elements of $C(g)$ whose winding is divisible by $m$ are the products $g^k(z,0)$ with $z\in E_m$.
They form a subgroup $C_0$, and $\operatorname{cut}_g(C_0)=(I+T_b+\cdots+T_b^{m-1})E_m$ by \cref{lem:tori}\ref{it:tori-cut}, because $\operatorname{cut}_g(g)=0$.
The winding modulo $m$ embeds $C(g)/C_0$ in $\Z/m$, so $C(g)$ is generated by $C_0$ and one element $\sigma_0$.
\end{proof}

\emph{Denominators.}
If $T_b$ is unipotent, put $c_b=1$.
If $T_b$ is not unipotent, let $\lambda,\lambda^{-1}$ be its eigenvalues on $\mathcal D$, as in the proof of \cref{lem:u-values}.
If $\lambda$ is a root of unity whose order $o$ divides $m$, let $c_b$ be the denominator in the row of $o$ in \cref{tab:monodromy-denominators}.
Otherwise, put $c_b=1$.

\begin{table}[ht]
\centering
\caption{Finite eigenvalue orders and projections to the fixed space on $\ker(T_b^m-I)$. The denominator divides $m$ when that order occurs.}\label{tab:monodromy-denominators}
\begin{tabular}{@{}ccc@{}}
\toprule
Order & Projection & Denominator \\
\midrule
$2$ & $(I+T_b)/2$ & $2$ \\
$3$ & $(I+T_b+T_b^2)/3$ & $3$ \\
$4$ & $(I+T_b^2)/2$ & $2$ \\
$6$ & $I-T_b+T_b^2$ & $1$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{lem:denominators}
Let $S_b$ be an irreducible support of multiplicity $m>1$.
Then $c_b$ divides $m$, and
\[
 (I+T_b+\cdots+T_b^{m-1})E_m\subset\frac m{c_b}K_b .
\]
If $T_b$ is not unipotent and $c_b>1$, then $\lambda$ has order $2$ or $4$ and $c_b=2$, or $\lambda$ has order $3$ and $c_b=3$, and this order divides $m$.
\end{lemma}

\begin{proof}
Let $T_b$ be unipotent.
Then $N_b^2=0$ by \cref{lem:square-zero}, so $T_b^i=I+iN_b$ and $T_b^m-I=mN_b$.
Hence $E_m=K_b$, and the sum of the $T_b^i$ is multiplication by $m$ on $K_b$.

Let $T_b$ not be unipotent.
By \cref{lem:u-values}\ref{it:u-nonunipotent}, $\Lambda\otimes\Q$ is the sum of $\mathcal D\otimes\Q$ and $K_b\otimes\Q$, and both summands are stable under $T_b$.
Hence $E_m\otimes\Q$ is the sum of $K_b\otimes\Q$ and of $(E_m\cap\mathcal D)\otimes\Q$.
If $E_m\cap\mathcal D=0$, then $E_m=K_b$, since both are primitive, and the sum of the $T_b^i$ is multiplication by $m$ on it.
This holds with $c_b=1$.
Otherwise, $T_b^m$ has the eigenvalue one on $\mathcal D$, so $\lambda^m=1$ and the order $o$ of $\lambda$ divides $m$.
The number $\lambda+\lambda^{-1}$ is the trace of $T_b$ on $\mathcal D$, an integer, and $\lambda\ne1$.
A primitive root of unity of order $o$ has degree at most two over $\Q$ only for $o\in\{1,2,3,4,6\}$.
Hence $o\in\{2,3,4,6\}$.
On $E_m\otimes\C$, the map $T_b$ has finite order, so it is diagonalizable.
Its eigenvalues there are among $1$, $\lambda$ and $\lambda^{-1}$.
Let $\Pi(T_b)$ be the polynomial in $T_b$ in the row of $o$ in \cref{tab:monodromy-denominators}.
As a polynomial in a variable, it takes the value one at $1$ and the value zero at the primitive roots of unity of order $o$.
Hence $\Pi(T_b)$ is the projection of $E_m\otimes\C$ onto the fixed space of $T_b$ along the other eigenspaces.
The map $\frac1m\sum_{i<m}T_b^i$ is the same projection, since $\sum_{i<m}\lambda^{\pm i}=0$.
The polynomial $c_b\Pi$ has integral coefficients.
For $z\in E_m$, the vector $c_b\Pi(T_b)z$ lies in $\Lambda$ and is fixed by $T_b$, so it lies in $K_b$, and
\[
 \sum_{i<m}T_b^iz=\frac m{c_b}\,c_b\Pi(T_b)z .
\]
In each row of the table, the denominator divides the order, so $c_b\mid o\mid m$.
The last assertion is the list of the rows with denominator greater than one.
\end{proof}

\begin{proposition}\label{prop:general-divisibility}
Let $S_b$ be an irreducible support of multiplicity $m>1$.
If $4-r_b\ge k+2$, then $m/c_b$ divides $h$.
This holds if $T_b$ is not unipotent, if $r_b=0$, and if $r_b=1$ and $k\le1$.
\end{proposition}

\begin{proof}
Put $q'=m/c_b$.
By \cref{lem:meridian-cuts}\ref{it:cut-cyclic} and \cref{lem:denominators}, $L_b\subset q'K_b+\Z\operatorname{cut}_g(\sigma_0)$.
Hence $K_b/(L_b+K)$ maps onto the quotient of $K_b/q'K_b$ by the subgroup generated by $\operatorname{cut}_g(\sigma_0)$ and a basis of $K$.
The group $K_b/q'K_b$ is free of rank $4-r_b$ over $\Z/q'$, and the subgroup has at most $1+k<4-r_b$ generators.
Write the generators as the rows of an integral matrix with $4-r_b$ columns.
By Smith normal form, a change of basis of $K_b$ makes the subgroup generated by the rows lie in the span of the first $1+k$ basis vectors.
The coordinate of the last basis vector then maps the quotient onto $\Z/q'$.
By \cref{lem:cut-subquotient}, $q'$ divides $h$.

If $T_b$ is not unipotent, then $r_b=2$ and $k=0$.
If $r_b=0$, the condition holds because $k\le2$.
If $r_b=1$, the condition is $k\le1$.
\end{proof}

The remaining irreducible supports of multiplicity $m>1$ have unipotent $T_b$ with $r_b=2$, or with $r_b=1$ and $k=2$, by \cref{lem:u-values}.
Those with $r_b=2$ are the positive supports by \cref{prop:positive-unipotent}.
We prove $m\mid h$ in both cases.

\begin{proposition}\label{prop:rank-two-divisibility}
Let $S_j$ be a positive support of multiplicity $m>1$.
Then $m$ divides $h$.
\end{proposition}

\begin{proof}
We compare the image of $\mathcal D$ under the torus map with the smaller group $A_j$.
By \cref{prop:positive-unipotent}\ref{it:positive-unipotent}, $N_j^2=0$ and $K_j=\mathcal D$, and $E_m=K_j$ since $T_j^m-I=mN_j$.
Let $g=(w,m)$ and $G$ be as above, for $b=j$.

\emph{The centralizer.}
Let $\sigma=(v,l)\in C(g)$.
By \cref{lem:tori}\ref{it:tori-winding}, $m\bar v-l\bar w$ is the image of an element of $E_m=\mathcal D$, so it is zero in $V$.
By \cref{lem:meridian-cuts}\ref{it:meridian-primitive}, $m\mid l$.
Then $\sigma g^{-l/m}$ has winding zero and lies in $C(g)$, so it is $(z,0)$ with $z\in\mathcal D$.
Since $T_j$ fixes $\mathcal D$, the elements $(z,0)$ with $z\in\mathcal D$ commute with $g$.
Hence $C(g)=\mathcal D\times\langle g\rangle$, and we write $\mathrm{pr}\colon C(g)\to\mathcal D$ for the projection.

\emph{The torus map.}
Let $\Theta\colon\mathcal D\to P$ send $z$ to the image of $\vartheta(g,(z,0))$.
It is a homomorphism by \cref{lem:tori}\ref{it:tori-additive}.
Since $\vartheta(g,g)=0$, the image of $\vartheta(g,\sigma)$ in $P$ is $\Theta(\mathrm{pr}\,\sigma)$ for $\sigma\in C(g)$.
Hence $A_j=\Theta(\mathrm{pr}\,G)\subset\Theta(\mathcal D)$.
By \cref{lem:boundary-index,prop:positive-unipotent}, $A_j$ has rank $b_3(S_j)=2$, so $\Theta$ is injective.

\emph{The image of $G$.}
We claim that $\mathrm{pr}\,G\subset\mathcal D_0=\Z N_jw+m\mathcal D$.
The group $G$ is the image of $\pi_1(E')$, where $E'$ is the normal circle bundle of the smooth part $S_j^\circ$ of $S_j$.
The kernel of $\pi_1(E')\to\pi_1(S_j^\circ)$ is generated by the fiber class, which maps to $g$, and $\mathrm{pr}(g)=0$.
Hence $\mathrm{pr}$ induces a homomorphism $\pi_1(S_j^\circ)\to\mathcal D$, which factors through $H_1(S_j^\circ,\Z)$.
The smooth part $S_j^\circ$ is isomorphic to $\widetilde S_j\setminus Z_j'$.
The surface $\widetilde S_j$ is rational by \cref{lem:rational-resolution}, so $H_1(\widetilde S_j,\Z)=0$.
By the exact sequence of the pair $(\widetilde S_j,\widetilde S_j\setminus Z_j')$ and duality, $H_1(\widetilde S_j\setminus Z_j',\Z)$ is generated by the boundaries of small disks transverse to the curves of $Z_j'$.
The image in $X$ of such a boundary is a loop in $S_j^\circ$ inside a small ball $\mathcal B$.
A lift of it to $E'$ is a loop in $\mathcal B\setminus S_j$.
The loop bounds a disk in $\mathcal B$, which we choose transverse to $S_j$ at smooth points.
Hence the loop is a product of conjugates of meridians of $S_j$ and of their inverses.
Since $S_j^\circ$ is connected, all meridians of $S_j$ are conjugate to $g$ in $\pi_1(\partial Y_j)$.
Thus the lift lies in the normal subgroup generated by $g$.
For $(v,l)\in\pi_1(\partial Y_j)$, the relation $T_j^k=I+kN_j$ gives
\[
 (v,l)\,g\,(v,l)^{-1}=(w+lN_jw-mN_jv,\;m)=(lN_jw-mN_jv,0)\,g .
\]
Since $N_j\Lambda\subset\mathcal D$, the first factor is $(z,0)$ with $z\in\mathcal D_0$.
The elements $(z,0)g^{k}$ with $z\in\mathcal D_0$ and $k\in\Z$ form a subgroup, because $g$ commutes with $(z,0)$ for $z\in\mathcal D$.
It contains all conjugates of $g$, hence the normal subgroup generated by $g$.
Therefore $\mathrm{pr}$ maps the lifts of the generating loops into $\mathcal D_0$, which proves the claim.

\emph{The index.}
By the claim, $A_j\subset\Theta(\mathcal D_0)$.
The group $\mathcal D/\mathcal D_0$ is the quotient of $(\Z/m)^2$ by one element, so its order is divisible by $m$.
Since $\Theta$ is injective, $m$ divides $[\Theta(\mathcal D):\Theta(\mathcal D_0)]$, which divides the finite index $[\Theta(\mathcal D):A_j]$.
By \cref{lem:boundary-index}, $\Theta(\mathcal D)\cap A$ lies in $A_j\otimes\Q$ and in $A$, hence in $A_j$.
Thus $\Theta(\mathcal D)/A_j$ embeds in $P/A$, and $m$ divides $[P:A]$, which divides $h$.
\end{proof}

\begin{proposition}\label{prop:rank-one-divisibility}
Let $S_b$ be an irreducible support of multiplicity $m>1$ such that $T_b$ is unipotent with $r_b=1$, and suppose $k=2$.
Then $m$ divides $h$.
\end{proposition}

\begin{proof}
We write $m=aq$ and find the factor $q$ in a quotient of $K_b$ and the factor $a$ in the divisibility of one torus class.
Since $K\subset\mathcal D$ are primitive of rank two, $K=\mathcal D$, and so $\mathcal D\subset K_b$.
By \cref{lem:square-zero}, $N_b^2=0$, so $T_b^m-I=mN_b$ and $E_m=K_b$.
The image of $N_b$ has rank one and lies in $\mathcal D$.
Choose a primitive vector $\xi\in\mathcal D$ and a primitive linear form $\chi\colon\Lambda\to\Z$ with $N_bv=\phi(v)\xi$ for all $v$, where $\phi=e_0\chi$ with an integer $e_0\ne0$.
Then $K_b=\ker\chi$, and $\xi\in K_b$.
Let $g=(w,m)$, $G$ and $\operatorname{cut}_g$ be as above.
Put $a=\gcd(m,\chi(w))$ and $q=m/a$.

\emph{Step 1: a quotient of order $q$.}
Let $\sigma=(v,l)\in C(g)$.
Since $T_b^i=I+iN_b$, the relation \eqref{eq:commutation} reads $m\phi(v)=l\phi(w)$, that is, $m\chi(v)=l\chi(w)$.
Dividing by $a$ shows that $q$ divides $l$.
By \cref{lem:meridian-cuts}\ref{it:cut-image}, the image of $\operatorname{cut}_g(\sigma)$ in $V$ is $\pm(m\bar v-l\bar w)\in qV$.
Thus the image of $L_b$ in $V$ lies in $qV$.
The group $K_b/\mathcal D$ is a subgroup of rank one of $V$ with torsion-free quotient $\Lambda/K_b$.
Hence $qV\cap(K_b/\mathcal D)=q(K_b/\mathcal D)$, and
\[
 K_b/(L_b+K)\longrightarrow(K_b/\mathcal D)/q(K_b/\mathcal D)\cong\Z/q
\]
is onto.
The same holds with $L_b$ replaced by $L_b+\Z q\xi$, because $\xi\in\mathcal D$.

\emph{Step 2: the centralizer.}
The elements of $C(g)$ of winding zero form the group $K_b$, of rank three, and $g$ has winding $m\ne0$.
Hence $C(g)$ is torsion-free of rank four.
For $(v,l),(v',l')\in C(g)$, we have $m\chi(v)=l\chi(w)$ and $m\chi(v')=l'\chi(w)$.
Hence $ml'\chi(v)=ll'\chi(w)=ml\chi(v')$, so $l'\phi(v)=l\phi(v')$, and the two elements commute by \eqref{eq:commutation}.
Thus $C(g)$ is abelian, and $C(g)/\langle g\rangle$ is free of rank three by \cref{lem:meridian-cuts}\ref{it:meridian-power}.
Let $\Theta\colon C(g)/\langle g\rangle\to P$ send the class of $\sigma$ to the image of $\vartheta(g,\sigma)$.
It is a homomorphism by \cref{lem:tori}\ref{it:tori-additive}, and $A_b=\Theta(G/\langle g\rangle)$.
By \cref{lem:boundary-index,prop:positive-unipotent}, $A_b$ has rank $b_3(S_b)=3$.
Hence $\Theta$ is injective, and $\Theta(C(g)/\langle g\rangle)\otimes\Q=A_b\otimes\Q$.

\emph{Step 3: the class of $\xi$ is not divisible by a prime $p$ dividing $m$.}
Suppose $(\xi,0)=\sigma^pg^{i}$ with $\sigma=(v,l)\in C(g)$.
In $V\oplus\Z$, this gives $0=p\bar v+i\bar w$ and $0=pl+im$.
If $p$ did not divide $i$, then $\bar w\in pV$, which contradicts \cref{lem:meridian-cuts}\ref{it:meridian-primitive}.
Hence $i=pi'$, and $(\xi,0)=(\sigma g^{i'})^p$.
The element $\sigma g^{i'}$ has winding zero, so it is $(z,0)$ with $z\in K_b$ and $\xi=pz$.
This contradicts the primitivity of $\xi$.

\emph{Step 4: the class $\Theta(\xi)$ is divisible by $a$.}
The element $(\xi,0)$ is central in $\pi_1(\partial Y_b)$, because $T_b\xi=\xi$.
By \cref{lem:tori}\ref{it:tori-additive}, $\sigma\mapsto\vartheta((\xi,0),\sigma)$ is a homomorphism on $\pi_1(\partial Y_b)$, and $\vartheta(g,(\xi,0))=-\vartheta((\xi,0),g)$.
Choose $\zeta\in\Lambda$ with $\chi(\zeta)=1$, so that $w=\chi(w)\zeta+z'$ with $z'\in K_b$.
Then $g=(\zeta,0)^{\chi(w)}(z',0)(0,1)^m$ and
\[
 \vartheta((\xi,0),g)=\chi(w)\,\vartheta((\xi,0),(\zeta,0))+\vartheta((\xi,0),(z',0))+m\,\vartheta((\xi,0),(0,1)).
\]
For $z\in K_b$, the class $\vartheta((\xi,0),(z,0))$ is the image of $\xi\wedge z\in\bigwedge^2\Lambda=H_2(F,\Z)$.
Since $T_bz=z$ and $T_b\zeta=\zeta+e_0\xi$,
\[
 \bigl(\textstyle\bigwedge^2T_b-I\bigr)(\zeta\wedge z)=e_0\,\xi\wedge z .
\]
By \eqref{eq:wang}, $e_0\,\vartheta((\xi,0),(z,0))=0$, so this class is torsion and vanishes in $P$.
Both remaining coefficients $\chi(w)$ and $m$ are divisible by $a$.
Hence $\Theta(\xi)=a\varepsilon$ with
\[
 \varepsilon=-\frac{\chi(w)}a\,\vartheta((\xi,0),(\zeta,0))-\frac ma\,\vartheta((\xi,0),(0,1))\quad\text{in }P .
\]

\emph{Step 5: the two indices.}
Let $e'\ge1$ be the order of $\varepsilon$ in the finite group $P/A$.
Write $e'\varepsilon=\sum_{b'}\alpha_{b'}$ with $\alpha_{b'}\in A_{b'}$.
Then $ae'\varepsilon=e'\Theta(\xi)$ lies in $A_b\otimes\Q$ by Step~2.
By \cref{lem:boundary-index}, $\alpha_{b'}=0$ for $b'\ne b$, so $e'\varepsilon\in A_b$.
Thus $e'\varepsilon=\Theta(\sigma)$ for some class $\sigma$, and $\Theta(a\sigma)=\Theta(e'\xi)$.
Since $\Theta$ is injective, $a\sigma=e'\xi$ in the free group $C(g)/\langle g\rangle$.
By Step~3, the class of $\xi$ is not divisible by any prime dividing $a$.
Hence every prime power dividing $a$ divides $e'$, and
\[
 a\mid e'=[A+\Z\varepsilon:A].
\]
By \cref{lem:tori}\ref{it:tori-cut}, $\operatorname{cut}_g((\xi,0))=\pm m\xi$.
By \cref{lem:base-homology}\ref{it:base-edge}, $\varpi(a\varepsilon)$ is the class of $\pm m\xi e_b$.
Since the target of $\varpi$ is torsion-free and $m=aq$, $\varpi(\varepsilon)$ is the class of $\pm q\xi e_b$.
Apply \cref{lem:cut-subquotient} to $A'=A+\Z\varepsilon$, with $L_b'=L_b+\Z q\xi$ and $L_{b'}'=L_{b'}$ for $b'\ne b$.
Projecting \eqref{eq:cut-subquotient} to the summand at $b$ and using Step~1, we see that $\Z/q$ is a quotient of a subgroup of $P/A'$.
Hence
\[
 q\mid[P:A+\Z\varepsilon].
\]
Therefore $m=aq$ divides $[P:A]=[P:A+\Z\varepsilon]\,[A+\Z\varepsilon:A]$, which divides $h$ by \cref{lem:boundary-index}.
\end{proof}

\begin{proof}[Proof of \cref{thm:product}]
By \cref{prop:positive-consequences}, exactly one support is reducible and $\ell\le0$.
Let $S_b$ be an irreducible support of multiplicity $m_b>1$.
By \cref{prop:general-divisibility,prop:rank-two-divisibility,prop:rank-one-divisibility}, $m_b/c_b$ divides $h$, and $c_b=1$ if $T_b$ is unipotent.
By \cref{lem:gcd}, the multiplicities $m_b$ at the irreducible supports are pairwise coprime.
Hence the numbers $m_b/c_b$ are pairwise coprime, and their product divides $h$.

We show that $c_b>1$ for at most one such $b$.
Let $S_j$ be a positive support, so that $r_j=2$ and $T_j$ is unipotent.
If $T_b$ is not unipotent, then $r_b=2$ by \cref{lem:u-values}.
By \eqref{eq:monodromy-ranks}, $\sum_br_b\le6$, so at most two monodromies are not unipotent.
Suppose that $T_b$ and $T_{b'}$ are not unipotent, with $b\ne b'$.
Then $\sum_br_b=6$, so every other monodromy except $T_j$ is the identity.
The product of the monodromies of the peripheral loops in their order is the identity.
On $\mathcal D$, the map $T_j$ is the identity, because $K_j=\mathcal D$.
Hence the restrictions of $T_b$ and $T_{b'}$ to $\mathcal D$ are inverse to each other, and they have the same eigenvalues $\lambda,\lambda^{-1}$.
If $c_b>1$ and $c_{b'}>1$, then by \cref{lem:denominators} the order of $\lambda$ is $2$, $3$ or $4$ and divides both $m_b$ and $m_{b'}$.
This contradicts their coprimality.

Let $c$ be the product of the $c_b$, so $c\in\{1,2,3\}$.
Then $\mathfrak m=c\prod_b(m_b/c_b)$ divides $ch$.
The integers $\mathfrak m/\gcd(\mathfrak m,h)$ and $h/\gcd(\mathfrak m,h)$ are coprime, and the first divides $c$ times the second.
Hence $\mathfrak m/\gcd(\mathfrak m,h)$ divides $c$ and is one, two or three.
\end{proof}

\begin{proof}[Proof of \cref{thm:integral}]
By \cite[Theorem~1.1]{B1}, $a(X)=1$ and the algebraic reduction is a fibration over $\PP^1$ by complex two-tori over regular values.
If all supports are irreducible, \cref{cor:irreducible} gives $\kappa(X)\in\{-\infty,1\}$.
Otherwise, \cref{thm:product} gives exactly one reducible support and $\ell\le0$.
Since $h=1$, we get $\mathfrak m\in\{1,2,3\}$.
A product of two integers greater than one is at least four, so at most one irreducible support is multiple.
By \cref{thm:formula}, $0\le\nu_b<1$ for every $b$.
At a reduced fiber with irreducible support, the canonical order is less than the multiplicity one, so $\nu_b=0$.
Thus at most two terms in $\sum_b\nu_b$ are positive, and the sum is less than two.
Since $\deg M=\ell-2\le-2$, we have $\delta=\deg M+\sum_b\nu_b<0$, so $\kappa(X)=-\infty$ by \cref{thm:kodaira-dimension}.
In particular, the conclusion applies to $S^6$.
\end{proof}

\end{document}